\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm,etoolbox}
\usepackage{microtype}
\usepackage[unicode,colorlinks=false,pdfborder={0 0 1},linkbordercolor={1 0 0},
 citebordercolor={0 1 0},urlbordercolor={0 1 1}]{hyperref}
\usepackage{bookmark}
\newcommand*{\NamedRef}[2]{\hyperref[#2]{#1~\ref*{#2}}}
\renewcommand{\thepart}{\Roman{part}}
\hypersetup{bookmarksdepth=2,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1}
\makeatletter
\let\PaperSectionNumber\@seccntformat
\renewcommand{\@seccntformat}[1]{%
  \ifstrequal{#1}{part}{\textup{\bfseries\thepart}\quad}{\PaperSectionNumber{#1}}}

\renewcommand*{\l@part}{\@tocline{-1}{10pt}{0pt}{}{\bfseries}}
\renewcommand*{\l@subsection}{\@tocline{2}{0pt}{2.5pc}{4pc}{}}
\makeatother

\DeclareMathAlphabet{\IshikiScript}{U}{eus}{m}{n}
\SetMathAlphabet{\IshikiScript}{bold}{U}{eus}{b}{n}
\newcommand*{\Z}{\mathbb{Z}}
\newcommand*{\Q}{\mathbb{Q}}
\newcommand*{\R}{\mathbb{R}}
\newcommand*{\Nzero}{\Z_{\ge 0}}
\newcommand*{\EmptySet}{\emptyset}
\newcommand*{\ind}{\mathbf{1}}
\DeclareMathOperator{\Card}{Card}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\set}{\lbrace}{\rbrace}
\newcommand*{\yoopenball}[3]{\mathrm{U}(#1,#2;#3)}
\newcommand*{\yoclosedball}[3]{\mathrm{B}(#1,#2;#3)}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\Met}{Met}
\DeclareMathOperator{\CPM}{CPM}
\newcommand*{\yometsp}[1]{\Met(#1)}
\newcommand*{\yocpm}[1]{\CPM(#1)}
\newcommand*{\yometbd}[1]{\mathrm{BMet}(#1)}
\newcommand*{\yometdis}[1]{\mathcal{D}_{#1}}
\newcommand*{\yocclq}[1]{\mathfrak{C}(#1)}
\newcommand*{\restr}{\mathord{\upharpoonright}}
\newcommand*{\MetricSpace}[2]{(#1,#2)}
\newcommand*{\SeparableHilbertSpace}{\ell^{2}}
\newcommand*{\MeasuredSpace}[3]{(#1,#2,#3)}
\newcommand*{\ProbabilityMeasures}{\operatorname{\IshikiScript{P}\!rob}}
\DeclareMathOperator{\supp}{supp}
\newcommand*{\DiracProbability}{\delta}
\newcommand*{\Pushforward}{_{*}}
\newcommand*{\yowasdis}[1]{\mathrm{W}_{1}[#1]}

\DeclareMathOperator{\dens}{dens}
\newcommand*{\TopWeight}{\mathrm{w}}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\cofinality}{cf}
\DeclareMathOperator{\essran}{essran}
\newcommand*{\eps}{\varepsilon}
\newcommand*{\Qcube}{[0,1]^{\Nzero}}
\newcommand*{\HilbertSpace}[1]{\ell^{2}(#1)}
\newcommand*{\HM}{\mathsf{HM}}
\newcommand*{\Anchor}[1]{\widetilde{a}_{#1}}
\newcommand*{\TV}{\mathrm{TV}}
\newcommand*{\Law}{\mathcal{P}}
\newcommand*{\MeasureMap}{T}
\newcommand*{\InverseMeasureMap}{S}
\newcommand*{\ClockMap}{\mathcal{T}}
\newcommand*{\InverseClockMap}{\mathcal{S}}
\newcommand*{\LModel}{\mathrm{L}}
\newcommand*{\WModel}{\mathrm{W}}
\newcommand*{\AuxMetric}[1]{\mathord{\uplus}[#1]}
\newenvironment{useofai}{\medskip\noindent\textbf{Use of AI.}\ }{\par}
\newenvironment{acknowledgements}{%
  \medskip\noindent\textbf{Acknowledgements.}\ }{\par}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}[theorem]{Main Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\NewCommandCopy{\PaperProofStart}{\proof}
\RenewDocumentCommand{\proof}{O{\proofname}}{\PaperProofStart[\normalfont\bfseries #1]}

\title[Metric extension operators via common embeddings]{Metric extension operators via\\common embeddings into Wasserstein spaces\\and metric-valued $\mathrm{L}^p$ spaces}
\hypersetup{pdftitle={Metric extension operators via common embeddings into Wasserstein spaces and metric-valued L\unichar{7510} spaces},pdfauthor={Yoshito Ishiki}}
\author{Yoshito Ishiki}
\date{December 21, 2026}
\begin{document}
\raggedbottom
\begin{abstract}
Let $A$ be a nonempty closed subspace of a metrizable space $X$.
We construct embeddings of $X$ that extend the Dirac and constant embeddings of $A$ and work simultaneously for all compatible metrics on $A$ and all $1\le p<\infty$.
By adjoining a discrete space to $A$, we obtain such embeddings into Wasserstein spaces and metric-valued $L^p$ spaces, respectively.
Pulling back the metrics yields isometric monotone metric extension operators.
If $A$ has at least two points, we can extend the constant embedding using $A$-valued functions with finite range on a suitable probability space.
For separable $X$ we can take the unit interval with Lebesgue measure.
The same functions yield a positive linear extension operator for continuous kernels and metric extension operators preserving diameter and $p$-negative type.
At $p=1$ the metric extension operator is additive and positively homogeneous.
We characterize continuity for all metrics and exponents by the relative compactness of unions of supports or essential ranges along convergent sequences.
For infinite compact $A$, a common Dirac extension by probability measures on $A$ exists if and only if $X$ is separable.
For infinite discrete $A$ with $\mathrm{dens}\,X\le |A|$, a common Dirac extension exists exactly when each point has a neighborhood embeddable into a finite-dimensional Euclidean space.
For the constant embedding on the interval the corresponding condition is local separability, and three essential values per function suffice.
For a fixed metric and exponent, if $A$ is noncompact, the Dirac embedding extends to an embedding of $X$ into the Wasserstein space over $A$ if and only if $\mathrm{dens}\,X\le\max\{\aleph_0,\mathrm{dens}\,A\}$.
The same criterion holds for the constant embedding into the space of $A$-valued $L^p$ functions on the unit interval whenever $A$ has at least two points.
\end{abstract}
\maketitle
\clearpage
\pdfbookmark[0]{Contents}{paper-contents}
{\small\tableofcontents}
\clearpage
\bookmarksetup{startatroot}
\section{Introduction}\label{sec:introduction}
Let
$X$
be a metrizable space and
$A$
a nonempty closed subspace.
One way to extend a compatible metric
$d$
on
$A$
is to find a metric space
$\MetricSpace{Y}{r}$
and a topological embedding
$j\colon X\to Y$
whose restriction to
$\MetricSpace{A}{d}$
is isometric.
For
$x,y\in X$
the formula
$D(x,y)=r(j(x),j(y))$
then defines a compatible metric on
$X$
extending
$d$.
We consider two isometric embeddings of the subspace,
one by Dirac measures and the other by constant functions.
We ask when the same family of measures or functions can be used as
$d$
and the finite exponent
$p\ge1$
vary.

For example,
let
$A$
be a countably infinite discrete space and let
$X$
be the topological sum of
$A$
and the Hilbert cube
$\Qcube$.
By Part~\ref{part:fixed} (\NamedRef{Theorems}{thm:noncomplete-relative} and \ref{thm:noncomplete-constants}),
for each pair
$d,p$
we can use probability measures on
$A$
and
$A$-valued
functions to extend the Dirac embedding and the constant embedding,
respectively,
to embeddings of
$X$.
In Part~\ref{part:common} we construct a single extension of the constant embedding for all these parameters (\NamedRef{Main Theorem}{thm:main-functions}) and show that in this example even for a fixed exponent
$p$
there is no extension of the Dirac embedding common to all compatible metrics (\NamedRef{Proposition}{prop:common-w-obstruction}).

\medskip\noindent\textbf{Simultaneous extension of metrics.}
The extension of a single compatible metric follows from a theorem of Hausdorff (\cite[Satz~I, p.~353]{Hausdorff1930}).
Arens (\cite[Corollary~3.4, pp.~17--18]{Arens1952}) proved that a continuous pseudometric on a closed subset of a metric space extends to a continuous pseudometric on the whole space.
He also observed that a metric compatible with the subspace topology admits an extension compatible with the topology of the whole space.
If
$X$
is completely metrizable,
then every complete compatible metric on a closed subset
$A$
extends to a complete compatible metric on
$X$,
as proved by Bacon (\cite[p.~642, Theorem]{Bacon1968}).
Toruńczyk (\cite[pp.~191--192]{Torunczyk1972}) obtained a short proof,
including this assertion on completeness,
by embedding the space into a normed space and pulling back a metric.

For simultaneous extension,
Bessaga (\cite[Section~2.3, Corollary, p.~111]{Bessaga1993}) constructed a linear extension operator when the closed subspace is an absolute neighborhood retract with at least two points.
Pikhurko (\cite[Theorem~1, p.~105]{Pikhurko1994}) constructed a positive linear extension operator for a compact metrizable space and a closed subspace with at least two points.
For such a pair,
Zarichnyi (\cite[preprint, Section~2, pp.~1--2]{Zarichnyi1996}) used an embedding into a space of measurable functions to construct a linear metric extension operator.
For any metrizable space and any closed subspace with at least two points,
Banakh and Bessaga (\cite[Theorem~2]{BanakhBessaga2000}) constructed a positive linear extension operator preserving continuous functions,
pseudometrics,
and compatible metrics.
Their operator is continuous with respect to the topologies of pointwise convergence and uniform convergence and the compact-open topology.
Under the same assumptions on the pair,
Banakh (\cite[Theorem~3.1]{BanakhRegular1992}) constructed another positive linear extension operator continuous with respect to these three topologies.
His unpublished manuscript was written in 1992 and made available in 2025.
Banakh and Bessaga subsequently developed its main result by a different method.
Ishiki (\cite[Theorem~1.1, Question~5.2]{IshikiExtensor}) constructed an extension operator preserving the supremum distance between compatible metrics and asked whether such an operator can be linear.

In the present paper we investigate which of these simultaneous extensions can be obtained by pulling back metrics along a single family of measures or functions.
In particular,
we study when auxiliary points are needed in the target and when the image can be chosen closed in the Wasserstein space or the
$\LModel^p$
space even for an incomplete input metric.

A metric inducing the topology of
$A$
is called a \emph{compatible metric}.
We denote the set of all such metrics by
$\yometsp{A}$.
We define the \emph{extended supremum distance}
$\yometdis{A}\colon\yometsp{A}\times\yometsp{A}\to[0,\infty]$
for
$d,e\in\yometsp{A}$
by
\[
 \yometdis{A}(d,e)=\sup_{a,b\in A}\abs{d(a,b)-e(a,b)}.
\]
A \emph{metric extension operator} is a map
$E\colon\yometsp{A}\to\yometsp{X}$
satisfying
$E(d)\restr_{A\times A}=d$
for every compatible metric on the subspace.
We say that it is \emph{isometric} if for all such metrics
$d,e$
we have
\[
 \yometdis{X}(E(d),E(e))=\yometdis{A}(d,e)
 \qquad(d,e\in\yometsp{A}).
\]
We call each equivalence class for the relation
$\yometdis{A}(d,e)<\infty$
a \emph{uniform component}.
Our main theorems concern the whole of
$\yometsp{A}$.

\medskip\noindent\textbf{Five main theorems.}
We vary the compatible metric on
$A$,
denoted by
$d$,
and the exponent
$1\le p<\infty$.
An embedding is \emph{common} to these parameters if the measure or the equivalence class of measurable functions assigned to each
$x\in X$
can be fixed before we choose
$d,p$.
Throughout this paper an embedding means a topological embedding.

Let
$I=[0,1]$
and let
$m$
be Lebesgue probability measure.
For a metric space
$\MetricSpace{Y}{r}$,
we equip the set of Radon probability measures on
$Y$
with the weak topology and denote this space by
$\ProbabilityMeasures(Y)$.
For a finite exponent
$p$
we denote the set of measures with finite moment of order
$p$
by
$\WModel_{p,r}(Y)$
and equip it with the Wasserstein metric
$\WModel_p[r]$.
On a probability space
$\MeasuredSpace{P}{\mathcal F}{\lambda}$,
a
$Y$-valued
map is \emph{strongly measurable} if it is almost everywhere the limit of a sequence of measurable maps with finite ranges.
We identify strongly measurable maps agreeing almost everywhere and denote the set of their classes by
$M_\lambda(P,Y)$.
On the subspace of maps with finite moment of order
$p$
we use the integral metric
$\LModel_p[r]$
and denote the resulting metric space by
$\LModel^p_{\lambda,r}(P,Y)$.
For
$(I,m)$
we omit the subscript
$m$.
For
$a\in Y$
we denote the Dirac measure at
$a$
by
$\DiracProbability_a$
and the class of the constant function with value
$a$
by
$c_a$.
We call
$a\mapsto\DiracProbability_a$
the \emph{Dirac embedding} and
$a\mapsto c_a$
the \emph{constant embedding} (see \NamedRef{Definition}{def:metric-models} and \NamedRef{Definition}{def:strong-probability-model}).

To distinguish the points of
$X\setminus A$,
we first adjoin to
$A$
a discrete space
$Z$.
Functions on the interval and their pushforward measures then allow us to extend both embeddings simultaneously.
The least cardinality of a dense subset of
$X$
is called the \emph{density} of
$X$
and is denoted by
$\dens X$.

\begin{maintheorem}\leavevmode\label{thm:main-marker}
Let
$X$
be a metrizable space and
$A$
a nonempty closed subspace.
Fix
$a_0\in A$.
Put
$\kappa=\max\set{\aleph_0,\dens X}$.
Take a discrete space
$Z$
of cardinality
$\kappa$
and form the topological sum
$B=A\sqcup Z$.
For each
$d\in\yometsp{A}$
we define a metric
$\AuxMetric{d}$
on
$B$
as follows.
For
$a,b\in A$
and distinct
$z,w\in Z$
put
\[
 \AuxMetric{d}(a,b)=d(a,b),\quad \AuxMetric{d}(z,w)=1,\quad \AuxMetric{d}(a,z)=d(a,a_0)+1.
\]
Extend by symmetry and put
$0$
on the diagonal.
Then there exist embeddings common to all
$d\in\yometsp{A}$
and
$1\le p<\infty$,
\[
 J\colon X\to\WModel_{p,\AuxMetric{d}}(B),\qquad
 F\colon X\to\LModel^p_{\AuxMetric{d}}(I,B),
\]
such that for all
$a\in A$
and
$x\in X$
we have
\[
 J(a)=\DiracProbability_a,\qquad F(a)=c_a,\qquad F(x)\Pushforward m=J(x).
\]
For each
$1\le p<\infty$,
define the pullback operators for
$d\in\yometsp{A}$
and
$x,y\in X$
by
\[
 \begin{aligned}
 E_p^{\WModel}(d)(x,y)&=\WModel_p[\AuxMetric{d}](J(x),J(y)),\\
 E_p^{\LModel}(d)(x,y)&=\LModel_p[\AuxMetric{d}](F(x),F(y)).
 \end{aligned}
\]
Then
$E_p^{\WModel}$
and
$E_p^{\LModel}$
are isometric monotone metric extension operators from
$\yometsp{A}$
to
$\yometsp{X}$
and preserve boundedness.
Moreover,
$E_1^{\LModel}$
preserves convex combinations.
If
$X$
is completely metrizable,
then we can choose
$J,F$
so that simultaneously for all
$d,p$
the images
$J(X),F(X)$
are closed in their respective target spaces and each pullback metric is complete if and only if
$d$
is complete.
\end{maintheorem}

To prove \NamedRef{Main Theorem}{thm:main-marker} we assign to each atom of
$J(x)$
an interval of length equal to its mass.
A function constant on each such interval represents
$F(x)$
(Subsection~\ref{subsec:marker-construction}).
We prove the assertions on closed images and pullback metrics in Subsection~\ref{subsec:proof-main-marker} (page~\pageref{proof:main-marker}).

To obtain functions taking values in
$A$,
we choose two points of
$A$
and replace the points of
$Z$
by independent random variables with these two values.
We choose the probability space according to the density of
$X$.

\begin{maintheorem}\leavevmode\label{thm:main-functions}
Let
$X$
be a metrizable space and
$A$
a closed subspace.
If
$A$
contains at least two points,
then there exist a probability space
$\MeasuredSpace{P}{\mathcal F}{\lambda}$
and an embedding common to all
$d\in\yometsp{A}$
and
$1\le p<\infty$,
\[
 G\colon X\to\LModel^p_{\lambda,d}(P,A),\qquad G(a)=c_a\quad(a\in A),
\]
with the following properties.
For each
$x\in X$,
the class
$G(x)$
has a measurable representative
$g_x\colon P\to A$
with finite range.
For each
$p$
and all
$d\in\yometsp{A}$
and
$x,y\in X$,
define
\[
 E_p(d)(x,y)=\left(\int_P d(g_x(u),g_y(u))^p\,d\lambda(u)\right)^{1/p}.
\]
Then
$E_p\colon\yometsp{A}\to\yometsp{X}$
is an isometric,
monotone,
positively homogeneous metric extension operator satisfying
\[
 \diam\MetricSpace{X}{E_p(d)}=\diam\MetricSpace{A}{d}.
\]
Moreover,
for
$p=1$,
all
$d,e\in\yometsp{A}$,
and all
$s,t>0$,
we have
\[
 E_1(sd+te)=sE_1(d)+tE_1(e).
\]
If
$X$
is completely metrizable,
then the embedding can be chosen so that simultaneously for all
$d,p$
the image
$G(X)$
is closed in
$\LModel^p_{\lambda,d}(P,A)$
and
$E_p(d)$
is complete if and only if
$d$
is complete.
If
$X$
is separable,
then all these conclusions hold with
$(I,m)$
as the probability space.
\end{maintheorem}

In the proof of \NamedRef{Main Theorem}{thm:main-functions} (Subsection~\ref{subsec:proof-main-functions},
page~\pageref{proof:main-functions}),
we put
$\kappa=\max\set{\aleph_0,\dens X}$
and equip
\[
 P=I\times\set{0,1}^{\kappa}
\]
with the completion of the Radon product of Lebesgue measure and the fair Bernoulli measures.
This space
$P$
is compact Hausdorff.
If
$X$
is nonseparable,
then
$P$
is not first countable and hence is not Polish.

In \NamedRef{Main Theorem}{thm:main-functions} we compare the values of the same two functions
$g_x,g_y$
as the metric varies.
Evaluating a continuous real function at each such pair of values and integrating,
we can extend powers of metrics and continuous kernels by the same operator.
For a topological space
$Y$
we denote the space of continuous real functions by
$C(Y)$.
We call a continuous real function on
$Y\times Y$
a \emph{continuous kernel}.
For a metric
$d$
on
$A$
and
$p>0$,
write
$d^p$
for its pointwise power.
If the kernel
$d^p$
is conditionally negative definite,
then we say that
$\MetricSpace{A}{d}$
has \emph{$p$-negative
type}.

\begin{maintheorem}\leavevmode\label{thm:main-kernels}
Under the assumptions of \NamedRef{Main Theorem}{thm:main-functions},
take the embedding
$G$
and the associated metric extension operators
$E_p$
in that theorem.
For each
$x\in X$
choose a representative
$g_x\colon P\to A$
of
$G(x)$
with finite range.
For
$h\in C(A\times A)$
and
$x,y\in X$,
define
\[
 (Th)(x,y)=\int_P h(g_x(u),g_y(u))\,d\lambda(u).
\]
Then
$T\colon C(A\times A)\to C(X\times X)$
is a positive linear operator independent of the representatives and satisfies
$T1=1$
and
$(Th)\restr_{A\times A}=h$.
Moreover,
$T$
is continuous with respect to both the topology of pointwise convergence and the compact-open topology.
For all
$h,k\in C(A\times A)$
we have
\[
 \norm{Th-Tk}_{\infty,X\times X}=\norm{h-k}_{\infty,A\times A},
\]
where we allow the suprema to be
$\infty$.
The operator
$T$
preserves positive semidefiniteness and conditional negative definiteness of kernels.
For every
$d\in\yometsp{A}$
and
$1\le p<\infty$
we have
\[
 E_p(d)^p=T(d^p).
\]
Consequently,
$\MetricSpace{X}{E_p(d)}$
has
$p$-negative
type if and only if
$\MetricSpace{A}{d}$
has
$p$-negative
type.
In particular,
$E_2$
preserves isometric embeddability into a real Hilbert space.
\end{maintheorem}

We prove \NamedRef{Main Theorem}{thm:main-kernels} in Subsection~\ref{subsec:proof-main-kernels} (page~\pageref{proof:main-kernels}).
There we show that continuity in the compact-open topology holds even without the assumption that each function has finite range.

For this purpose we determine when a fixed family of measures or functions remains continuous as we vary the metric and the exponent.
In the next theorem,
$A$
need not be a subspace of
$X$.
Put
$\Nzero=\set{0,1,2,\ldots}$
and denote closure in
$A$
by
$\cl_A$.

\begin{maintheorem}\leavevmode\label{thm:main-criterion}
Let
$X$
be a first countable space and
$A$
a nonempty metrizable space.
Fix a probability space
$\MeasuredSpace{P}{\mathcal F}{\lambda}$
and choose one of the maps
\[
 J\colon X\to\ProbabilityMeasures(A),\qquad F\colon X\to M_\lambda(P,A).
\]
Denote the chosen map by
$\Phi$.
For
$x\in X$,
$d\in\yometsp{A}$,
and
$1\le p<\infty$,
use the following notation.
In the case of
$J$
put
$K_x=\supp J(x)$
and
$D_{p,d}=\WModel_p[d]$,
and in the case of
$F$
put
$K_x=\essran F(x)$
and
$D_{p,d}=\LModel_p[d]$.
Here
$\supp$
and
$\essran$
denote the support and the essential range,
respectively.
Choose one of the following three properties of a map,
namely,
being continuous,
being an embedding,
or being a closed embedding.
A \emph{closed embedding} is an embedding whose image is closed in the target.
Fix a bounded metric
$\rho\in\yometsp{A}$
and an exponent
$1\le p_0<\infty$.
If
$\Phi$
has the chosen property with respect to
$D_{p_0,\rho}$,
then the following two conditions are equivalent.
\begin{enumerate}
\renewcommand*{\theenumi}{\textup{(M\arabic{enumi})}}
\renewcommand*{\labelenumi}{\theenumi}
\item For every
$d\in\yometsp{A}$
and every
$1\le p<\infty$,
each
$\Phi(x)$
has finite moment of order
$p$
and
$\Phi$
has the chosen property with respect to
$D_{p,d}$.
\item For every convergent sequence
$x_n\to x$
in
$X$,
the set
\[
 \cl_A\left(K_x\cup\bigcup_{n\in\Nzero}K_{x_n}\right)
\]
is compact.
\end{enumerate}
\end{maintheorem}

We prove \NamedRef{Main Theorem}{thm:main-criterion} in Subsection~\ref{subsec:proof-main-criterion} (page~\pageref{proof:main-criterion}).
The compact set may depend on the convergent sequence.
We can also test the property using only complete compatible metrics or only proper compatible metrics when such metrics exist (\NamedRef{Propositions}{prop:complete-proper-testing} and \ref{prop:proper-testing}).
For a discrete space
$A$
the criterion imposes different restrictions on measures and functions.
If
$A$
is compact,
then
$A$
itself contains the required sets for every convergent sequence.

\begin{maintheorem}\leavevmode\label{thm:main-dirac}
Let
$X$
be a metrizable space and
$A$
an infinite compact closed subspace.
Then
$X$
is separable if and only if there exists an embedding common to all
$d\in\yometsp{A}$
and
$1\le p<\infty$,
\[
 J\colon X\to\WModel_{p,d}(A),\qquad J(a)=\DiracProbability_a\quad(a\in A).
\]
If
$X$
is separable,
then for every metrizable compactification
$C$
of
$X$
we can choose
$J$
so that for every
$d,p$
the pullback metric
\[
 (x,y)\longmapsto\WModel_p[d](J(x),J(y))
\]
on
$X$
realizes
$C$
as its metric completion.
\end{maintheorem}

In Subsection~\ref{subsec:proof-main-dirac} (page~\pageref{proof:main-dirac}) we extend the Dirac embedding over
$C$
to prove \NamedRef{Main Theorem}{thm:main-dirac}.
As the example at the beginning of the introduction shows,
separability of
$X$
need not imply the existence of a common Dirac extension without compactness of
$A$.
Indeed,
let
$A$
be a countably infinite discrete space and put
$X=A\sqcup\Qcube$.
Then
$X$
is separable,
but even for a fixed finite exponent
$p\ge1$
there is no embedding common to all
$d\in\yometsp{A}$
of the form
$X\to\WModel_{p,d}(A)$
(\NamedRef{Proposition}{prop:common-w-obstruction}).
For this pair,
\NamedRef{Main Theorem}{thm:main-functions} provides an extension of the constant embedding by
$A$-valued
functions on the standard interval common to all
$d,p$.
For each fixed
$d,p$
both embeddings extend (\NamedRef{Theorems}{thm:noncomplete-relative} and \ref{thm:noncomplete-constants}).
If we restrict the input to one uniform component,
then for each
$p$
we can choose a Dirac extension common to that component (\NamedRef{Proposition}{prop:component-w-extension}).

In general,
if
$A$
is discrete and the equivalent conditions of \NamedRef{Main Theorem}{thm:main-criterion} hold,
then each point has a neighborhood over which the union of the supports or essential ranges is finite (\NamedRef{Corollary}{cor:local-finite-alphabet}).
For embeddings by measures we obtain open neighborhoods embeddable into finite-dimensional Euclidean spaces (\NamedRef{Corollary}{cor:discrete-local-euclidean}).
For embeddings by functions we obtain a lower bound on the density of the measure algebra (\NamedRef{Corollary}{cor:discrete-local-density}).
For infinite closed discrete
$A$,
we prove that the respective local conditions together with
$\dens X\le\Card(A)$
suffice for the two extensions on the original target, using the standard interval for functions (\NamedRef{Theorems}{thm:discrete-classification-cited} and \ref{thm:discrete-l-classification}).
Each function in the latter construction has at most three essential values.
For closed embeddings the additional conditions are local compactness and complete metrizability, respectively (\NamedRef{Theorems}{thm:discrete-w-closed} and \ref{thm:discrete-l-closed}).

\medskip\noindent\textbf{Linearity of metric extension operators.}
Ishiki (\cite[version~4, Question~5.2, p.~33]{IshikiExtensor}) asked whether one can require linearity of a metric extension operator satisfying the conclusions of Theorem~1.1 of that paper.
If
$A$
has at least two points,
then the operator of \NamedRef{Main Theorem}{thm:main-functions} for exponent one,
namely
$E_1$,
is both isometric and linear.
For the preservation of completeness we assume complete metrizability of
$X$,
as explained below.
In \NamedRef{Main Theorem}{thm:main-kernels} the restriction of
$T$
to continuous pseudometrics extends
$E_1$
isometrically (\NamedRef{Corollary}{cor:kernel-pseudometrics}).
Moreover,
$E_1(\yometsp{A})$
is closed in
$\yometsp{X}$
(\NamedRef{Corollary}{cor:kernel-closed}).

The paragraph after the same question (\cite[Question~5.2]{IshikiExtensor}) also concerns the additivity of the map
$d\mapsto\yowasdis{d}$.
When we minimize the transportation cost for each input metric,
the optimal coupling may change,
as in the following example.
\begin{example}\leavevmode\label{ex:w-one-nonadditive}
On a set of four points there exist two metrics
$d_0,d_1$
and two probability measures
$\mu,\nu$
such that
\[
 \yowasdis{d_0}(\mu,\nu)=\yowasdis{d_1}(\mu,\nu)=1,\qquad
 \yowasdis{d_0+d_1}(\mu,\nu)=3.
\]
\end{example}
\begin{proof}
Denote the four points by
$u_0,u_1,v_0,v_1$.
For each
$i\in\set{0,1}$,
pair
$u_i$
with
$v_i$
for the metric
$d_0$
and with
$v_{1-i}$
for the metric
$d_1$.
Set the distance in each designated pair equal to
$1$
and all remaining distances between distinct points equal to
$2$.
Since the nonzero distances are
$1$
or
$2$,
both metrics satisfy the triangle inequality.
Let
$\mu$
be uniform on
$\set{u_0,u_1}$
and
$\nu$
uniform on
$\set{v_0,v_1}$.
For either metric the two pairs at distance
$1$
can each carry mass
$1/2$,
attaining the lower bound
$1$
for the cost.
For the sum of the metrics,
transportation from any
$u_i$
to any
$v_j$
costs
$3$
per unit mass.
\end{proof}

\medskip\noindent\textbf{Comparison with earlier results.}
The theorems of Bacon and Toruńczyk establish the existence of a complete extension for each complete input metric.
Here a single map fixed before the choice of the input metric works simultaneously for all complete compatible metrics.
For the preservation of completeness in \NamedRef{Main Theorem}{thm:main-functions} we assumed that
$X$
is completely metrizable.
The same assumption occurs in Ishiki (\cite[Proposition~4.9]{IshikiExtensor}).
If
$A$
admits even one complete compatible metric,
then the existence of a complete extension requires complete metrizability of
$X$.
For example,
for the closed pair
$\set{0,1}\subset\Q$
every input metric is complete,
whereas the countable space
$\Q$
has no isolated points and hence is not completely metrizable by the Baire category theorem.

To preserve completeness,
Banakh and Bessaga (\cite[Theorem~2]{BanakhBessaga2000}) require in addition that the input metric uniformly dominate a fixed complete uniformity on the ambient space.
For example,
if this uniformity is induced by a complete compatible metric
$\rho$,
then for a complete metric
$d\in\yometsp{A}$
they require the identity map
\[
 \MetricSpace{A}{d}\to\MetricSpace{A}{\rho\restr_{A\times A}}
\]
to be uniformly continuous.
In \NamedRef{Main Theorems}{thm:main-marker} and \ref{thm:main-functions},
if
$X$
is completely metrizable,
then we choose embeddings with closed images for all
$d,p$.
Even if
$d$
is incomplete,
the images are closed in the corresponding spaces.

Tymchatyn and Zarichnyi (\cite[Theorem~4.6]{TymchatynZarichnyi2004}) constructed an operator extending continuous pseudometrics simultaneously while allowing their closed domains in a compact metrizable space to vary.
On each fixed domain the operator is linear.
Variation of the domain is described by the Hausdorff topology on the graphs of the pseudometrics.
In the present paper we fix the closed pair
$A\subset X$.
Using a common embedding for varying input metrics is a different requirement from continuity with respect to the domain.

\medskip\noindent\textbf{Outline of the proofs.}
In \NamedRef{Main Theorem}{thm:main-marker} we use finitely many points of
$A$
to describe the position of a point near
$A$
and place mass distinguishing the points of
$X\setminus A$
on
$Z$.
As the point approaches
$A$,
the mass on
$Z$
tends to zero.
In \NamedRef{Main Theorem}{thm:main-functions} we assign independent functions with the same two values and the same distribution to distinct points of
$Z$.
These functions differ with probability
$1/2$,
so their integral distance is positive.
Their pushforward measures alone cannot distinguish them.

Before these constructions we extend the embeddings for fixed
$d,p$
and a base point
$a_0\in A$.
In \NamedRef{Lemma}{lem:weighted-sampling} we apply the inverse of Lacker's weighted normalization for moment order
$p$
(\cite[arXiv v3, Appendix~A, p.~29, paragraph following Proposition~A.1]{Lacker2015}) to a family of measures constructed in the weak topology,
so as to obtain finite moments of this order.
We apply the corresponding time change to the functions on the interval.
The weight
$1+d(a,a_0)^p$
depends on
$d,p$,
so the resulting embeddings generally depend on
$d,p$.

\medskip\noindent\textbf{Organization.}
In Part~\ref{part:fixed} we fix
$d,p$.
In \NamedRef{Section}{sec:preliminaries} we introduce the notation for both parts and a decomposition used near the closed subspace.
In \NamedRef{Section}{sec:wasserstein} and \NamedRef{Section}{sec:measurable} we recall from Ishiki (\cite[Sections~3 and~4]{IshikiModelTopology}) results on weighted normalization,
time change,
and the densities and completeness of the two target spaces.
In \NamedRef{Section}{sec:measurable} we also prove that the map taking a function on a compact Hausdorff probability space to its distribution is
$1$-Lipschitz.
In \NamedRef{Section}{sec:relative-noncomplete} we prove the density criteria for extensions of the Dirac and constant embeddings.

In Part~\ref{part:common} we study embeddings common to all
$d,p$.
In \NamedRef{Section}{sec:common-noncomplete} we use an auxiliary discrete space to prove \NamedRef{Main Theorem}{thm:main-marker}.
In \NamedRef{Section}{sec:common-criterion} we prove \NamedRef{Main Theorem}{thm:main-criterion},
which we subsequently apply to the extension of continuous kernels and to examples with discrete targets.
In \NamedRef{Section}{sec:common-functions} we construct extensions of the constant embedding by
$A$-valued
functions and use the same functions to extend continuous kernels (\NamedRef{Main Theorems}{thm:main-functions} and \ref{thm:main-kernels}).
Finally,
in \NamedRef{Section}{sec:common-dirac} we prove \NamedRef{Main Theorem}{thm:main-dirac} and classify both kinds of common extensions for infinite closed discrete subspaces.

\medskip\noindent\textbf{Conventions and notation.}
We denote the set of integers by
$\Z$
and the cardinality of a set
$S$
by
$\Card(S)$.
The natural numbers and the indices of sequences start at
$0$.
For a cardinal
$\kappa$
we consider the Hilbert space of real families
$x=\set{x_\alpha}_{\alpha<\kappa}$
satisfying
$\sum_{\alpha<\kappa}\abs{x_\alpha}^2<\infty$.
We denote this space by
$\HilbertSpace{\kappa}$
and put
$\SeparableHilbertSpace=\HilbertSpace{\aleph_0}$.
We equip the Hilbert cube
$\Qcube$
with the product topology.
Throughout the paper we put
$\kappa_A=\max\set{\aleph_0,\dens A}$.
All metrizable spaces are Hausdorff,
all metrics are finite,
and all Hilbert spaces are real.
The symbol
$\cong$
denotes homeomorphism.
Our spaces of measures consist of Radon probability measures.
On a probability space we use the completion of its measure and consider essentially separably valued measurable functions.
We identify measurable functions agreeing almost everywhere.
Unless otherwise specified,
the exponent
$p$
is finite and at least
$1$.
We use
$Q$
for a Polish space with a Borel probability measure and impose no Polish space assumption on
$P$.
We consider absolute retracts in the category of metrizable spaces.

\begingroup\interlinepenalty=10000\relax
\begin{useofai}
The author used OpenAI Codex to search the literature,
investigate constructions and proofs,
draft the English text,
and prepare and expand the Japanese translation.
This paper includes arguments developed with that assistance.
The author used OpenAI Codex based on GPT-6 to organize the results,
unify notation,
revise the \LaTeX{} source,
and prepare this English version from the revised Japanese text.
Verification by the author and independent review are pending.
\end{useofai}

\begin{acknowledgements}
The author was supported by JSPS KAKENHI Grant Number JP24KJ0182.
\end{acknowledgements}
\endgroup

\clearpage
\part{Extending embeddings for a fixed metric and exponent}\label{part:fixed}
Let
$A$
be a nonempty closed subspace of a metrizable space
$X$.
Fix a compatible metric
$d$
on
$A$
and an exponent
$1\le p<\infty$.
If the Dirac or constant embedding of
$A$
extends to an embedding of
$X$,
then the density of
$X$
does not exceed that of the target.
For which spaces
$A$
does this condition suffice?

\section{Metrics and embeddings}\label{sec:preliminaries}
We first define the properties of metric extension operators and the two spaces whose metrics we shall pull back.
We next recall the results on Z-sets used for compact targets.
Finally,
we state a Whitney--Dugundji decomposition for constructing measures of finite support near a closed subspace.

\subsection{Compatible metrics and moment spaces}
For a topological space
$Y$
and a subset
$B$,
we denote the \emph{closure} in
$Y$
by
$\cl_Y(B)$.
We omit the subscript when the ambient space is clear.

Let
$\MetricSpace{Y}{\rho}$
be a nonempty metric space.
For
$x\in Y$
and
$r>0$
the \emph{open ball} with center
$x$
and radius
$r$
is
$\yoopenball{x}{r}{\rho}=\set{y\in Y\mid\rho(x,y)<r}$.
We write
$\yoclosedball{x}{r}{\rho}=\set{y\in Y\mid\rho(x,y)\le r}$
for the \emph{closed ball} with the same center and radius.
For a nonempty set
$C\subset Y$
we define the \emph{distance function} by
\[
 \rho(\,\cdot\,,C)\colon Y\to[0,\infty),\qquad
 \rho(x,C)=\inf_{c\in C}\rho(x,c).
\]
We define the \emph{diameter} by
$\diam\MetricSpace{Y}{\rho}=\sup_{x,y\in Y}\rho(x,y)$
and allow the value
$\infty$.
For a set
$C\subset Y$
the \emph{characteristic function}
$\ind_C\colon Y\to\set{0,1}$
takes the value
$1$
on
$C$
and
$0$
elsewhere.
The map
$\id_Y\colon Y\to Y$
defined by
$\id_Y(y)=y$
is the \emph{identity map}.
We omit the subscript when the space is clear.
We use
$\sqcup$
and
$\coprod$
for disjoint unions,
equipped with the sum topology in the case of topological spaces.

\begin{definition}\leavevmode\label{def:metric-components}
Let
$A$
be a metrizable space.
A metric on
$A$
is \emph{compatible} if it induces the topology of
$A$.
We denote the set of all compatible metrics on
$A$
by
$\yometsp{A}$.
For
$d,e\in\yometsp{A}$
we define the \emph{extended supremum distance} by
\[
\yometdis{A}(d,e)=\sup_{a,b\in A}\abs{d(a,b)-e(a,b)}.
\]
If
$A=\EmptySet$,
we take the supremum to be
$0$.
The relation
$\yometdis{A}(d,e)<\infty$
is an equivalence relation on
$\yometsp{A}$.
We call its classes \emph{uniform components}.
For
$d_0\in\yometsp{A}$
we write
\[
\yocclq{d_0}=\set{d\in\yometsp{A}\mid\yometdis{A}(d,d_0)<\infty}.
\]
If
$A$
is a nonempty closed subspace of a metrizable space
$X$,
a \emph{metric extension operator} is a map
$E\colon\yometsp{A}\to\yometsp{X}$
satisfying
$E(d)\restr_{A\times A}=d$
for every input metric.
It is \emph{isometric} if
$\yometdis{X}(E(d),E(e))=\yometdis{A}(d,e)$
for all input metrics
$d,e$.
\end{definition}

We compare metrics pointwise.
An operator
$E$
is \emph{monotone} if
$d\le e$
implies
$E(d)\le E(e)$.
It is \emph{affine} if for all input metrics
$d,e$
and all
$0\le t\le1$
we have
\[
 E((1-t)d+te)=(1-t)E(d)+tE(e).
\]
It is \emph{positively homogeneous} if
$E(cd)=cE(d)$
for all input metrics and all
$c>0$.
For properties on one component we restrict the inputs to that component.
A uniform component is convex but need not be invariant under multiplication by positive scalars.
The set
$\yometbd{A}$
of bounded compatible metrics forms a single uniform component and is closed under addition and multiplication by positive scalars.

\begin{definition}\leavevmode\label{def:metric-models}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space.
Fix
$a_0\in A$
and
$1\le p<\infty$.
A Borel probability measure
$\mu$
is \emph{Radon} if for every Borel set
$C\subset A$
we have
\[
 \mu(C)=\sup\set{\mu(K)\mid K\subset C,\ K\text{ is compact}}.
\]
We equip the space
$\ProbabilityMeasures(A)$
of these measures with the \emph{weak topology},
the weakest topology making integration of each bounded continuous real function continuous.
Thus a sequence
$\set{\mu_n}_{n\in\Nzero}$
\emph{converges weakly} to
$\mu$
if for every bounded continuous real function
$h$
we have
$\int_Ah\,d\mu_n\to\int_Ah\,d\mu$.
For
$\mu\in\ProbabilityMeasures(A)$
we call
$\int_A d(a,a_0)^p\,d\mu(a)$
the \emph{moment} about
$a_0$
of order
$p$.
The measures
$\mu$
for which this integral is finite form the space
$\WModel_{p,d}(A)$.
For
$\mu,\nu\in \WModel_{p,d}(A)$,
a \emph{coupling} with first marginal
$\mu$
and second marginal
$\nu$
is a Radon probability measure on
$A\times A$
with these marginals.
Denote the set of all such measures by
$\Gamma(\mu,\nu)$.
We define the \emph{Wasserstein metric}
$\WModel_p[d]\colon \WModel_{p,d}(A)\times \WModel_{p,d}(A)\to[0,\infty)$
for
$\mu,\nu\in \WModel_{p,d}(A)$
by
\[
\WModel_{p}[d](\mu,\nu)
=\inf_{\pi\in\Gamma(\mu,\nu)}
\left(\int_{A\times A}d(a,b)^p\,d\pi(a,b)\right)^{1/p}.
\]
The definition does not require attainment of this infimum.

Let
$Q$
be a \emph{Polish space},
that is,
a separable completely metrizable space,
and let
$\lambda$
be a Borel probability measure on
$Q$.
Measurability on
$Q$
refers to the completion of
$\lambda$,
which we also denote by
$\lambda$.
We equip
$A$
with its Borel
$\sigma$-algebra.
We say that a measurable map
$f\colon Q\to A$
is \emph{essentially separably valued} if there exists a null set
$N\subset Q$
such that
$f(Q\setminus N)$
is separable.
We identify such maps agreeing almost everywhere and equip the space
$M_\lambda(Q,A)$
of their classes with the topology of convergence in measure.
By assigning the value
$a_0$
on an exceptional null set we obtain a representative with separable image.
We use the same notation for such a representative.
A sequence
$\set{f_n}_{n\in\Nzero}$
\emph{converges in measure} to
$f$
if for every
$\eps>0$
we have
\[
 \lambda\set{q\in Q\mid d(f_n(q),f(q))>\eps}\longrightarrow0.
\]
Among the elements of
$M_\lambda(Q,A)$
we consider the maps
$f$
satisfying
$\int_Q d(f(q),a_0)^p\,d\lambda(q)<\infty$.
We denote their space by
$\LModel^p_{\lambda,d}(Q,A)$.
We define the \emph{integral metric}
$\LModel_p[d]\colon \LModel^p_{\lambda,d}(Q,A)\times \LModel^p_{\lambda,d}(Q,A)\to[0,\infty)$
on this space for
$f,g\in \LModel^p_{\lambda,d}(Q,A)$
by
\[
\LModel_{p}[d](f,g)
=\left(\int_Qd(f(q),g(q))^p\,d\lambda(q)\right)^{1/p}.
\]
We define two maps by
\[
 \DiracProbability_A\colon A\to \WModel_{p,d}(A),\quad a\mapsto\DiracProbability_a,
 \qquad c_A\colon A\to \LModel^p_{\lambda,d}(Q,A),\quad a\mapsto c_a.
\]
Here
$\mathcal B(A)$
is the Borel
$\sigma$-algebra
of
$A$,
and
$\DiracProbability_a\colon\mathcal B(A)\to[0,1]$
is the \emph{Dirac measure} defined by
$\DiracProbability_a(C)=\ind_C(a)$.
Also,
$c_a$
is the class of the constant map
$Q\to A$,
$q\mapsto a$.
We call
$\DiracProbability_A$
the \emph{Dirac embedding} and
$c_A$
the \emph{constant embedding}.
For the respective targets
$\ProbabilityMeasures(A)$
and
$M_\lambda(Q,A)$
we use the same notation
$\DiracProbability_A,c_A$.
\end{definition}

Our conventions for probability measures and measurable functions follow Ishiki (\cite[Section~2]{IshikiModelTopology}).
We first recall the measurability of the function occurring in the integral metric.
\begin{lemma}[{Ishiki \cite[Lemma~2.3]{IshikiModelTopology}}]\leavevmode\label{lem:measurable-distance}
Let
$\MetricSpace{A}{d}$
and
$(Q,\lambda)$
be as in \NamedRef{Definition}{def:metric-models}.
Then for representatives of
$f,g\in M_\lambda(Q,A)$
with separable images the function
$q\mapsto d(f(q),g(q))$
is measurable.
\end{lemma}

Following Ishiki (\cite[Sections~2.4.2--2.4.3]{IshikiExtensor}),
we use upright
$\WModel$
and
$\LModel$
in the notation for spaces and metrics.
Extending the notation
$\yowasdis{d}$
and
$\LModel[d]$
of that paper to finite exponents
$p$,
we write
$\WModel_p[d]$
and
$\LModel_p[d]$.
The brackets enclose the input metric.
In particular,
$\LModel_1[d]$
corresponds to
$\LModel[d]$
in that paper.
The domain and the measure of integration are those of the
$\LModel^p$
space in question.

Let
$S,T$
be measurable spaces and let
$f\colon S\to T$
be measurable.
On
$S$
take a measure
$\mu$.
We define the \emph{pushforward measure}
$f\Pushforward\mu$
on
$T$
for each measurable set
$C$
by
\[
 (f\Pushforward\mu)(C)=\mu(f^{-1}(C)).
\]
When
$\mu$
is a probability measure,
we call
$f$
a \emph{random variable},
and
$f\Pushforward\mu$
is a probability measure on
$T$.
Measurable maps agreeing almost everywhere with respect to
$\mu$
have the same pushforward measure.
Thus we also write
$f\Pushforward\mu$
for an equivalence class.
For a nonnegative integrable function
$w\colon S\to[0,\infty)$
we denote by
$w\mu$
the measure defined on measurable sets by
$(w\mu)(C)=\int_Cw\,d\mu$.
For a Borel measure
$\mu$
on a topological space,
its \emph{support}
$\supp\mu$
consists of the points each of whose open neighborhoods has positive measure.
For a topological space
$Y$
and a continuous function
$h\colon Y\to\R$,
the \emph{support}
$\supp h$
is the closure of
$\set{y\in Y\mid h(y)\ne0}$.
A \emph{measure of finite support} is a finite sum of point masses.

\begin{lemma}[{Ishiki \cite[Lemma~2.5]{IshikiModelTopology}}]\leavevmode\label{lem:basepoint-independence}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space and
$(Q,\lambda)$
a probability space as in \NamedRef{Definition}{def:metric-models}.
Let
$1\le p<\infty$.
Then the moment conditions defining
$\WModel_{p,d}(A)$
and
$\LModel^p_{\lambda,d}(Q,A)$
are independent of the choice of
$a_0\in A$.
\end{lemma}

\begin{lemma}[{Ishiki \cite[Lemma~2.6]{IshikiModelTopology}}]\leavevmode\label{lem:natural-isometry-measure-topology}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space and
$(Q,\lambda)$
a probability space as in \NamedRef{Definition}{def:metric-models}.
Let
$1\le p<\infty$.
Then
$\DiracProbability_A$
and
$c_A$
are isometric embeddings with respect to
$\WModel_p[d]$
and
$\LModel_p[d]$,
respectively.
\end{lemma}

For the metrization of convergence in measure at exponent
$1$,
see Niemiec (\cite[Definition~2.1, p.~1306]{NiemiecMeasurable}).
We use the following version for arbitrary finite exponents.
\begin{lemma}[{Ishiki \cite[Lemma~2.7]{IshikiModelTopology}}]\leavevmode\label{lem:measure-topology}
Let
$A$
be a nonempty metrizable space and
$(Q,\lambda)$
a probability space as in \NamedRef{Definition}{def:metric-models}.
Let
$1\le p<\infty$.
If
$\rho$
is a bounded compatible metric on
$A$,
then on
$M_\lambda(Q,A)$
the integral metric
$\LModel_p[\rho]$
metrizes convergence in measure with respect to any compatible metric on
$A$.
\end{lemma}

\begin{lemma}[{Banakh--Radul \cite[p.~978]{BanakhRadul}}]\leavevmode\label{lem:bounded-weak}
Let
$\MetricSpace{A}{\rho}$
be a bounded metric space.
Then on
$\ProbabilityMeasures(A)$
the metric
$\yowasdis{\rho}$
induces the weak topology.
We assume neither completeness nor separability of
$A$.
\end{lemma}

In a finite measure space
$(S,\mathcal F,\mu)$,
for
$E,F\in\mathcal F$
we write the \emph{symmetric difference} as
$E\mathbin{\triangle}F=(E\setminus F)\cup(F\setminus E)$.
We identify sets satisfying
$\mu(E\mathbin{\triangle}F)=0$
and use
$\mu(E\mathbin{\triangle}F)$
as the distance between their classes.
The resulting metric space is the \emph{measure algebra} of
$\mu$.
A measurable set
$E$
of positive measure is an \emph{atom} if every measurable subset has measure
$0$
or
$\mu(E)$.
A measure without atoms is \emph{atomless}.

A metrizable space
$Y$
is an \emph{absolute retract} (AR) if whenever
$Y$
is embedded as a closed subspace of a metrizable space,
there exists a continuous map from the ambient space to
$Y$
restricting to the identity on
$Y$.
We call such a map a \emph{retraction}.
If we require a retraction only from some open neighborhood of
$Y$,
we obtain the definition of an \emph{absolute neighborhood retract} (ANR).

The \emph{weight} of a space
$Y$,
denoted by
$\TopWeight(Y)$,
is the least cardinality of a base for its topology.
For a nonzero finite measure
$\mu$
we denote the weight of its measure algebra by
$\TopWeight(\mu)$.

\subsection{Compact targets and Z-sets}
For compact targets
$A$
we use a Hilbert space to extend the constant embedding and,
for infinite compact targets,
the Hilbert cube to extend the Dirac embedding.
To prescribe the values of the embedding on
$A$
we extend a homeomorphism between two Z-sets to the whole space.
\begin{definition}\leavevmode\label{def:zset}
Let
$Y$
be a metrizable space.
A closed subset
$P$
is a \emph{Z-set} if for every continuous map
$f\colon\Qcube\to Y$,
every compatible metric on
$Y$,
denoted by
$\rho$,
and every
$\eps>0$,
there exists a continuous map
$g\colon\Qcube\to Y\setminus P$
satisfying
\[
\sup_{u\in\Qcube}\rho(f(u),g(u))<\eps.
\]
Compactness of the parameter space makes the condition independent of the compatible metric.
An embedding whose image is a closed Z-set is called a \emph{Z-embedding}.
\end{definition}

\begin{theorem}[{An application of Keller's theorem, see Banakh and Radul \cite[pp.~973, 979]{BanakhRadul}}]\leavevmode\label{thm:radon-compact}
Let
$A$
be an infinite compact metrizable space.
Then
$\ProbabilityMeasures(A)\cong\Qcube$.
\end{theorem}

We recall a criterion for Z-sets in Hilbert spaces and the theorems we use to extend homeomorphisms between them.

\begin{theorem}[{Sakai \cite[Theorem~2.8.6]{Sakai2020}}]\leavevmode\label{thm:zset-criterion}
Let
$\kappa$
be an infinite cardinal and
$P$
a closed subset of
$\HilbertSpace{\kappa}$.
Then
$P$
is a Z-set in the sense of \NamedRef{Definition}{def:zset} if and only if for every open cover of
$\HilbertSpace{\kappa}$,
say
$\mathcal U$,
there exists a continuous map
$v\colon\HilbertSpace{\kappa}\to\HilbertSpace{\kappa}\setminus P$
such that for each
$x\in\HilbertSpace{\kappa}$
the points
$x,v(x)$
belong to a common member of
$\mathcal U$.
\end{theorem}

\begin{theorem}[{Toruńczyk, see Niemiec \cite[p.~6, just before Lemma~3.2]{NiemiecEmbedding}}]\leavevmode\label{thm:hilbert-tools}
Let
$\kappa$
be an infinite cardinal and
$Y$
a completely metrizable space.
If
$\dens Y\le\kappa$,
then there exists a Z-embedding
$g\colon Y\to\HilbertSpace{\kappa}$.
\end{theorem}

\begin{theorem}[{Z-set unknotting, see Ageev, Repovš, and Ščepin \cite[Theorem~2.8]{AgeevRepovsScepin1999}}]\leavevmode\label{thm:hilbert-unknotting}
Let
$\kappa$
be an infinite cardinal and let
$P_0,P_1$
be closed Z-sets in
$\HilbertSpace{\kappa}$.
Then every homeomorphism
$u\colon P_0\to P_1$
extends to a homeomorphism of
$\HilbertSpace{\kappa}$
onto itself.
\end{theorem}

\begin{theorem}[{Sakai \cite[Proposition~3.2.10, pp.~355, 382]{Sakai2020}}]\leavevmode\label{thm:compact-hilbert-z}
Let
$\kappa$
be an infinite cardinal.
Then every compact subset of
$\HilbertSpace{\kappa}$
is a Z-set.
\end{theorem}

\subsection{A locally finite decomposition along a closed subspace}
We next approximate each point outside a closed set by a finite family of points of the set.
The estimates below will control the supports of the measures used to extend the Dirac embedding.
Dugundji (\cite[Theorem~4.1, p.~357]{Dugundji1951}) considered a metric space
$\MetricSpace{X}{\rho}$,
a nonempty closed subset
$A$,
a locally convex linear space
$L$,
and a continuous map
$f\colon A\to L$.
He constructed a continuous extension
$\widetilde f\colon X\to L$
with image contained in the convex hull of
$f(A)$.
His formula (\cite[Section~4.3, pp.~358--359]{Dugundji1951}) uses a locally finite partition of unity and convex combinations of the images of points in
$A$.
We recall a quantitative form of the decomposition suited to our distance estimates.

A family of subsets of a space
$Y$
is \emph{locally finite} if each point has a neighborhood in
$Y$
meeting only finitely many members.
A locally finite \emph{partition of unity} on
$Y$
is a family of continuous functions
$\set{\varphi_i\colon Y\to[0,1]}_{i\in J}$
whose supports form a locally finite family in
$Y$
and such that for every
$y\in Y$
we have
$\sum_{i\in J}\varphi_i(y)=1$.
It is \emph{subordinate} to an open cover
$\set{U_i}_{i\in J}$
if also
$\supp\varphi_i\subset U_i$
for every index.

\begin{theorem}[{Whitney--Dugundji decomposition, Ishiki \cite[Definition~3.1 and Theorem~3.2]{IshikiExtensor}}]\leavevmode\label{thm:whitney-dugundji}
Let
$\MetricSpace{X}{\rho}$
be a metric space and
$A\subset X$
a nonempty closed set.
Put
$Y=X\setminus A$
and define
$\delta\colon X\to[0,\infty)$
by
$\delta(x)=\rho(x,A)$.
Then there exist an index set
$J$,
a locally finite open cover of
$Y$,
denoted by
$\set{U_i}_{i\in J}$,
centers
$y_i\in Y$,
\emph{anchors}
$\Anchor{i}\in A$,
and continuous functions
$\varphi_i\colon Y\to[0,1]$
satisfying the following conditions.
\begin{enumerate}
\renewcommand*{\theenumi}{\textup{(A\arabic{enumi})}}
\renewcommand*{\labelenumi}{\theenumi}
\item\label{item:wd-balls} For every
$i\in J$
we have
\[
 U_i\subset \yoopenball{y_i}{\delta(y_i)/4}{\rho},
 \qquad \rho(y_i,\Anchor{i})\le\frac54\delta(y_i).
\]
\item\label{item:wd-positive} For every
$i\in J$
we have
$\set{x\in Y\mid\varphi_i(x)>0}\subset U_i$.
\item\label{item:wd-unity} For every
$x\in Y$
we have
$\sum_{i\in J}\varphi_i(x)=1$.
\end{enumerate}
Consequently,
$\set{\varphi_i}_{i\in J}$
is a locally finite partition of unity on
$Y$.
In particular,
each
$x\in Y$
has a neighborhood on which all but a fixed finite number of functions
$\varphi_i$
vanish.
Moreover,
if
$x\in Y$,
$\varphi_i(x)>0$,
and
$a\in A$,
then
\begin{equation}\label{eq:whitney-dugundji-anchor}
 \rho(x,\Anchor{i})<2\delta(x),\qquad
 \rho(\Anchor{i},a)<3\rho(x,a).
\end{equation}
\end{theorem}
\begin{proof}
If
$A=X$,
take
$J=\EmptySet$.
Henceforth assume that
$Y\ne\EmptySet$.
Apply the cited existence theorem with
$k=0$
and
$w=\rho$,
and restrict the resulting functions to
$Y$.
Conditions \textup{(WD1)--(WD5)} there yield the cover,
centers,
anchors,
functions,
and conditions \ref{item:wd-balls}--\ref{item:wd-unity}.
Since
$\supp\varphi_i$
in that paper denotes the set of points where the function is nonzero,
we have written the corresponding condition as \ref{item:wd-positive}.

By local finiteness each
$x\in Y$
has an open neighborhood meeting only finitely many sets
$U_i$.
Denote this neighborhood by
$V\subset Y$.
By \ref{item:wd-positive} all other functions
$\varphi_i$
vanish throughout
$V$.
Since
$V$
is open,
the closures in
$Y$
of their nonzero sets also miss
$V$.
Thus
$\set{\varphi_i}_{i\in J}$
is a locally finite partition of unity with our convention for the support.

We verify the distance estimates.
If
$\varphi_i(x)>0$,
then \ref{item:wd-balls} and \ref{item:wd-positive} imply
$\rho(x,y_i)<\delta(y_i)/4$.
Since the distance function
$\delta$
is
$1$-Lipschitz,
we obtain
\[
 \delta(y_i)\le\delta(x)+\rho(x,y_i)
 <\delta(x)+\frac14\delta(y_i),
 \qquad \delta(y_i)<\frac43\delta(x).
\]
Hence
\[
 \rho(x,\Anchor{i})\le\rho(x,y_i)+\rho(y_i,\Anchor{i})
 <\frac32\delta(y_i)<2\delta(x).
\]
For
$a\in A$
we have
$\delta(x)\le\rho(x,a)$,
so
$\rho(\Anchor{i},a)\le\rho(\Anchor{i},x)+\rho(x,a)<3\rho(x,a)$.
\end{proof}
\section{Moments, weighted normalization, and density}\label{sec:wasserstein}
In \NamedRef{Lemma}{lem:weighted-sampling} we start with an embedding into the space of probability measures with the weak topology.
We obtain an embedding into a moment space while fixing the Dirac measures.
We recall from Ishiki (\cite[Section~3]{IshikiModelTopology}) the weighted normalization used for this purpose and the density formulas needed for the existence of embeddings.
These results do not require completeness of the target.

\subsection{Convergence of moments and weighted normalization}
We first characterize convergence in the Wasserstein metric by integration against test functions.
\begin{lemma}[{Ishiki \cite[Lemma~3.2]{IshikiModelTopology}}]\leavevmode\label{lem:moment-convergence}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space.
Fix
$a_0\in A$
and
$1\le p<\infty$.
Then for
$\mu\in\WModel_{p,d}(A)$
and a sequence
$\set{\mu_n}_{n\in\Nzero}$
in
$\WModel_{p,d}(A)$,
the following conditions are equivalent.
\begin{enumerate}
\renewcommand*{\theenumi}{\textup{(B\arabic{enumi})}}
\renewcommand*{\labelenumi}{\theenumi}
\item\label{item:moment-w} We have
$\WModel_{p}[d](\mu_n,\mu)\to0$.
\item\label{item:moment-weak} The measures
$\mu_n$
converge weakly to
$\mu$
and
$\int_A d(a,a_0)^p\,d\mu_n(a)\to\int_A d(a,a_0)^p\,d\mu(a)$.
\item\label{item:moment-tests} For every continuous function
$\varphi\colon A\to\R$
such that for some constant
$C\ge0$
and all
$a\in A$
we have
$\abs{\varphi(a)}\le C(1+d(a,a_0)^p)$,
we have
$\int_A\varphi\,d\mu_n\to\int_A\varphi\,d\mu$.
\end{enumerate}
\end{lemma}

In \NamedRef{Lemma}{lem:component-w-metrics} we use \ref{item:moment-tests} to compare the topologies induced by two Wasserstein metrics.
Incorporating the growth bound in \ref{item:moment-tests} into the density of a measure leads to the following normalization.
Lacker introduced his notation for Wasserstein metrics on separable metric spaces (\cite[arXiv v3, p.~4, Eq.~(2.1)]{Lacker2015}) and observed that the map
$\MeasureMap_{p,d}$
below is a homeomorphism (\cite[arXiv v3, Appendix~A, p.~29, paragraph following Proposition~A.1]{Lacker2015}).
We use a version for arbitrary metric spaces in which both the probability measures and their couplings are Radon.
\begin{theorem}[{Ishiki \cite[Theorem~3.3]{IshikiModelTopology}}]\leavevmode\label{thm:weighted-w}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space.
Fix
$a_0\in A$
and
$1\le p<\infty$.
Define the weight
$w\colon A\to[1,\infty)$
by
$w(a)=1+d(a,a_0)^p$
and write
$w^{-1}(a)=1/w(a)$.
Define the maps
\[
 \MeasureMap_{p,d}\colon \WModel_{p,d}(A)\to\ProbabilityMeasures(A),\qquad \InverseMeasureMap_{p,d}\colon\ProbabilityMeasures(A)\to \WModel_{p,d}(A)
\]
for
$\mu\in \WModel_{p,d}(A)$
and
$\nu\in\ProbabilityMeasures(A)$
by
\begin{equation}\label{eq:weighted-w}
\MeasureMap_{p,d}\mu=\frac{w\mu}{\int_Aw\,d\mu},
\qquad
\InverseMeasureMap_{p,d}\nu=\frac{w^{-1}\nu}{\int_Aw^{-1}\,d\nu}.
\end{equation}
Then
$\MeasureMap_{p,d}$
and
$\InverseMeasureMap_{p,d}$
are mutually inverse homeomorphisms fixing every Dirac measure.
\end{theorem}

\subsection{Densities of the two target spaces}
In \NamedRef{Theorems}{thm:noncomplete-relative} and \ref{thm:noncomplete-constants},
if
$X$
embeds into the target,
then the density of the target is at least that of
$X$.
We record the densities of the two targets.

\begin{lemma}[{Ishiki \cite[Lemma~3.7]{IshikiModelTopology}}]\leavevmode\label{lem:model-density}
Let
$\MetricSpace{A}{d}$
be a metric space and let
$1\le p<\infty$.
If
$A$
has at least two points,
then
$\dens \WModel_{p,d}(A)=\kappa_A$.
\end{lemma}

\begin{lemma}[{Ishiki \cite[Lemma~3.9]{IshikiModelTopology}}]\leavevmode\label{lem:function-density}
Let
$\MetricSpace{A}{d}$
be a metric space with at least two points,
let
$Q$
be a Polish space,
and let
$1\le p<\infty$.
If
$\lambda$
is an atomless Borel probability measure on
$Q$,
then
$\dens \LModel^p_{\lambda,d}(Q,A)=\kappa_A$.
\end{lemma}
\section{Distributions, time changes, and completeness}\label{sec:measurable}
We use a time change on the standard interval.
The product probability space used in \NamedRef{Main Theorem}{thm:main-functions},
however,
need not be Polish.
We first recall results on strongly measurable maps from Ishiki (\cite[Section~4]{IshikiModelTopology}) and prove a distance estimate for the map taking a function on a compact Hausdorff space to its distribution.

Put
$I=[0,1]$
and let
$m$
be Lebesgue probability measure.
For spaces over
$(I,m)$
we omit the measure subscript.

\subsection{Strongly measurable maps and their distributions}

We extend the definition of the integral metric from Polish probability spaces to arbitrary probability spaces.
Strong measurability allows us to work with representatives whose images are separable.

\begin{definition}\leavevmode\label{def:strong-probability-model}
Let
$\MeasuredSpace{P}{\mathcal F}{\lambda}$
be a probability space and
$A$
a nonempty metrizable space.
We consider measurability and integration with respect to the completion of
$\lambda$,
also denoted by
$\lambda$.
A map
$f\colon P\to A$
is \emph{strongly measurable} if it is almost everywhere the limit of a sequence of measurable maps with finite ranges.
We identify strongly measurable maps agreeing almost everywhere and equip their space
$M_\lambda(P,A)$
with the topology of convergence in measure.
Let
$d\in\yometsp{A}$,
$a_0\in A$,
and
$1\le p<\infty$.
The condition
$\int_P d(f(x),a_0)^p\,d\lambda(x)<\infty$
on
$f\in M_\lambda(P,A)$
defines the subspace
$\LModel^p_{\lambda,d}(P,A)$.
The integral metric
$\LModel_p[d]$
on this space is defined as in \NamedRef{Definition}{def:metric-models} with
$Q$
replaced by
$P$.
The \emph{essential range}
$\essran f$
consists of all points
$a\in A$
such that for every open neighborhood
$U$
of the point,
we have
$\lambda(f^{-1}(U))>0$.
We continue to write
$Q$
for a Polish space and use
$P$
for an arbitrary probability space.
\end{definition}

\begin{lemma}[{Ishiki \cite[Lemma~4.2]{IshikiModelTopology}}]\leavevmode\label{lem:essential-range}
Let
$\MeasuredSpace{P}{\mathcal F}{\lambda}$
be a probability space and
$A$
a nonempty metrizable space.
If
$f\colon P\to A$
is strongly measurable,
then
$\essran f$
is a closed separable set in which
$f$
takes its values almost everywhere.
\end{lemma}

\begin{lemma}[{Ishiki \cite[Lemma~4.5]{IshikiModelTopology}}]\leavevmode\label{lem:strong-separable}
Let
$\MeasuredSpace{P}{\mathcal F}{\lambda}$
be a probability space,
$\MetricSpace{A}{d}$
a nonempty metric space,
and
$f\colon P\to A$
a measurable map.
Then
$f$
is strongly measurable if and only if there exists a null set
$N\subset P$
such that
$f(P\setminus N)$
is separable.
\end{lemma}

By \NamedRef{Lemma}{lem:strong-separable},
on any Polish space
$Q$
the conventions in \NamedRef{Definition}{def:metric-models} and \NamedRef{Definition}{def:strong-probability-model} agree.

A topological space is \emph{$\sigma$-compact} if it is a countable union of compact sets.

\begin{lemma}[{Ishiki \cite[Lemma~4.4]{IshikiModelTopology}}]\leavevmode\label{lem:strong-radon-host}
Let
$P$
be a compact Hausdorff space,
$\lambda$
the completion of a Radon probability measure on it,
and
$A$
a nonempty metrizable space.
If
$f\colon P\to A$
is strongly measurable,
then
$f\Pushforward\lambda$
is a Radon probability measure on
$A$
and there exists a
$\sigma$-compact
set
$K\subset A$
such that
$(f\Pushforward\lambda)(K)=1$.
\end{lemma}

To compare the integral and Wasserstein metrics we apply \NamedRef{Lemma}{lem:strong-radon-host} to a pair of maps.
Their joint distribution is a coupling of their distributions.
\begin{lemma}\leavevmode\label{lem:law-contraction}
Let
$P$
be a compact Hausdorff space,
$\lambda$
the completion of a Radon probability measure on it,
and
$\MetricSpace{A}{d}$
a nonempty metric space.
Let
$1\le p<\infty$.
Then the map
\[
 \Law\colon\LModel^p_{\lambda,d}(P,A)\to\WModel_{p,d}(A),\qquad
 \Law(f)=f\Pushforward\lambda
\]
is
$1$-Lipschitz.
\end{lemma}
\begin{proof}
Take
$f,g\in\LModel^p_{\lambda,d}(P,A)$
and denote their representatives by the same letters.
Changing their values on a null set does not change their distributions.
By \NamedRef{Lemma}{lem:strong-radon-host},
$\Law(f)$
is a Radon probability measure,
and for any
$a_0\in A$
we have
\[
 \int_A d(a,a_0)^p\,d\Law(f)(a)
 =\int_P d(f(u),a_0)^p\,d\lambda(u)<\infty.
\]
The same holds for
$\Law(g)$.
For
$f,g$
take sequences of measurable maps with finite ranges,
denoted by
$\set{f_n}_{n\in\Nzero}$
and
$\set{g_n}_{n\in\Nzero}$,
converging almost everywhere to the respective maps.
Each
$(f_n,g_n)$
is measurable with finite range,
and the pairs converge to
$(f,g)$
off the union of the two exceptional null sets.
Thus
$(f,g)\colon P\to A\times A$
is strongly measurable.
By \NamedRef{Lemma}{lem:strong-radon-host} again,
$\pi=(f,g)\Pushforward\lambda$
is a Radon probability measure.
Its marginals are
$\Law(f),\Law(g)$,
so
\[
 \WModel_p[d](\Law(f),\Law(g))^p
 \le\int_{A\times A}d(a,b)^p\,d\pi(a,b)
 =\LModel_p[d](f,g)^p.
\]
Taking the
$p$th root of both sides proves the assertion.
\end{proof}

\subsection{Time changes and distributions}
We can realize the normalization in \NamedRef{Theorem}{thm:weighted-w} by changing the amount of time a function on the interval spends in each set.
We shall use the inverse time change.

\begin{theorem}[{Ishiki \cite[Theorem~4.10]{IshikiModelTopology}}]\leavevmode\label{thm:time-change}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space.
Fix
$a_0\in A$
and
$1\le p<\infty$.
Then there exist mutually inverse homeomorphisms
\[
 \ClockMap_{p,d}\colon\LModel^p_d(I,A)\to M(I,A),\qquad
 \InverseClockMap_{p,d}\colon M(I,A)\to\LModel^p_d(I,A)
\]
fixing all constants and preserving the set of classes of functions with finite range.
Define
$\Law\colon M(I,A)\to\ProbabilityMeasures(A)$
by
$\Law(h)=h\Pushforward m$.
On
$\LModel^p_d(I,A)$
restrict the codomain to
$\WModel_{p,d}(A)$.
These homeomorphisms and the normalization in \NamedRef{Theorem}{thm:weighted-w} satisfy,
for
$f\in\LModel^p_d(I,A)$
and
$g\in M(I,A)$,
\begin{equation}\label{eq:clock-law}
 \Law(\ClockMap_{p,d}f)=\MeasureMap_{p,d}(\Law(f)),\qquad
 \Law(\InverseClockMap_{p,d}g)=\InverseMeasureMap_{p,d}(\Law(g)).
\end{equation}
\end{theorem}

In \NamedRef{Lemma}{lem:weighted-sampling} we first prescribe the distribution of a function on the interval and then use the second identity in \eqref{eq:clock-law} to normalize the measure and change time simultaneously.

\subsection{Change of domain and constant embeddings for compact targets}
In \NamedRef{Theorem}{thm:common-binary-lp} we transfer a family of functions on a space with countably many Bernoulli coordinates to the standard interval.
We can choose the isomorphism of the domains before the metric on the target and the exponent.
We first take an isomorphism on Borel sets and use the completed measures when transferring functions.

We use the measure space isomorphism of Bogachev (\cite[Definition~9.2.1 and Theorem~9.2.2, p.~275]{Bogachev}) in a form restricted to Borel sets of full measure.

\begin{theorem}[{Ishiki \cite[Theorem~4.11]{IshikiModelTopology}}]\leavevmode\label{thm:standard-atomless}
Let
$Q$
be a Polish space and
$\lambda$
a Borel probability measure on
$Q$.
If
$\lambda$
is atomless,
then there exist Borel sets
$Q_0\subset Q$
and
$I_0\subset I$
of full measure and a Borel bijection
$\theta\colon Q_0\to I_0$
with Borel inverse such that
on
$I_0$
we have equality of Borel measures
$\theta\Pushforward(\lambda\restr_{Q_0})=m\restr_{I_0}$.
\end{theorem}

\begin{lemma}[{Ishiki \cite[Lemma~4.12]{IshikiModelTopology}}]\leavevmode\label{lem:domain-transfer}
Let
$Q$
be a Polish space and
$\lambda$
an atomless Borel probability measure on
$Q$.
Let
$\theta\colon Q_0\to I_0$
be the isomorphism of \NamedRef{Theorem}{thm:standard-atomless}.
Then for every nonempty metrizable space
$A$,
pullback by
$\theta$
induces a homeomorphism
\[
 U\colon M(I,A)\to M_\lambda(Q,A)
\]
fixing constants and satisfying,
for every
$h\in M(I,A)$,
the identity
$(Uh)\Pushforward\lambda=h\Pushforward m$.
Moreover,
for every
$d\in\yometsp{A}$
and
$1\le p<\infty$
the restriction of
$U$,
\[
 U_{p,d}\colon\LModel^p_d(I,A)\to\LModel^p_{\lambda,d}(Q,A),
\]
is an isometric isomorphism.
\end{lemma}

We next recall the characterization of the topological type used to extend the constant embedding for a compact target.

\begin{theorem}[{Ishiki \cite[Theorem~4.13]{IshikiModelTopology}}]\leavevmode\label{thm:l-recognition}
Let
$Q$
be a Polish space and
$\lambda$
an atomless Borel probability measure on
$Q$.
Let
$A$
be a metrizable space with at least two points,
and fix
$d\in\yometsp{A}$
and
$1\le p<\infty$.
Then
\[
\LModel^p_{\lambda,d}(Q,A)\cong\HilbertSpace{\kappa_A}
\]
if and only if
$A$
is completely metrizable.
\end{theorem}

In the proof of \NamedRef{Theorem}{thm:noncomplete-constants},
when
$A$
is compact we take
$Q=I$
and
$\lambda=m$
and apply \NamedRef{Theorem}{thm:l-recognition}.

\subsection{Completeness of the metrics to be pulled back}
In \NamedRef{Proposition}{prop:common-marker-closed},
when the input metric
$d$
itself is complete,
we deduce completeness of the pullback metrics from closedness of the images.
Here the measure on the domain of the functions may have atoms.

\begin{lemma}[{Ishiki \cite[Lemma~4.17]{IshikiModelTopology}}]\leavevmode\label{lem:lp-completeness}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space,
$(Q,\lambda)$
a probability space as in \NamedRef{Definition}{def:metric-models},
and
$1\le p<\infty$.
Then
$\MetricSpace{\LModel^p_{\lambda,d}(Q,A)}{\LModel_{p}[d]}$
is complete if and only if
$\MetricSpace{A}{d}$
is complete.
\end{lemma}

For the space of probability measures we use the following theorem.
\begin{theorem}[{Mardare--Panangaden--Plotkin \cite[Theorem~2.7, p.~7]{MardarePanangadenPlotkin2018}}]\leavevmode\label{thm:w-complete}
Let
$\MetricSpace{Y}{\rho}$
be a nonempty metric space and let
$1\le p<\infty$.
If
$\rho$
is complete,
then
$\MetricSpace{\WModel_{p,\rho}(Y)}{\WModel_p[\rho]}$
is complete.
\end{theorem}
\section{Density criteria for extending embeddings}\label{sec:relative-noncomplete}
We fix a compatible metric
$d$
and a finite exponent
$p$
and study extensions of the Dirac and constant embeddings along a closed inclusion
$A\subset X$.
We first construct a weakly continuous family of measures separating points and realize them as the distributions of functions on the interval.
We then apply weighted normalization and a time change so that both families satisfy the moment condition.
In \NamedRef{Section}{sec:common-noncomplete} we use the discrete code of \NamedRef{Lemma}{lem:mesh-code} from this construction to obtain embeddings independent of
$d,p$.

\begin{theorem}\leavevmode\label{thm:noncomplete-relative}
Let
$X$
be a metrizable space,
$A\subset X$
a nonempty closed subspace,
$d\in\yometsp{A}$,
and
$1\le p<\infty$.
If
$A$
is noncompact,
then the Dirac embedding extends to an embedding
$J\colon X\to \WModel_{p,d}(A)$
if and only if
$\dens X\le\kappa_A$.
\end{theorem}

For the constant embedding we can also treat compact targets with at least two points.
\begin{theorem}\leavevmode\label{thm:noncomplete-constants}
Let
$X$
be a metrizable space,
$A\subset X$
a nonempty closed subspace,
$d\in\yometsp{A}$,
and
$1\le p<\infty$.
If
$A$
has at least two points,
then the constant embedding extends to an embedding
$F\colon X\to \LModel^p_d(I,A)$
if and only if
$\dens X\le\kappa_A$.
\end{theorem}

Recall that
$\kappa_A=\max\set{\aleph_0,\dens A}$.
If
$A$
is a singleton,
both targets are singletons,
so an extension exists only when
$X=A$.
Neither theorem requires
$A$
to be Borel in the metric completion of
$\MetricSpace{A}{d}$
or requires
$A$
to be completely metrizable.
We prove the two theorems in Subsection~\ref{subsec:proof-noncomplete-relative} on pages \pageref{proof:noncomplete-relative} and \pageref{proof:noncomplete-constants},
respectively.

Necessity follows from \NamedRef{Lemmas}{lem:model-density} and \ref{lem:function-density}.
For sufficiency,
if
$A$
is compact,
we use theorems on Z-sets in Hilbert space to extend the constant embedding.
If
$A$
is noncompact,
we first represent each point of
$X$
by a probability vector on a discrete set.
We then place point masses so that the coordinates can be recovered from a measure on
$A$.
Finally,
we use a realization on the interval to extend both embeddings.

\subsection{Discrete codes and local choices of anchors}

We introduce notation for probability vectors.
For a set
$E$
we denote by
$\ell^1(E)$
the space of functions
$v\colon E\to\R$
satisfying
\[
 \norm{v}_1=\sum_{e\in E}\abs{v(e)}<\infty.
\]
We call
$\norm{v}_1$
its \emph{$\ell^1$
norm}.
A sum of nonnegative terms over an arbitrary index set means the supremum of its finite partial sums.
We identify a Radon probability measure on a discrete set
$E$
with a nonnegative vector of sum
$1$
in
$\ell^1(E)$.
At most countably many coordinates are positive.
More generally,
for measures
$\mu,\nu$
each concentrated on a countable subset of a fixed set
$C\subset A$
we use the \emph{total variation distance}
\[
 \norm{\mu-\nu}_{\TV}
 =\sum_{c\in C}\abs{\mu(\set{c})-\nu(\set{c})}.
\]
At most countably many summands on the right are nonzero.
Concentration on a countable subset need not imply that the topological support is countable.
On a discrete set we write
$\eta_x(e)=\eta_x(\set{e})$.

\begin{lemma}\leavevmode\label{lem:mesh-code}
Let
$\MetricSpace{X}{\rho}$
be a metric space and put
$\kappa=\max\set{\aleph_0,\dens X}$.
Then there exist a discrete set of cardinality at most
$\kappa$,
denoted by
$E$,
and an embedding
$\eta\colon X\to\ProbabilityMeasures(E)$
for the total variation distance with the following properties.
Write
$\eta_x=\eta(x)$.
Fix a point
$x\in X$
and a sequence in
$X$,
say
$\set{x_j}_{j\in\Nzero}$.
If for every
$e\in E$
we have
$\eta_{x_j}(\set{e})\to\eta_x(\set{e})$,
then
$x_j\to x$.
Moreover,
if
$\rho$
is complete,
then
$\eta(X)$
is closed in
$\ell^1(E)$.
We call such a map
$\eta$
a \emph{discrete code}.
\end{lemma}
\begin{proof}
If
$X$
is empty,
take the empty map.
For each
$n\in\Nzero$,
paracompactness of metric spaces yields a locally finite partition of unity subordinate to a cover by open balls of diameter less than
$2^{-n}$.
Denote it by
$\set{\varphi_{n,i}\colon X\to[0,1]}_{i\in I_n}$
and discard identically zero terms.
Each open set
$U_{n,i}=\set{x\in X\mid\varphi_{n,i}(x)>0}$
meets a fixed dense set.
For each
$n$
every point belongs to only finitely many sets
$U_{n,i}$.
Taking a dense set of cardinality
$\dens X$,
we obtain
$\Card(I_n)\le\kappa$.

The discrete set
$E=\set{(n,i)\mid n\in\Nzero,\ i\in I_n}$
has cardinality at most
$\kappa$.
Define
$\eta\colon X\to\ProbabilityMeasures(E)$
by
\[
 \eta_x(n,i)=2^{-(n+1)}\varphi_{n,i}(x).
\]
The mass at level
$n$
is
$2^{-(n+1)}$
and the total mass is
$1$.
Only finitely many coordinates at each level are positive,
so
$\eta_x$
is a Radon probability measure concentrated on a countable set.
By local finiteness the restriction to finitely many levels is continuous in the norm of
$\ell^1$.
The total mass at levels
$n\ge N$
is independent of
$x$
and equals
$2^{-N}$.
Hence the restriction of
$\eta_x-\eta_y$
to these levels has norm in
$\ell^1$
bounded,
for all
$x,y\in X$,
by
$2^{1-N}$.
Thus
$\eta$
is continuous in total variation.

Assume that
$\eta_{x_j}$
converges coordinatewise to
$\eta_x$.
For each
$n$,
choose an index satisfying
$\varphi_{n,i}(x)>0$,
say
$i$.
For all sufficiently large
$j$
we have
$x_j,x\in U_{n,i}$,
whence
$\rho(x_j,x)<2^{-n}$.
Thus
$x_j\to x$.
In particular,
if
$\eta_y=\eta_x$,
then applying this assertion to the constant sequence
$x_j=y$
yields
$y=x$.
Since convergence in total variation implies coordinatewise convergence,
$\eta$
has a continuous inverse on its image.

Now assume that
$\rho$
is complete and
$\eta_{x_j}\to v$
in
$\ell^1(E)$.
The limit
$v$
is nonnegative.
The sum over each level is continuous in the norm of
$\ell^1$,
so level
$n$
has positive mass
$2^{-(n+1)}$.
Choosing one positive coordinate at this level,
we see that all sufficiently late terms of the sequence belong to the corresponding
$U_{n,i}$.
Since this holds for every
$n$,
the sequence
$\set{x_j}_{j\in\Nzero}$
is Cauchy.
By completeness it has a limit
$x\in X$,
and continuity in total variation implies
$v=\eta_x$.
Thus
$\eta(X)$
is closed in
$\ell^1(E)$.
\end{proof}

We next approximate points of
$A$
using measures supported on finitely many nearby points.
We arrange that the integrals of functions detecting a prescribed closed discrete set can be nonzero only near that set.

\begin{lemma}\leavevmode\label{lem:localized-anchors}
Let
$\MetricSpace{X}{\rho}$
be a metric space,
$A\subset X$
a nonempty closed set,
$D\subset A$
a closed discrete set,
and
$a_0\in A\setminus D$.
Let
$W\subset X$
be any open neighborhood of
$D$.
Then there exist a locally finite family of pairwise disjoint open neighborhoods
$\set{U_b}_{b\in D}$
of the corresponding points of
$D$,
continuous functions
$\set{h_b\colon X\to[0,1]}_{b\in D}$,
a weakly continuous map
$\mu\colon X\to\ProbabilityMeasures(A)$,
an open neighborhood
$O$
of
$A$,
and a continuous function
$\lambda\colon X\to[0,1]$
with the following properties.
Write
$\mu_x=\mu(x)$
for
$x\in X$.
For each
$b\in D$
we have
\[
 h_b(b)=1,\qquad \supp h_b\subset U_b\subset W\setminus\set{a_0}.
\]
For every
$a\in A$
we have
$\mu_a=\DiracProbability_a$.
On
$X\setminus A$
the map
$\mu$
takes values in the measures of finite support and is continuous in total variation.
If
$\int_A h_b\,d\mu_x\ne0$,
then
$x\in U_b$.
Thus for each
$x$
there is at most one such
$b$.
The function
$\lambda$
satisfies
$\lambda\restr_A=1$
and
$\lambda\restr_{X\setminus O}=0$.
For each
$x\in V=O\setminus A$
there is a probability measure
$m_x$
of finite support obtained from a locally finite partition of unity such that for every
$b\in\supp m_x$
we have
\[
 \mu_x=\lambda(x)m_x+(1-\lambda(x))\DiracProbability_{a_0},
 \qquad \rho(x,b)<2\rho(x,A).
\]
For
$x\in X\setminus O$
we have
$\mu_x=\DiracProbability_{a_0}$.
\end{lemma}
\begin{proof}
For each
$b\in D$
choose
$s_b>0$
such that
$\yoopenball{b}{4s_b}{\rho}\subset W\setminus\set{a_0}$
and for every
$c\in D\setminus\set{b}$
we have
$4s_b<\rho(b,c)$.
Put
$U_b=\yoopenball{b}{s_b}{\rho}$.
These sets are pairwise disjoint.
If
$D\ne\EmptySet$
and
$x\notin D$,
put
$r=\rho(x,D)>0$.
If
$\yoopenball{x}{r/4}{\rho}$
meets
$U_b$,
then
$r\le\rho(x,b)<r/4+s_b$,
so
$s_b>3r/4$.
If this ball meets another set
$U_{c}$,
then
\[
 \rho(b,c)<s_b+s_{c}+r/2<4\max\set{s_b,s_{c}},
\]
contrary to the choice of the radii.
At each point of
$D$
we can use its own neighborhood
$U_b$.
Hence the family is locally finite.
Put
$h_b(x)=\max\set{0,1-2\rho(x,b)/s_b}$
and
$K_b=\supp h_b$.
Then
$K_b$
is a closed subset of
$U_b$.
Define
$\delta\colon X\to[0,\infty)$
by
$\delta(x)=\rho(x,A)$.
Take the locally finite partition of unity of \NamedRef{Theorem}{thm:whitney-dugundji},
denoted by
$\set{\varphi_i\colon X\setminus A\to[0,1]}_{i\in J}$,
and its anchors
$\Anchor{i}\in A$.
By \eqref{eq:whitney-dugundji-anchor},
if
$\varphi_i(x)>0$,
then
$\rho(x,\Anchor{i})<2\delta(x)$.
Define
$m\colon X\setminus A\to\ProbabilityMeasures(A)$
by
\[
 m_x=\sum_{i\in J}\varphi_i(x)\DiracProbability_{\Anchor{i}}.
\]
By local finiteness,
$m_x$
has finite support and
$m$
is continuous in total variation.

We localize the contributions to the integrals of
$h_b$.
Since the family
$\set{K_b}_{b\in D}$
of closed sets is locally finite and pairwise disjoint,
for each
$a\in A$
we can choose
$r_a>0$
so that
$\yoopenball{a}{3r_a}{\rho}$
meets at most one
$K_b$
and,
if it does,
the ball lies in
$U_b$.
Put
$O=\bigcup_{a\in A}\yoopenball{a}{r_a}{\rho}$
and
$V=O\setminus A$.
If
$x\in \yoopenball{a}{r_a}{\rho}\setminus A$
and
$\varphi_i(x)>0$,
then
\[
 \rho(\Anchor{i},a)<2\delta(x)+\rho(x,a)\le3\rho(x,a)<3r_a.
\]
Hence the support of
$m_x$
lies in
$\yoopenball{a}{3r_a}{\rho}$.
Thus
$\int_A h_b\,dm_x\ne0$
holds for at most one
$b$,
in which case
$x\in U_b$.

By Urysohn's lemma the conditions
$\lambda\restr_A=1$
and
$\lambda\restr_{X\setminus O}=0$
can be satisfied by a continuous function
$\lambda\colon X\to[0,1]$.
Define
$\mu\colon X\to\ProbabilityMeasures(A)$
by putting,
for
$a\in A$,
$\mu_a=\DiracProbability_a$
and,
for
$x\in X\setminus A$,
\[
 \mu_x=\lambda(x)m_x+(1-\lambda(x))\DiracProbability_{a_0}.
\]
Since
$h_b(a_0)=0$,
the property of the integrals proved on
$V$
is preserved.
On
$X\setminus O$
we have
$\mu_x=\DiracProbability_{a_0}$,
and on
$A$
the assertion follows from the disjointness of the sets
$K_b$.
On
$X\setminus A$
the finite support and continuity in total variation follow from the properties of
$m$
and
$\lambda$.
For weak continuity we use the extension formula of Dugundji (\cite[Section~4.3, p.~359]{Dugundji1951}).
Let
$h\colon A\to\R$
be bounded and continuous.
On
$X\setminus A$
take the function
$x\mapsto\sum_i\varphi_i(x)h(\Anchor{i})$,
and on
$A$
take
$h$.
Denote the resulting function by
$\widetilde h\colon X\to\R$.
By \eqref{eq:whitney-dugundji-anchor},
as
$x\to a\in A$,
for every active term with
$\varphi_i(x)>0$
we have,
for its index
$i$,
the bound
$\rho(\Anchor{i},a)<3\rho(x,a)$.
The coefficients are nonnegative and sum to one.
Hence
\[
 \abs{\widetilde h(x)-h(a)}
 \le \max_{i\in J,\,\varphi_i(x)>0}
     \abs{h(\Anchor{i})-h(a)}\to0.
\]
Together with local finiteness off
$A$,
this shows that
$\widetilde h$
is continuous.
For every
$x\in X$
we have
\[
 \int_Ah\,d\mu_x=\lambda(x)\widetilde h(x)+(1-\lambda(x))h(a_0).
\]
The right hand side is continuous.
Thus
$\mu$
is weakly continuous.
\end{proof}

We next consider the case in which no closed discrete subset has cardinality equal to the density.
For a cardinal
$\kappa$,
its \emph{cofinality}
$\cofinality(\kappa)$
is the least cardinality of a cofinal subset of
$\kappa$
viewed as an initial ordinal.
Such a subset contains an element at least as large as each prescribed
$\alpha<\kappa$.

In a metric space
$\MetricSpace{A}{d}$,
for
$\eps>0$,
a set whose distinct points are at distance at least
$\eps$
is said to be \emph{$\eps$-separated}.
A set is \emph{separated} if for some
$\eps>0$
it is
$\eps$-separated.

\begin{lemma}\leavevmode\label{lem:small-reservoir}
Let
$\MetricSpace{A}{d}$
be a metric space of density
$\kappa>\aleph_0$.
If
$\cofinality(\kappa)=\aleph_0$
and
$A$
has no closed discrete subset of cardinality
$\kappa$,
then in
$A$
there exist an open set
$G$
and a countably infinite set closed and discrete in
$A$,
denoted by
$T$,
such that
\[
 T\subset G,\qquad \dens G<\kappa,\qquad \dens(A\setminus G)=\kappa.
\]
\end{lemma}
\begin{proof}
Since
$\cofinality(\kappa)=\aleph_0$,
fix a strictly increasing sequence of infinite cardinals cofinal in
$\kappa$,
denoted by
$\set{\kappa_n}_{n\in\Nzero}$,
with
$\kappa_n<\kappa$.
Denote the set of points all of whose neighborhoods have density
$\kappa$
by
$H$.
Its complement is open,
so
$H$
is closed.
We prove that
$H$
is compact.
For the sake of contradiction,
suppose that
$H$
is noncompact.
Then in
$H$
we can take a countably infinite closed discrete set
$\set{h_n}_{n\in\Nzero}$
and surround its points in
$A$
by a locally finite family of pairwise disjoint open sets
$U_n$.
Each
$U_n$
has density
$\kappa$.
In each
$U_n$
choose a separated set of cardinality
$\kappa_n$,
denoted by
$S_n$.
To see that this is possible,
for each
$j$
take in
$U_n$
a maximal
$2^{-j}$-separated
set
$M_j$.
Since
$\bigcup_jM_j$
is dense,
we have
$\kappa\le\max\set{\aleph_0,\sup_j\Card(M_j)}$.
If every
$\Card(M_j)$
were less than
$\kappa_n$,
the right hand side would be at most
$\kappa_n$,
contradicting
$\kappa_n<\kappa$.
Thus some
$M_j$
contains a subset of cardinality
$\kappa_n$.
Each
$S_n$
is closed and discrete in
$A$,
and local finiteness implies that
$\bigcup_n S_n$
is also closed and discrete.
Its cardinality is
$\kappa$,
a contradiction.
Hence
$H$
is compact and in particular separable.

Since
$H$
is separable,
$\dens(A\setminus H)=\kappa$.
As before,
in
$A\setminus H$
choose for each
$j\in\Nzero$
a maximal
$2^{-j}$-separated
set.
If all these sets were countable,
their union would be countable and dense,
a contradiction.
Thus for some
$\eps>0$
there exists an uncountable
$\eps$-separated
set
$S\subset A\setminus H$.
For each
$s\in S$
choose an open neighborhood
$V_s$
in
$A$
satisfying
$\dens V_s<\kappa$.
Since
$S=\bigcup_{n\in\Nzero}\set{s\in S\mid\dens V_s\le\kappa_n}$,
at least one set on the right is uncountable.
Fix its index
$n$
and take a countably infinite subset
$T$
of that set.
For each
$s\in T$
choose an open set
$U_s$
with
$s\in U_s\subset V_s$
and put
$G=\bigcup_{s\in T}U_s$.
Since
$T$
is
$\eps$-separated,
it is closed and discrete in
$A$.
Each
$U_s$
is open in
$V_s$.
In
$V_s$
take a dense set
$D_s$
with
$\Card(D_s)\le\kappa_n$.
Then
$D_s\cap U_s$
is dense in
$U_s$.
Consequently
$\bigcup_{s\in T}(D_s\cap U_s)$
is dense in
$G$,
so
$\dens G\le\kappa_n<\kappa$.
Finally,
if
$\dens(A\setminus G)<\kappa$,
taking the union of two dense sets yields
\[
 \dens A\le\max\set{\aleph_0,\dens G,\dens(A\setminus G)}<\kappa,
\]
contrary to
$\dens A=\kappa$.
Hence
$\dens(A\setminus G)=\kappa$.
\end{proof}

\subsection{Relative embeddings for the weak topology}

For a probability measure
$\sigma$
on
$A$
and a bounded continuous function
$h\colon A\to\R$
write
$\sigma(h)=\int_A h\,d\sigma$.
For
$h\colon X\to\R$
put
$\sigma(h)=\sigma(h\restr_A)$.

We replace the code of the preceding subsection by point masses in
$A$.
Noncompactness provides points at which we can recover the code and distinguish it from the contribution of the anchors.

\begin{theorem}\leavevmode\label{thm:noncomplete-weak-relative}
Let
$X$
be a metrizable space and
$A\subset X$
a closed noncompact subspace.
If
$\dens X\le\kappa_A=\max\set{\aleph_0,\dens A}$,
then the identities
$\zeta_a=\DiracProbability_a$
on the subspace can be realized by an embedding
$\zeta\colon X\to\ProbabilityMeasures(A)$.
Moreover,
we can choose a fixed set
$C\subset A$
such that for
$x\notin A$
the measure
$\zeta_x$
is concentrated on a countable subset of
$C$
and such that
$\zeta$
is continuous in total variation off the subspace.
\end{theorem}
\begin{proof}
If
$X=A$,
use the Dirac embedding.
Assume that
$X\setminus A\ne\EmptySet$
and fix on
$X$
a compatible metric
$\rho$.
Take a discrete code as in \NamedRef{Lemma}{lem:mesh-code},
denoted by
$\eta\colon X\to\ProbabilityMeasures(E)$.
In both cases below we assign a weight to each copy of the code.
For
$k\in\Nzero$
put
$w_k=2^{-(k+1)}$.
Then
$w_k>0$
and
$\sum_{k=0}^\infty w_k=1$.

First assume that
$A$
has a closed discrete set of cardinality
$\kappa_A$,
denoted by
$D$.
Removing a single point
$a_0$
preserves the cardinality,
so we may assume
$a_0\notin D$.
In
$D$
place,
for each
$k\in\Nzero$,
a copy of
$E$,
denoted by
$\set{b_{k,e}\mid e\in E}$,
with the copies pairwise disjoint.
Discard the unused points.
Apply \NamedRef{Lemma}{lem:localized-anchors} with
$W=X$
to obtain
$U_b,h_b,\mu,\lambda$.
Define
$H_k\colon X\to[0,1]$
by
$H_k(x)=\sum_{e\in E}h_{b_{k,e}}(x)$.
By local finiteness and disjointness of the neighborhoods,
$H_k$
is a continuous function with values in
$[0,1]$.
Define
$\nu\colon X\to\ProbabilityMeasures(A)$,
$t\colon X\to[0,1/2]$,
and
$\zeta\colon X\to\ProbabilityMeasures(A)$
for
$x\in X$
by
\[
 \nu_x=\sum_{k\in\Nzero}w_k\sum_{e\in E}\eta_x(e)\DiracProbability_{b_{k,e}},
 \qquad t_x=\min\set{1/2,\rho(x,A)+1-\lambda(x)},
\]
\[
 \zeta_x=(1-t_x)\mu_x+t_x\nu_x.
\]
The code coordinates occupy distinct points,
and
$\sum_k w_k=1$.
Thus for
$x,y\in X$
we have
\[
 \norm{\nu_x-\nu_y}_{\TV}
 =\sum_kw_k\sum_e\abs{\eta_x(e)-\eta_y(e)}=\norm{\eta_x-\eta_y}_1.
\]
Consequently
$\nu$
is continuous in total variation and each measure is concentrated on a countable set.
For
$x,y$
in
$X\setminus A$
the estimate
\[
 \norm{\zeta_x-\zeta_y}_{\TV}
 \le\norm{\mu_x-\mu_y}_{\TV}
   +\norm{\nu_x-\nu_y}_{\TV}+2\abs{t_x-t_y}
\]
implies continuity in total variation.
At
$a\in A$
we have
$t_a=0$
and for every bounded continuous function
$h\colon A\to\R$
we obtain as
$x\to a$
\[
 \abs*{\int_A h\,d\zeta_x-h(a)}
 \le\abs*{\int_A h\,d\mu_x-h(a)}+2t_x\norm{h}_\infty\longrightarrow0.
\]
Thus
$\zeta$
is weakly continuous also at the points of
$A$,
and
$\zeta_a=\DiracProbability_a$.

We prove injectivity and continuity of the inverse.
By \NamedRef{Lemma}{lem:bounded-weak} applied to a bounded compatible metric,
the weak topology is metrizable.
Hence it suffices to consider sequences.
Assume that
$\zeta_{x_j}\to\zeta_x$.
Take an arbitrary subsequence and again use
$j$
as its index.
By \NamedRef{Lemma}{lem:localized-anchors},
for each
$y\in X$
the inequality
$\mu_y(H_k)>0$
holds for at most one index
$k$.
The condition
$\mu_x(H_{k_0})=\mu_x(H_{k_1})=0$
therefore holds for two distinct indices
$k_0,k_1$.
For each
$j$
at least one of these two indices satisfies
$\mu_{x_j}(H_k)=0$.
We may thus fix
$k\in\set{k_0,k_1}$
and pass to a further subsequence such that for every
$j$
we have
$\mu_{x_j}(H_k)=\mu_x(H_k)=0$.
Denote this subsequence again by
$\set{x_j}_{j\in\Nzero}$.
For every
$j\in\Nzero$
and
$e\in E$
we have
\[
 \int_A H_k\,d\zeta_{x_j}=t_{x_j}w_k,
 \qquad \int_A h_{b_{k,e}}\,d\zeta_{x_j}=t_{x_j}w_k\eta_{x_j}(e).
\]
At
$x$
the corresponding integrals are
$t_xw_k$
and
$t_xw_k\eta_x(e)$.
By weak convergence and
$w_k>0$,
we obtain
$t_{x_j}\to t_x$.
If
$x\notin A$,
then
$t_x>0$,
so each coordinate of the code converges.
By \NamedRef{Lemma}{lem:mesh-code} we obtain
$x_j\to x$.

If
$x=a\in A$,
then
$t_{x_j}\to0$.
For all sufficiently large
$j$
we have
$t_{x_j}<1/2$,
whence
$t_{x_j}=\rho(x_j,A)+1-\lambda(x_j)$,
and both nonnegative terms tend to
$0$.
For all sufficiently large
$j$
we have
$\lambda(x_j)\ge1/2$.
For such indices with
$x_j\notin A$
we have
$x_j\in V$
and the coefficient of
$m_{x_j}$
in
$\zeta_{x_j}$
satisfies
$(1-t_{x_j})\lambda(x_j)\ge1/4$.
For
$\eps>0$
define
$h_\eps\colon A\to[0,1]$
by
$h_\eps(b)=\min\set{1,\rho(b,a)/\eps}$.
By weak convergence,
$\int_Ah_\eps\,d\zeta_{x_j}\to h_\eps(a)=0$.
Consequently
\[
 m_{x_j}(A\setminus \yoopenball{a}{\eps}{\rho})
 \le4\int_Ah_\eps\,d\zeta_{x_j}\longrightarrow0.
\]
Since each
$m_{x_j}$
is a probability measure of finite support,
the minimum distance from its support to
$a$
tends to
$0$.
Choosing a point
$b_j\in\supp m_{x_j}$
attaining this distance,
we obtain
\[
 \rho(x_j,a)\le2\rho(x_j,A)+\rho(b_j,a)\longrightarrow0.
\]
For terms in
$A$
use continuity of the inverse of the Dirac embedding.
Since the argument applies to every subsequence,
the original sequence converges to
$x$.
Applying this to constant sequences proves injectivity as well.
Thus
$\zeta$
is an embedding.

We next consider the case in which
$A$
has no closed discrete subset of cardinality
$\kappa_A$.
If
$\kappa_A=\aleph_0$,
noncompactness of
$A$
provides a countably infinite closed discrete subset.
If
$\kappa=\dens A>\aleph_0$
and
$\cofinality(\kappa)>\aleph_0$,
a countable union of maximal
$2^{-n}$-separated
sets is dense,
so one of them has cardinality
$\kappa$.
It remains to consider the case where
$\cofinality(\kappa)=\aleph_0$
and no closed discrete subset has cardinality
$\kappa$.

In this case apply \NamedRef{Lemma}{lem:small-reservoir} to obtain
$G,T$.
Fix
$a_0\in A\setminus G$.
Choose a strictly increasing sequence of infinite cardinals cofinal in
$\kappa$,
denoted by
$\set{\kappa_n}_{n\in\Nzero}$,
with
$\kappa_n<\kappa$.
Since
$\dens(A\setminus G)=\kappa$,
the argument with maximal separated sets in the proof of that lemma shows that for each
$n$
the space
$A\setminus G$
contains a separated set of cardinality
$\kappa_n$.
Removing
$a_0$
and the points of the previously chosen sets
$D_i$
for
$i<n$
removes fewer than
$\kappa_n$
points.
Thus the remaining set
$D_n$
has cardinality
$\kappa_n$.
Partition
$D_n$
into sets of cardinality
$\kappa_n$,
denoted by
$D_{k,n}$
for
$k\in\Nzero$.
Enumerate
$T=\set{b_{k,n}\mid k,n\in\Nzero}$
without repetition and apply \NamedRef{Lemma}{lem:localized-anchors} with
$D=T$
and
$W=X\setminus(A\setminus G)$.
Since
$A\setminus G$
is closed in
$X$,
the set
$W$
is an open neighborhood of
$T$.
Define
$H_k\colon X\to[0,1]$
by
$H_k(x)=\sum_nh_{b_{k,n}}(x)$.

Here
$k$
indexes the copies of the same code and
$n$
indexes the layers of increasing cardinality.
In
$T$
we use the point
$b_{k,n}$
to recover the total mass of a layer and the points of
$D_{k,n}$
to recover the individual coordinates.
Enlarging the discrete set
$E$
if necessary,
write
$E=\coprod_n E_n$
with
$\Card(E_n)=\kappa_n$,
and extend
$\eta_x$
by
$0$
on the extra coordinates.
For each
$k,n$
fix a bijection
$E_n\to D_{k,n}$,
$e\mapsto a_{k,e}$.
This time define
$\nu\colon X\to\ProbabilityMeasures(A)$
by
\[
 \nu_x=\frac12\sum_kw_k\sum_n\eta_x(E_n)\DiracProbability_{b_{k,n}}
       +\frac12\sum_kw_k\sum_{e\in E}\eta_x(e)\DiracProbability_{a_{k,e}},
\]
where
$\eta_x(E_n)=\sum_{e\in E_n}\eta_x(e)$.
Summing over each layer does not increase the
$\ell^1$
norm.
Thus for
$x,y\in X$
we obtain
\[
 \norm{\nu_x-\nu_y}_{\TV}
 \le\frac12\sum_n\abs{\eta_x(E_n)-\eta_y(E_n)}
       +\frac12\sum_e\abs{\eta_x(e)-\eta_y(e)}
 \le\norm{\eta_x-\eta_y}_1.
\]
Put
$t_x=\min\set{1/2,\rho(x,A)+1-\lambda(x)}$
and
For
$x,y\in X\setminus A$,
the convex combinations satisfy
\[
 \norm{\zeta_x-\zeta_y}_{\TV}
 \le \norm{\mu_x-\mu_y}_{\TV}+\norm{\eta_x-\eta_y}_1+2\abs{t_x-t_y}.
\]
Thus
$\zeta$
is continuous in total variation off
$A$.
At
$a\in A$,
weak continuity follows from
$t_x\to0$
and the weak convergence of
$\mu_x$
to
$\DiracProbability_a$
as
$x\to a$.
$A$.
Since
$\bigcup_nD_n$
need not be closed and discrete,
we do not use a locally finite family of functions to detect all its points at once.

Assume that
$\zeta_{x_j}\to\zeta_x$
and take an arbitrary subsequence.
Before choosing two indices
$k_0,k_1$,
exclude the indices for which
$\mu_x(H_k)>0$
and also those for which
\[
 \supp\mu_x\cap\bigcup_{n\in\Nzero}D_{k,n}\ne\EmptySet.
\]
Only finitely many indices are excluded since
$\mu_x$
has finite support and the unions for distinct indices are disjoint.
As before,
choose one index
$k$
and a further subsequence such that for every
$j$
we have
$\mu_{x_j}(H_k)=\mu_x(H_k)=0$.
Fix this subsequence and
$k$.
Since
$H_k$
vanishes on
$A\setminus G$,
we obtain
\[
 \int_A H_k\,d\zeta_{x_j}=\frac{w_k}{2}t_{x_j},
 \qquad \int_A H_k\,d\zeta_x=\frac{w_k}{2}t_x.
\]
Weak convergence and
$w_k>0$
imply
$t_{x_j}\to t_x$.
If
$x\in A$,
the preceding argument with the anchors applies.
Assume that
$x\notin A$.
For each
$n$
we have
$0\le h_{b_{k,n}}\le H_k$.
On
$T$
this function takes at
$b_{k,n}$
the value
$1$
and vanishes elsewhere.
Thus
\[
 \zeta_{x_j}(h_{b_{k,n}})=\frac{w_k}{2}t_{x_j}\eta_{x_j}(E_n)
 \longrightarrow \zeta_x(h_{b_{k,n}})=\frac{w_k}{2}t_x\eta_x(E_n).
\]
Since
$t_x>0$,
for all sufficiently large
$j$
we can divide by positive coefficients to obtain
\[
 p_{j,n}:=\eta_{x_j}(E_n)\longrightarrow p_n:=\eta_x(E_n).
\]
For fixed
$N\in\Nzero$
we therefore have
\[
 \tau_{j,N}:=\sum_{n>N}p_{j,n}
 =1-\sum_{n=0}^N p_{j,n}\longrightarrow
 1-\sum_{n=0}^N p_n=\sum_{n>N}p_n=:\tau_N
 \quad (j\to\infty).
\]
Since
$\sum_{n=0}^{\infty}p_n=1$,
we have
$\tau_N\to0$
as
$N\to\infty$.

Fix
$e\in E_n$
and
$N\ge n$.
On the closed set
$T\cup\bigcup_{i=0}^N D_i\cup\supp\mu_x$
we prescribe the characteristic function of
$D_{k,n}$
and extend it to a continuous function
$H_{n,N}\colon A\to[0,1]$.
Indeed,
denoting this closed set by
$K_N$,
we see that
$D_{k,n}$
and
$K_N\setminus D_{k,n}$
are disjoint closed subsets of
$A$.
Hence we may take
\[
 H_{n,N}(a)=\frac{\rho(a,K_N\setminus D_{k,n})}
 {\rho(a,K_N\setminus D_{k,n})+\rho(a,D_{k,n})}.
\]
The denominator is positive at every point,
so this defines a continuous function with the prescribed values.
We further define
$h_{e,N}\colon A\to[0,1]$
by
\[
 h_{e,N}(a)=H_{n,N}(a)
 \frac{\rho(a,K_N\setminus\set{a_{k,e}})}
 {\rho(a,K_N\setminus\set{a_{k,e}})+\rho(a,a_{k,e})}.
\]
On
$K_N$
this function takes at
$a_{k,e}$
the value
$1$
and elsewhere the value
$0$,
and satisfies
$0\le h_{e,N}\le H_{n,N}$.
The sets separated here are closed since
$D_n$
is separated.

We use these functions to prove convergence of each coordinate.
The layers beyond
$N$
contribute at most
$\tau_{j,N}/2$.
We may therefore write
\[
 \nu_{x_j}(H_{n,N})=(w_k/2)p_{j,n}+R_{j,N},
 \qquad 0\le R_{j,N}\le\tau_{j,N}/2.
\]
At the limit we likewise have
$\nu_x(H_{n,N})=(w_k/2)p_n+R_N$
with
$0\le R_N\le\tau_N/2$.
From
$\zeta_{x_j}(H_{n,N})\to\zeta_x(H_{n,N})$,
subtracting the principal terms,
we obtain
\[
 (1-t_{x_j})\mu_{x_j}(H_{n,N})+t_{x_j}R_{j,N}
 \longrightarrow t_xR_N.
\]
Nonnegativity implies
\[
 \limsup_j(1-t_{x_j})\mu_{x_j}(H_{n,N})\le t_x\tau_N/2.
\]
For
$h_{e,N}$
we may likewise write
\[
 \nu_{x_j}(h_{e,N})=(w_k/2)\eta_{x_j}(e)+r_{j,N},
 \qquad0\le r_{j,N}\le\tau_{j,N}/2.
\]
Writing
$\nu_x(h_{e,N})=(w_k/2)\eta_x(e)+r_N$,
we have
$0\le r_N\le\tau_N/2$.
Since
$\mu_x(h_{e,N})=0$,
we obtain
\begin{align*}
 &\frac{t_{x_j}w_k}{2}\eta_{x_j}(e)-\frac{t_xw_k}{2}\eta_x(e)\\
 &\quad=\zeta_{x_j}(h_{e,N})-\zeta_x(h_{e,N})
 -(1-t_{x_j})\mu_{x_j}(h_{e,N})-t_{x_j}r_{j,N}+t_xr_N.
\end{align*}
By weak convergence,
$\zeta_{x_j}(h_{e,N})-\zeta_x(h_{e,N})\to0$.
Since
$0\le h_{e,N}\le H_{n,N}$,
we have
\[
 \limsup_{j\to\infty}(1-t_{x_j})\mu_{x_j}(h_{e,N})
 \le \limsup_{j\to\infty}(1-t_{x_j})\mu_{x_j}(H_{n,N})
 \le t_x\tau_N/2.
\]
Moreover,
$t_{x_j}r_{j,N}\le t_{x_j}\tau_{j,N}/2\to t_x\tau_N/2$
and
$t_xr_N\le t_x\tau_N/2$.
Hence
\[
 \limsup_j\abs*{
 \frac{t_{x_j}w_k}{2}\eta_{x_j}(e)-\frac{t_xw_k}{2}\eta_x(e)}
 \le\frac32t_x\tau_N.
\]
The left hand side is independent of
$N$,
so letting
$N\to\infty$
we see that it equals
$0$.
Since
$t_{x_j}\to t_x>0$
and
$w_k>0$,
we obtain
$\eta_{x_j}(e)\to\eta_x(e)$.
This holds for every
$e\in E$.
Thus by \NamedRef{Lemma}{lem:mesh-code} the chosen subsequence converges to
$x$.
Every subsequence has such a further subsequence,
so the original sequence converges to
$x$.
Considering constant sequences as well,
we conclude that the map is an embedding.

In either construction take
$C$
to consist of all anchors,
the points used for the code,
and
$a_0$.
Since only countably many point masses occur at each point,
the resulting measures are Radon.
\end{proof}

\subsection{Finite moments and realization on the interval}

We first order the point masses and partition the interval to obtain functions with the distributions constructed in the preceding subsection.
We then apply normalization and a time change to obtain finite moments for both the measures and the functions.

Blackwell and Dubins (\cite[Theorem, p.~691]{BlackwellDubins1983}) considered the realization of probability measures on a Polish space on a common probability space.
Jakubowski (\cite[abstract]{Jakubowski2025}) pointed out a gap in this construction.
Bogachev and Kolesnikov (\cite[Russian original, Theorem~3.1 and Lemma~3.1, pp.~13--14]{BogachevKolesnikov2002}) realized weak convergence of probability measures on Polish spaces by almost everywhere convergence and also treated Radon probability measures on subspaces.
We do not assume separability of
$A$.
We use the fact that the measures constructed in \NamedRef{Theorem}{thm:noncomplete-weak-relative} are concentrated on countably many points.

\begin{lemma}\leavevmode\label{lem:interval-realization}
Let
$Y$
be a metrizable space and let
$C\subset Y$.
Fix
$y_0\in Y$
and equip
$C$
with a well-order
$\prec$.
For each countable subset of
$C$
and each measure
$\mu\in\ProbabilityMeasures(Y)$
concentrated on that subset,
put,
for
$c\in C$,
\[
 \alpha_\mu(c)=\mu(\set{c}),\qquad r_\mu(c)=\sum_{b\prec c}\alpha_\mu(b),\qquad
 I_\mu(c)=[r_\mu(c),r_\mu(c)+\alpha_\mu(c)).
\]
On
$I_\mu(c)$
assign the value
$c$
and on the remaining set the value
$y_0$.
Denote the resulting map by
$f_\mu\colon I\to Y$.
Then
$f_\mu$
is Borel measurable,
takes at most countably many values,
and satisfies
$(f_\mu)\Pushforward m=\mu$.
As
$\nu$
varies over the probability measures concentrated on countable subsets of
$C$,
we have
\[
 \norm{\nu-\mu}_{\TV}\to0
 \quad\Longrightarrow\quad m\set{t\in I\mid f_\nu(t)\ne f_\mu(t)}\to0.
\]
\end{lemma}
\begin{proof}
The intervals of positive length are pairwise disjoint and at most countable in number.
Their lengths sum to
$1$,
so the remaining set is a Borel null set.
Hence
$f_\mu$
is Borel measurable and for every Borel set
$H\subset Y$
we have
\[
 m(f_\mu^{-1}(H))=\sum_{c\in C\cap H}\alpha_\mu(c)=\mu(H).
\]
For each
$c\in C$,
the left endpoints of
$I_\mu(c)$
and
$I_\nu(c)$
differ by at most
$\norm{\nu-\mu}_{\TV}$,
and the same holds for their right endpoints.
Indeed,
the left endpoint is the sum of the masses preceding
$c$,
and the right endpoint includes the mass at
$c$
as well.
Thus for every finite set
$D\subset C$
we obtain
\[
 \begin{aligned}
 m\set{t\in I\mid f_\nu(t)\ne f_\mu(t)}
 &\le 1-\sum_{c\in D}\alpha_\mu(c)+\sum_{c\in D}m(I_\mu(c)\setminus I_\nu(c))\\
 &\le 1-\sum_{c\in D}\alpha_\mu(c)+2\Card(D)\norm{\nu-\mu}_{\TV}.
 \end{aligned}
\]
First choose
$D$
to make
$1-\sum_{c\in D}\alpha_\mu(c)$
arbitrarily small.
Then keep
$D$
fixed and let
$\norm{\nu-\mu}_{\TV}\to0$.
\end{proof}

We now pass from weak convergence to convergence in the two moment spaces.
The distribution identity in \eqref{eq:clock-law} allows us to use the same embedding into the space of measures in both constructions.
\begin{lemma}\leavevmode\label{lem:weighted-sampling}
From \NamedRef{Theorem}{thm:noncomplete-weak-relative} take the fixed set
$C\subset A$
and the embedding
$\zeta\colon X\to\ProbabilityMeasures(A)$.
Then for every
$d\in\yometsp{A}$
and
$1\le p<\infty$
there exist embeddings
\[
 J\colon X\to \WModel_{p,d}(A),\qquad F\colon X\to \LModel^p_d(I,A)
\]
satisfying
$J(a)=\DiracProbability_a$,
$F(a)=c_a$,
and
$F(x)\Pushforward m=J(x)$
for all
$a\in A$
and
$x\in X$.
\end{lemma}
\begin{proof}
Choose a well-order on
$C$
and fix
$a_0\in A$.
Applying \NamedRef{Lemma}{lem:interval-realization} with
$Y=A$
and
$y_0=a_0$,
define
$f_0\colon X\to M(I,A)$
by
\[
 f_0(x)=[f_{\zeta_x}]\quad(x\notin A),\qquad f_0(a)=c_a\quad(a\in A).
\]
By that lemma,
$\Law(f_0(x))=\zeta_x$.
On
$X\setminus A$
the map
$\zeta$
is continuous in total variation.
Hence by the estimate in the lemma,
as
$y\to x\notin A$
the functions
$f_0(y)$
converge in measure to
$f_0(x)$.
Next let
$a\in A$
and put
$b=\min\set{1,d}$.
Since
$\zeta_x$
converges weakly as
$x\to a$
to
$\DiracProbability_a$,
we have
\[
 \LModel_1[b](f_0(x),c_a)=\int_A b(z,a)\,d\zeta_x(z)\longrightarrow 0.
\]
By \NamedRef{Lemma}{lem:measure-topology} this bounded integral metric induces convergence in measure,
so continuity holds also at
$a$.

Using the inverse maps in \NamedRef{Theorems}{thm:weighted-w} and \ref{thm:time-change},
put
$J=\InverseMeasureMap_{p,d}\circ\zeta$
and
$F=\InverseClockMap_{p,d}\circ f_0$.
Then
$J$
is an embedding and
$F$
is a continuous map into
$\LModel^p_d(I,A)$.
The two homeomorphisms fix point masses and constants,
respectively.
By \eqref{eq:clock-law} we have for each
$x\in X$
\[
 \Law(F(x))=\InverseMeasureMap_{p,d}(\Law(f_0(x)))=J(x).
\]
Apply \NamedRef{Lemma}{lem:law-contraction} with
$P=I$
and
$\lambda=m$.
Since
$J=\Law\circ F$
is injective,
so is
$F$,
and the inverse on its image
\[
 F^{-1}=J^{-1}\circ(\Law\restr_{F(X)})\colon F(X)\to X
\]
is continuous.
Hence
$F$
is also an embedding.
\end{proof}

\subsection{Necessity and sufficiency of the density conditions}\label{subsec:proof-noncomplete-relative}
We use the realization on the interval for noncompact targets and the results on Z-sets in Hilbert space for the constant embedding with compact target.

\begin{proof}[Proof of \NamedRef{Theorem}{thm:noncomplete-relative}]\phantomsection\label{proof:noncomplete-relative}
We first prove necessity.
If there exists an embedding
$J\colon X\to \WModel_{p,d}(A)$
extending the Dirac embedding,
then
$X\cong J(X)$
and the monotonicity of density for subspaces of metric spaces imply
\[
 \dens X=\dens J(X)\le\dens \WModel_{p,d}(A)=\kappa_A.
\]
The last equality follows from \NamedRef{Lemma}{lem:model-density}.

Conversely,
assume
$\dens X\le\kappa_A$.
Since
$A$
is noncompact,
by \NamedRef{Theorem}{thm:noncomplete-weak-relative} we can choose
$\zeta\colon X\to\ProbabilityMeasures(A)$.
Applying \NamedRef{Lemma}{lem:weighted-sampling} to this
$\zeta$
and the prescribed
$d,p$,
we obtain an embedding
$J\colon X\to\WModel_{p,d}(A)$
such that for every
$a\in A$
we have
$J(a)=\DiracProbability_a$.
\end{proof}

\begin{proof}[Proof of \NamedRef{Theorem}{thm:noncomplete-constants}]\phantomsection\label{proof:noncomplete-constants}
If there exists an embedding
$F\colon X\to\LModel^p_d(I,A)$,
then by \NamedRef{Lemma}{lem:function-density} we have
\[
 \dens X=\dens F(X)\le\dens\LModel^p_d(I,A)=\kappa_A.
\]
Conversely,
assume
$\dens X\le\kappa_A$.
If
$A$
is noncompact,
take from \NamedRef{Theorem}{thm:noncomplete-weak-relative} the map
$\zeta$.
By \NamedRef{Lemma}{lem:weighted-sampling} there exists an embedding
$F\colon X\to\LModel^p_d(I,A)$
such that
$F(a)=c_a$
for every
$a\in A$.

It remains to extend the constant embedding when
$A$
is compact and has at least two points.
In this case
$\kappa_A=\aleph_0$.
By \NamedRef{Theorem}{thm:l-recognition} we can fix a homeomorphism
$H\colon \LModel^p_d(I,A)\to\SeparableHilbertSpace$.
The set
$H(c_A(A))$
is a compact subset of the Hilbert space
$\SeparableHilbertSpace$.
By \NamedRef{Theorem}{thm:compact-hilbert-z} and the homeomorphism
$H$,
the set
$c_A(A)$
is a closed Z-set.
The two conventions for Z-sets agree by \NamedRef{Theorem}{thm:zset-criterion}.

Define
$f\colon A\to\SeparableHilbertSpace$
by
$f=H\circ c_A$.
Then
$f(A)$
is a closed Z-set in
$\SeparableHilbertSpace$.
Equip
$X$
with a compatible metric
$\rho$
and denote its completion by
$\widehat X$.
The space
$\widehat X$
is separable.
Since
$A$
is compact,
it is closed also in
$\widehat X$.
By \NamedRef{Theorem}{thm:hilbert-tools} choose a closed Z-embedding
$g\colon\widehat X\to\SeparableHilbertSpace$.
Then
$g(A)$
is a closed subset of the closed Z-set
$g(\widehat X)$
and hence is a closed Z-set.
By \NamedRef{Theorem}{thm:hilbert-unknotting} we can extend the homeomorphism
$g(A)\to f(A)$,
$g(a)\mapsto f(a)$,
to a homeomorphism
$U\colon\SeparableHilbertSpace\to\SeparableHilbertSpace$.
Thus
$K=(U\circ g)\restr_X\colon X\to\SeparableHilbertSpace$
is an embedding extending
$f$.
Putting
$F=H^{-1}\circ K\colon X\to \LModel^p_d(I,A)$,
we obtain
$F(a)=c_a$
as required.
\end{proof}

Neither theorem requires the image of the extension to be closed.
Moreover,
the normalization in \NamedRef{Lemma}{lem:weighted-sampling} depends on
$d,p$.
In Part~\ref{part:common},
beginning with \NamedRef{Section}{sec:common-noncomplete},
we adjoin a discrete space to the target in order to use the same maps on all uniform components of
$\yometsp{A}$.

\clearpage
\part{Common embeddings and extension operators}\label{part:common}
In Part~\ref{part:fixed} we chose the weights of the measures and the time changes on the interval according to the metric
$d$
and the exponent
$p$.
We now choose the measures or functions before choosing
$d$
and
$p$.
We study which properties of the metric on
$A$
are preserved by the pullback to
$X$.

\section{Common embeddings using a discrete space}\label{sec:common-noncomplete}
For each
$x\in X\setminus A$
we put mass on
$A$
to indicate the position of
$x$
near
$A$.
We put additional mass in an auxiliary discrete space
$Z$
to distinguish points.
We prove \NamedRef{Main Theorem}{thm:main-marker} using the resulting measures and functions on the interval having those distributions.

Ishiki (\cite[Section~2.5, pp.~18--19]{IshikiExtensor}) defined an \emph{osmotic construction} for metrics in a single uniform component.
Here we consider the same three conditions for any family of compatible metrics.
Fix a metrizable space
$Y$,
an embedding
$i\colon A\to Y$,
and
$\mathcal E\subset\yometsp{A}$.
To each
$d\in\mathcal E$
we assign a metric
$\Delta_d$
on
$Y$
subject to the following conditions.
\begin{enumerate}
\renewcommand*{\theenumi}{\textup{(O\arabic{enumi})}}
\renewcommand*{\labelenumi}{\theenumi}
\item\label{item:osmotic-restriction} For every
$d\in\mathcal E$
and
$a,b\in A$
we have
$\Delta_d(i(a),i(b))=d(a,b)$.
\item\label{item:osmotic-topology} For every
$d\in\mathcal E$
we have
$\Delta_d\in\yometsp{Y}$.
\item\label{item:osmotic-isometry} For every
$d,e\in\mathcal E$
we have
$\yometdis{Y}(\Delta_d,\Delta_e)=\yometdis{A}(d,e)$.
\end{enumerate}
In this section we take
$\mathcal E=\yometsp{A}$.
We define a family of metrics for each finite exponent
$p\ge1$,
keeping the space
$Y$
and the embedding
$i$
independent of
$p$.
For
$Y$
we use the image of the common embedding constructed below.

Banakh and Bessaga (\cite[Propositions~1 and 2, Section~2]{BanakhBessaga2000}) also pulled back metrics using functions on an interval.
They partition
$[0,1)$
into finitely many half-open intervals and consider the space
$\HM(A)$
of functions constant on the members of some such partition.
For each
$d\in\yometsp{A}$
they use the integral metric
\[
 \HM(A)\times\HM(A)\to[0,\infty),\qquad
 (f,g)\mapsto\int_0^1d(f(t),g(t))\,dt.
\]
Their Proposition~1 asserts compatibility of this integral metric for bounded compatible metrics
$d$.
They also construct functions from locally finite partitions of unity and use auxiliary points to separate points.
Below we construct a single family of functions for all
$d,p$
and verify continuity of the map and its inverse for each
$d,p$.
A function with finite range need not be constant on the members of a finite partition into intervals.
Thus our later construction with two values need not take place in
$\HM(A)$.
We establish closedness of the images when the domain is completely metrizable.

\subsection{Common embeddings using an auxiliary discrete space}\label{subsec:marker-construction}

We place the discrete code in the auxiliary space
$Z$
and keep its metric fixed independently of the input.
We retain the original metric on
$A$
and use distances from a base point to define distances between the anchors and the points of the code.

We use the next formula to recover the code from probability measures on the auxiliary space.
\begin{theorem}[{Gehér--Titkos--Virosztek \cite[Proposition~1, Eq.~(4)]{GeherTitkosVirosztek2019}}]\leavevmode\label{thm:discrete-w-formula}
Let
$D$
be an at most countable set with at least two points.
Assign distance
$1$
to distinct points and denote the resulting metric by
$\rho_0$.
Then for
$1\le p<\infty$
and
$\mu,\nu\in\ProbabilityMeasures(D)$
we have
\[
 \WModel_p[\rho_0](\mu,\nu)^p
 =1-\sum_{\xi\in D}\min\set{\mu(\set{\xi}),\nu(\set{\xi})}
 =\frac12\sum_{\xi\in D}\abs{\mu(\set{\xi})-\nu(\set{\xi})}.
\]
\end{theorem}

We use this formula after collapsing
$A$
to one point.
The remaining coordinates will determine the point of
$X\setminus A$
that we started with.
\begin{theorem}\leavevmode\label{thm:common-marker-embedding}
Let
$X$
be a metrizable space and
$A\subset X$
a nonempty closed subspace.
Fix
$a_0\in A$
and put
$\kappa=\max\set{\aleph_0,\dens X}$.
Take a discrete space
$Z$
of cardinality
$\kappa$
and form the topological sum
$B=A\sqcup Z$.
For each
$d\in\yometsp{A}$
define the metric
$\AuxMetric{d}\colon B\times B\to[0,\infty)$
for
$a,b\in A$
and
$z,w\in Z$
by
\[
 \begin{gathered}
 \AuxMetric{d}(a,b)=d(a,b),\qquad \AuxMetric{d}(z,w)=1\quad(z\ne w),\\
 \AuxMetric{d}(a,z)=d(a,a_0)+1.
 \end{gathered}
\]
Set the diagonal values to
$0$
and extend by symmetry.
Then independently of
$d,p$
we can choose a family of measures
$J$
and a family of functions
$F$
such that for every
$d\in\yometsp{A}$
and
$1\le p<\infty$
the maps
\[
 J\colon X\to \WModel_{p,\AuxMetric{d}}(B),\qquad
 F\colon X\to \LModel^p_{\AuxMetric{d}}(I,B)
\]
are embeddings satisfying
$J(a)=\DiracProbability_a$,
$F(a)=c_a$,
and
$F(x)\Pushforward m=J(x)$
for
$a\in A$
and
$x\in X$.
For each
$x\notin A$,
the class
$F(x)$
has a representative taking values in the union of a finite subset of
$A$
and an at most countable subset of
$Z$.
More precisely,
for any fixed compatible metric
$\rho$
on
$X$
we may use the anchor measures
$\mu_x$
of \eqref{eq:common-anchors} and a discrete code
$\nu\colon X\to\ProbabilityMeasures(Z)$
as in \NamedRef{Lemma}{lem:mesh-code}.
For each
$x\in X$
put
$t_x=\min\set{1/2,\rho(x,A)}$
and
$J(x)=(1-t_x)\mu_x+t_x\nu_x$.
Off
$A$
we can take
$F(x)=[f_{J(x)}]$
with the interval realization of \NamedRef{Lemma}{lem:interval-realization} for one fixed well-order.
\end{theorem}
\begin{proof}
The triangle inequality for
$d$
and the inequality
$\abs{d(a,a_0)-d(b,a_0)}\le d(a,b)$
imply the triangle inequality for
$\AuxMetric{d}$.
The distance between the summands
$A,Z$
is at least
$1$,
and distinct points in
$Z$
are at distance
$1$.
Thus the metric induces the sum topology.

On
$X$
fix a compatible metric
$\rho$
and define
$\delta\colon X\to[0,\infty)$
by
$\delta(x)=\rho(x,A)$.
From \NamedRef{Theorem}{thm:whitney-dugundji} take a locally finite partition of unity
$\set{\psi_i\colon X\setminus A\to[0,1]}_{i\in\mathcal I}$
and anchors
$\Anchor{i}\in A$.
By \eqref{eq:whitney-dugundji-anchor},
if
$\psi_i(x)>0$,
then
$\rho(x,\Anchor{i})<2\delta(x)$.
Define
$\mu\colon X\to\ProbabilityMeasures(A)$
by
\begin{equation}\label{eq:common-anchors}
 \mu_x=\sum_{i\in\mathcal I}\psi_i(x)\DiracProbability_{\Anchor{i}}\quad(x\notin A),
 \qquad \mu_a=\DiracProbability_a\quad(a\in A).
\end{equation}
On
$X\setminus A$
local finiteness implies that
$\mu$
is continuous in total variation.
For
$a\in A$
and
$x\notin A$
we obtain from \eqref{eq:whitney-dugundji-anchor}
\[
 \max_{b\in\supp\mu_x}\rho(b,a)<3\rho(x,a).
\]
Since
$d$
and
$\rho\restr_{A\times A}$
induce the same topology,
as
$x\to a$
we have
$\max_{b\in\supp\mu_x}d(b,a)\to0$.

Place the discrete code of \NamedRef{Lemma}{lem:mesh-code} in
$Z$
to obtain a map
$\nu\colon X\to\ProbabilityMeasures(Z)$.
Write its value as
$\nu_x$.
To unused points of
$Z$
assign mass
$0$.
Then
$\nu$
is an embedding for the total variation distance.
Define
$t\colon X\to[0,1/2]$
and
$J\colon X\to\ProbabilityMeasures(B)$
for
$x\in X$
by
\begin{equation}\label{eq:common-mixture}
 t_x=\min\set{1/2,\delta(x)},\qquad
 J(x)=(1-t_x)\mu_x+t_x\nu_x.
\end{equation}
The support in
$A$
is finite,
and every point of
$Z$
is at distance from
$a_0$
equal to
$1$.
Hence
$J(x)$
has finite moment of order
$p$.

Fix a well-order on
$C=\set{\Anchor{i}\mid i\in\mathcal I}\cup Z$.
For each
$x\notin A$,
the measure
$J(x)$
is concentrated on a countable subset of
$C$.
Apply \NamedRef{Lemma}{lem:interval-realization} with
$Y=B$
and
$y_0=a_0$.
For the measure
$J(x)$
denote the resulting function by
$f_x=f_{J(x)}\colon I\to B$.
For
$a\in A$
let
$f_a$
be the constant function with value
$a$.
Putting
$F(x)=[f_x]$,
we have
$(f_x)\Pushforward m=J(x)$.
Hence
$F(x)$
satisfies,
for every
$d,p$,
the moment condition of order
$p$.

By local finiteness,
each
$x_*\notin A$
has a neighborhood on which all the measures
$\mu_x$
are supported on a fixed finite set
$S_A\subset A$.
On this neighborhood
$J$
is continuous in total variation.
Hence by \NamedRef{Lemma}{lem:interval-realization},
as
$x\to x_*$
we have
$m\set{t\in I\mid f_x(t)\ne f_{x_*}(t)}\to0$.
The set
$S_A\cup Z\cup\set{a_0}$
has finite diameter with respect to
$\AuxMetric{d}$.
Denoting this diameter by
$M$
we obtain
\[
 \LModel_p[\AuxMetric{d}](F(x),F(x_*))^p
 \le M^p\,m\set{t\in I\mid f_x(t)\ne f_{x_*}(t)}\longrightarrow0.
\]
As
$x\to a\in A$,
using
$F(x)\Pushforward m=J(x)$
we obtain
\[
 \begin{aligned}
 \LModel_p[\AuxMetric{d}](F(x),c_a)^p
 &=\WModel_p[\AuxMetric{d}](J(x),\DiracProbability_a)^p\\
 &=(1-t_x)\int_A d(b,a)^p\,d\mu_x(b)+t_x(d(a,a_0)+1)^p\longrightarrow0.
 \end{aligned}
\]
The last convergence follows from the estimate for the anchors and
$t_x\to0$.
This proves continuity of
$F$.
Applying \NamedRef{Lemma}{lem:law-contraction} with
$P=I$,
$\lambda=m$,
and target
$\MetricSpace{B}{\AuxMetric{d}}$,
we obtain for all
$x,y\in X$
\[
 \WModel_p[\AuxMetric{d}](J(x),J(y))\le\LModel_p[\AuxMetric{d}](F(x),F(y)).
\]
Thus
$J$
is continuous as well.

Collapse
$A$
to a single point
$0$
and fix each point of
$Z$
by the map
\[
 S=\set{0}\sqcup Z,\qquad q\colon B\to S,\qquad
 q(a)=0\ (a\in A),\quad q(z)=z\ (z\in Z).
\]
On
$S$
assign distance
$1$
to distinct points and denote the resulting metric by
$\rho_0$.
If
$q(u)\ne q(v)$,
then
$u,v$
are distinct points of
$Z$
or one lies in
$A$
and the other in
$Z$.
In either case
$\AuxMetric{d}(u,v)\ge1$,
so
\[
 \rho_0(q(u),q(v))\le\AuxMetric{d}(u,v).
\]
Hence
$q$
is
$1$-Lipschitz.

For two probability vectors on
$S$,
say
$u,v$,
the union
$D$
of their sets of positive coordinates is at most countable.
Every coupling is concentrated on
$D\times D$.
Thus if
$D$
has at least two points,
applying \NamedRef{Theorem}{thm:discrete-w-formula} to
$\MetricSpace{D}{\rho_0\restr_{D\times D}}$
yields
\[
 \WModel_p[\rho_0](u,v)^p
 =1-\sum_{\xi\in D}\min\set{u(\xi),v(\xi)}
 =\frac12\sum_{\xi\in S}\abs{u(\xi)-v(\xi)}.
\]
If
$D$
is a singleton,
both sides are
$0$.

For
$x\in X$
we recover the weight
$t_x$
from
$J(x)$
and,
when
$t_x>0$,
we also recover the probability vector
$\nu_x$.
Define
$u_x\colon S\to[0,1]$
by
$u_x(\xi)=(q\Pushforward J(x))(\set{\xi})$.
Then
\begin{equation}\label{eq:common-recovery}
 u_x(0)=1-t_x,\qquad u_x(z)=t_x\nu_x(z)\quad(z\in Z).
\end{equation}
In particular,
$t_x=\sum_{z\in Z}u_x(z)$,
and if
$t_x>0$,
then
$\nu_x(z)=u_x(z)/t_x$.
This proves injectivity of
$J$
as follows.
If
$J(x)=J(y)$,
then
$u_x=u_y$
and hence
$t_x=t_y$.
If the common value is positive,
then
$\nu_x=\nu_y$.
Injectivity of
$\nu$
implies
$x=y$.
If the common value is zero,
then closedness of
$A$
and the formula
$t_x=\min\set{1/2,\rho(x,A)}$
imply
$x,y\in A$.
Thus
$\DiracProbability_x=J(x)=J(y)=\DiracProbability_y$,
so again
$x=y$.

To prove continuity of the inverse,
assume that
$J(x_j)\to J(x)$
with respect to
$\WModel_p[\AuxMetric{d}]$.
For every
$\pi\in\Gamma(J(x_j),J(x))$
we have
$(q\times q)\Pushforward\pi\in\Gamma(u_{x_j},u_x)$.
Integrating
$\rho_0(q(u),q(v))^p\le\AuxMetric{d}(u,v)^p$
with respect to
$\pi$
and taking the infimum,
we obtain
\[
 \WModel_p[\rho_0](u_{x_j},u_x)
 \le\WModel_p[\AuxMetric{d}](J(x_j),J(x))\longrightarrow0.
\]
The formula for the cost on the discrete space implies
\[
 \norm{u_{x_j}-u_x}_1
 :=\sum_{\xi\in S}\abs{u_{x_j}(\xi)-u_x(\xi)}\longrightarrow0,
 \qquad \abs{t_{x_j}-t_x}\le\norm{u_{x_j}-u_x}_1\longrightarrow0.
\]

If
$x\notin A$,
then
$t_x>0$,
so for all sufficiently large
$j$
we have
$t_{x_j}\ge t_x/2$.
For the probability vectors on
$Z$
\eqref{eq:common-recovery} and the triangle inequality yield
\begin{align*}
 \norm{\nu_{x_j}-\nu_x}_1
 &\le\frac{1}{t_{x_j}}
       \norm{t_{x_j}\nu_{x_j}-t_x\nu_x}_1
       +\frac{\abs{t_x-t_{x_j}}}{t_{x_j}}\norm{\nu_x}_1\\
 &\le\frac{\norm{u_{x_j}-u_x}_1+\abs{t_x-t_{x_j}}}{t_{x_j}}
 \longrightarrow0.
\end{align*}
Here we used
$\norm{\nu_x}_1=1$.
Since
$\nu$
is an embedding for the total variation topology,
continuity of its inverse implies
$x_j\to x$.

If
$x=a\in A$,
then
$t_x=0$,
so
$t_{x_j}\to0$.
For all sufficiently large
$j$
we have
$t_{x_j}<1/2$,
whence
$\delta(x_j)=t_{x_j}\to0$.
Since
$1-t_{x_j}\ge1/2$,
the formula for the cost of transport to a Dirac measure implies
\[
 \int_A d(b,a)^p\,d\mu_{x_j}(b)
 \le2\,\WModel_p[\AuxMetric{d}](J(x_j),\DiracProbability_a)^p\longrightarrow0.
\]
For terms with
$x_j\notin A$,
the measure
$\mu_{x_j}$
is a probability measure of finite support
concentrated on the points
$\Anchor{i}$
with indices
$i$
satisfying
$\psi_i(x_j)>0$.
Among the points of this finite support choose a minimizer of
$d(b,a)$
and denote it by
$b_j$.
Since the weights sum to
$1$,
\[
 d(b_j,a)^p
 \le\sum_i\psi_i(x_j)d(\Anchor{i},a)^p
 =\int_A d(b,a)^p\,d\mu_{x_j}(b)\longrightarrow0.
\]
Since
$d$
and
$\rho\restr_{A\times A}$
induce the same topology,
$d(b_j,a)\to0$
implies
$\rho(b_j,a)\to0$.
By \eqref{eq:whitney-dugundji-anchor},
\[
 \rho(x_j,a)\le\rho(x_j,b_j)+\rho(b_j,a)
 <2\delta(x_j)+\rho(b_j,a)\longrightarrow0.
\]
For terms with
$x_j\in A$
we have
$J(x_j)=\DiracProbability_{x_j}$,
so that
\[
 d(x_j,a)=\WModel_p[\AuxMetric{d}](J(x_j),\DiracProbability_a)\longrightarrow0.
\]
By compatibility,
these terms also converge to
$a$
with respect to
$\rho$.
Thus
$x_j\to a$
even if the sequence has infinitely many terms both in
$A$
and outside
$A$.
Hence
$J$
is an embedding.
Since
$J=\Law\circ F$
and
$J$
is injective,
the continuous map
$F$
is injective.
By \NamedRef{Lemma}{lem:law-contraction} the inverse
\[
 F^{-1}=J^{-1}\circ(\Law\restr_{F(X)})\colon F(X)\to X
\]
is continuous.
Thus
$F$
is an embedding.
\end{proof}

We now use \NamedRef{Theorem}{thm:common-marker-embedding} to construct two spaces containing a copy of
$A$
independent of the input metric and the exponent.
Put
$Y^{\WModel}=J(X)$
and
$Y^{\LModel}=F(X)$.
Consider the embeddings
\[
 i^{\WModel}\colon A\to Y^{\WModel},\quad i^{\WModel}(a)=\DiracProbability_a,\qquad
 i^{\LModel}\colon A\to Y^{\LModel},\quad i^{\LModel}(a)=c_a.
\]
Equip
$Y^{\WModel},Y^{\LModel}$
with the topologies transported from
$X$
by
$J,F$,
respectively.
For each
$d,p$
define metrics
$\Delta^{\WModel}_{p,d}\colon Y^{\WModel}\times Y^{\WModel}\to[0,\infty)$
and
$\Delta^{\LModel}_{p,d}\colon Y^{\LModel}\times Y^{\LModel}\to[0,\infty)$
by
\[
 \Delta^{\WModel}_{p,d}=\WModel_p[\AuxMetric{d}]\restr_{Y^{\WModel}\times Y^{\WModel}},
 \qquad
 \Delta^{\LModel}_{p,d}=\LModel_p[\AuxMetric{d}]\restr_{Y^{\LModel}\times Y^{\LModel}}.
\]
These metrics satisfy \ref{item:osmotic-restriction}--\ref{item:osmotic-isometry},
and their pullbacks define extension operators,
as we prove in \NamedRef{Corollary}{cor:common-marker-extensor}.
In \NamedRef{Proposition}{prop:common-marker-closed} we study the closedness of the images of these embeddings and the completeness of the pullback metrics.

\subsection{Proof of Main Theorem~\ref*{thm:main-marker} (closed images and pullback metrics)}\label{subsec:proof-main-marker}

We first prove that the common embeddings have closed images and then define operators by pulling back the metrics of the two models.
For closedness we use the complete metrizability of the domain.
The isometry and monotonicity assertions hold without this assumption.

\begin{proposition}\leavevmode\label{prop:common-marker-closed}
Let
$X,A,B$
be as in \NamedRef{Theorem}{thm:common-marker-embedding}.
If
$X$
is completely metrizable,
then we can choose the embeddings
$J,F$
in that theorem so that for every
$d\in\yometsp{A}$
and
$1\le p<\infty$
both images are closed and each pullback metric is complete if and only if
$d$
is complete.
\end{proposition}
\begin{proof}
Choose the auxiliary metric
$\rho$
to be complete and use \eqref{eq:common-anchors} and \eqref{eq:common-mixture} to define
$\mu_x,t_x,J(x)$.
Fix
$d,p$
and assume that
$J(x_j)$
converges in
$\WModel_{p,\AuxMetric{d}}(B)$
to a measure
$\theta$.
Let
$q\colon \MetricSpace{B}{\AuxMetric{d}}\to\MetricSpace{S}{\rho_0}$
be the projection collapsing
$A$
to a point,
and put
$u_j=q\Pushforward J(x_j)$
and
$u=q\Pushforward\theta$.
Since
$q$
is
$1$-Lipschitz,
the cost formula for the discrete space implies
\[
 \frac12\norm{u_j-u}_1=\WModel_p[\rho_0](u_j,u)^p
 \le\WModel_p[\AuxMetric{d}](J(x_j),\theta)^p\longrightarrow0.
\]
By \eqref{eq:common-recovery} we have
$t_{x_j}=u_j(Z)\to u(Z)=\theta(Z)$.
Denote this limit by
$t$.

If
$t>0$,
then for all sufficiently large
$j$
we have
$t_{x_j}\ge t/2$.
Since
$\set{u_j}_{j\in\Nzero}$
is a Cauchy sequence in
$\ell^1(S)$,
\[
 \norm{\nu_{x_j}-\nu_{x_l}}_1
 \le\frac{\norm{u_j-u_l}_1+\abs{t_{x_j}-t_{x_l}}}{t_{x_j}}
 \longrightarrow0\qquad(j,l\to\infty).
\]
By the completeness of
$\ell^1(Z)$,
the sequence
$\nu_{x_j}$
converges to some vector
$v$.
Since
$\rho$
is complete,
the closed image assertion of \NamedRef{Lemma}{lem:mesh-code} yields
$x\in X$
with
$v=\nu_x$.
The continuity of the inverse implies
$x_j\to x$.
By the continuity of
$J$
and the uniqueness of the limit we obtain
$\theta=J(x)$.

If
$t=0$,
then
$\theta$
is a Radon probability measure on the original space
$A$.
Define
$q_A\colon B\to A$
by
$q_A(a)=a$
for
$a\in A$
and
$q_A(z)=a_0$
for
$z\in Z$.
The map is
$1$-Lipschitz
with respect to
$\AuxMetric{d}$
and
$d$.
Taking pushforwards,
we obtain the Wasserstein convergence
\[
 (q_A)\Pushforward J(x_j)=(1-t_{x_j})\mu_{x_j}+t_{x_j}\DiracProbability_{a_0}\longrightarrow(q_A)\Pushforward\theta=\theta.
\]
By \NamedRef{Lemma}{lem:moment-convergence},
$(q_A)\Pushforward J(x_j)$
converges weakly to
$\theta$.
For each bounded continuous function
$h\colon A\to\R$,
we have
\[
 \abs*{\int_A h\,d((q_A)\Pushforward J(x_j))-\int_A h\,d\mu_{x_j}}
 \le 2t_{x_j}\norm{h}_\infty\to0.
\]
Thus
$\mu_{x_j}$
also converges weakly to
$\theta$.
On the other hand,
$\delta(x_j)\to0$.
By \eqref{eq:common-anchors} and the triangle inequality,
\[
 \diam\MetricSpace{\supp\mu_{x_j}}{\rho}\le 4\delta(x_j)\longrightarrow0.
\]
We prove that the support of
$\theta$
is a singleton.
For the sake of contradiction,
suppose that this support contains distinct points
$a,b$.
Put
$r=\rho(a,b)/4>0$
and define
$h_a,h_b\colon A\to[0,1]$
by
\[
 h_a(y)=\max\set{0,1-\rho(y,a)/r},\qquad
 h_b(y)=\max\set{0,1-\rho(y,b)/r}.
\]
By the definition of the support,
$\int_A h_a\,d\theta>0$
and
$\int_A h_b\,d\theta>0$.
By weak convergence,
for all sufficiently large
$j$
we have
$\int_A h_a\,d\mu_{x_j}>0$
and
$\int_A h_b\,d\mu_{x_j}>0$.
Thus
the finite support of
$\mu_{x_j}$
meets both
$\yoopenball{a}{r}{\rho}$
and
$\yoopenball{b}{r}{\rho}$.
The distance between two such points is at least
$\rho(a,b)-2r=2r$,
which contradicts the convergence of the diameters of the supports to
$0$.

A Radon measure assigns full mass to its support (\cite[Proposition~7.2.9]{Bogachev}).
Hence the support is nonempty.
Since it contains at most one point,
we have
$\theta=\DiracProbability_a$
for some
$a\in A$.
For every
$\eps>0$
put
$h_\eps(y)=\max\set{0,1-\rho(y,a)/\eps}$.
Then
$\int_A h_\eps\,d\mu_{x_j}\to h_\eps(a)=1$.
Thus the finite support of
$\mu_{x_j}$
meets
$\yoopenball{a}{\eps}{\rho}$
for all sufficiently large
$j$.
Choose a point
$b_j$
of this support minimizing the distance to
$a$
with respect to
$\rho$.
Then
$\rho(b_j,a)\to0$.
For terms with
$x_j\notin A$
we have
\[
 \rho(x_j,a)\le\rho(x_j,b_j)+\rho(b_j,a)
 <2\delta(x_j)+\rho(b_j,a)\longrightarrow0.
\]
For terms with
$x_j\in A$
we have
$\mu_{x_j}=\DiracProbability_{x_j}$
and hence
$b_j=x_j$,
so that the same conclusion holds.
This proves that
$J(X)$
is closed.

In
$\LModel^p_{\AuxMetric{d}}(I,B)$
let
$F(x_j)\to f$.
By \NamedRef{Lemma}{lem:law-contraction} the map
$\Law$
taking a function to its distribution is
$1$-Lipschitz.
Thus
$J(x_j)\to\Law(f)$.
Since
$J(X)$
is closed,
we have
$\Law(f)=J(x)$
for some
$x\in X$.
The continuity of the inverse of
$J$
implies
$x_j\to x$.
By the continuity of
$F$
we obtain
$f=F(x)$.
Hence
$F(X)$
is also closed.

Finally,
assume that the input metric
$d$
is complete.
Every Cauchy sequence with respect to
$\AuxMetric{d}$
eventually lies in
$A$
or is eventually constant at a point of
$Z$.
Thus
$\MetricSpace{B}{\AuxMetric{d}}$
is complete.
By \NamedRef{Theorem}{thm:w-complete} the metric
$\WModel_p[\AuxMetric{d}]$
on
$\WModel_{p,\AuxMetric{d}}(B)$
is complete.
For exponent
$1$
this also follows from a proposition of Ishiki (\cite[Proposition~2.12\textup{(2)}]{IshikiExtensor}).
Its closed subspace
$J(X)$
is complete,
so the pullback metric under
$J$
is complete.
Applying \NamedRef{Lemma}{lem:lp-completeness} to
$\MetricSpace{B}{\AuxMetric{d}}$,
we find that
$\LModel^p_{\AuxMetric{d}}(I,B)$
is also complete.
Since
$F(X)$
is closed in this space,
the pullback metric under
$F$
is complete as well.
Conversely,
if an output metric is complete,
then its restriction
$d$
to
$A$,
which is closed in
$X$,
is complete.
\end{proof}

In \NamedRef{Proposition}{prop:common-marker-closed},
even when
$d$
is incomplete,
$J(X)$
and
$F(X)$
are closed in the respective moment spaces.

We next compare two input metrics by integrating over the same couplings.
Restriction to the original subspace will yield equality of the supremum distances.
\begin{corollary}\leavevmode\label{cor:common-marker-extensor}
Let
$X$
be a metrizable space,
let
$A$
be a nonempty closed subset of it,
and let
$1\le p<\infty$.
Take the embeddings
$J,F$
of \NamedRef{Theorem}{thm:common-marker-embedding}.
Define
$E_p^{\WModel},E_p^{\LModel}\colon\yometsp{A}\to\yometsp{X}$
for
$d\in\yometsp{A}$
and
$x,y\in X$
by
\[
 \begin{aligned}
 E_p^{\WModel}(d)(x,y)&=\WModel_{p}[\AuxMetric{d}](J(x),J(y)),\\
 E_p^{\LModel}(d)(x,y)&=\LModel_{p}[\AuxMetric{d}](F(x),F(y)).
 \end{aligned}
\]
Then
$E_p^{\WModel},E_p^{\LModel}$
are isometric monotone metric extension operators on all of
$\yometsp{A}$
and preserve boundedness.
The operator
$E_1^{\LModel}$
preserves convex combinations on all of
$\yometsp{A}$.
If
$X$
is completely metrizable,
then we can choose the operators so that each output metric is complete if and only if the input metric is complete.
\end{corollary}
\begin{proof}[Proof of \NamedRef{Corollary}{cor:common-marker-extensor}]
By \NamedRef{Theorem}{thm:common-marker-embedding} the metrics
$\Delta^{\WModel}_{p,d}$
and
$\Delta^{\LModel}_{p,d}$
induce the fixed topologies of
$Y^{\WModel}$
and
$Y^{\LModel}$,
respectively.
For
$a,b\in A$
we have
$\Delta^{\WModel}_{p,d}(i^{\WModel}(a),i^{\WModel}(b))=\Delta^{\LModel}_{p,d}(i^{\LModel}(a),i^{\LModel}(b))=d(a,b)$.
Thus \ref{item:osmotic-restriction} and \ref{item:osmotic-topology} hold,
and both pullbacks are compatible metrics whose restrictions to
$A$
coincide with
$d$.
For
$d,e\in\yometsp{A}$
put
$R=\yometdis{A}(d,e)$.
Then
\[
 \sup_{u,v\in B}\abs{\AuxMetric{d}(u,v)-\AuxMetric{e}(u,v)}=R.
\]
Indeed,
the supremum over
$A\times A$
is
$R$,
and the difference on
$Z\times Z$
is
$0$.
Moreover,
for
$a\in A$
and
$z\in Z$
we have
\[
 \abs{\AuxMetric{d}(a,z)-\AuxMetric{e}(a,z)}
 =\abs{d(a,a_0)-e(a,a_0)}\le R.
\]
If
$R<\infty$,
fix
$x,y\in X$
and take any
$\pi\in\Gamma(J(x),J(y))$.
This set of couplings is independent of
$d,e$.
By the Minkowski inequality,
\[
 \left(\int_{B\times B}\AuxMetric{d}(u,v)^p\,d\pi(u,v)\right)^{1/p}
 \le\left(\int_{B\times B}\AuxMetric{e}(u,v)^p\,d\pi(u,v)\right)^{1/p}+R.
\]
Taking the infimum over
$\pi$
on both sides and then interchanging
$d,e$,
we see that the absolute difference of the Wasserstein distances is at most
$R$.
Taking
$\pi=(F(x),F(y))\Pushforward m$
in the same inequality,
we obtain the same upper bound for the integral metrics.
In both cases restriction to
$A$
yields the reverse inequality.
This restriction also implies equality when
$R=\infty$.
Thus
\[
 \yometdis{Y^{\WModel}}(\Delta^{\WModel}_{p,d},\Delta^{\WModel}_{p,e})
 =\yometdis{A}(d,e)
 =\yometdis{Y^{\LModel}}(\Delta^{\LModel}_{p,d},\Delta^{\LModel}_{p,e}),
\]
which proves \ref{item:osmotic-isometry}.
We verify that pulling back the metrics preserves this equality.
Write either of the embeddings
$J,F$
as
$j\colon X\to Y$
and denote the corresponding metric and operator by
$\Delta_{p,d}$
and
$E_p$,
respectively.
Since
$j(X)=Y$,
\[
 \begin{aligned}
 \yometdis{X}(E_p(d),E_p(e))
 &=\sup_{x,y\in X}\abs{\Delta_{p,d}(j(x),j(y))-\Delta_{p,e}(j(x),j(y))}\\
 &=\yometdis{Y}(\Delta_{p,d},\Delta_{p,e})=\yometdis{A}(d,e).
 \end{aligned}
\]
If
$d\le e$,
then
$\AuxMetric{d}\le \AuxMetric{e}$,
which proves monotonicity.
If
$d$
is bounded,
then so is
$\AuxMetric{d}$.
For
$0\le t\le1$
we have
$\AuxMetric{(1-t)d+te}=(1-t)\AuxMetric{d}+t\AuxMetric{e}$.
For
$x,y\in X$
choose representatives
$f_x,f_y\colon I\to B$
of
$F(x),F(y)$,
respectively.
Since we can use the same representatives for both metrics,
we obtain
\begin{align*}
 &E_1^{\LModel}((1-t)d+te)(x,y)\\
 &\quad=(1-t)\int_I\AuxMetric{d}(f_x(s),f_y(s))\,dm(s)\\
 &\qquad{}+t\int_I\AuxMetric{e}(f_x(s),f_y(s))\,dm(s)\\
 &\quad=(1-t)E_1^{\LModel}(d)(x,y)+tE_1^{\LModel}(e)(x,y).
\end{align*}
Thus the operator preserves convex combinations.
For completely metrizable
$X$
the assertion on completeness follows from \NamedRef{Proposition}{prop:common-marker-closed}.
\end{proof}

\begin{proof}[Proof of \NamedRef{Main Theorem}{thm:main-marker}]\phantomsection\label{proof:main-marker}
The embeddings
$J,F$
of \NamedRef{Theorem}{thm:common-marker-embedding} are independent of
$d,p$
and agree on
$A$
with the Dirac and constant embeddings,
respectively.
For every
$x\in X$
we have
$F(x)\Pushforward m=J(x)$.
Applying \NamedRef{Corollary}{cor:common-marker-extensor} to the same
$J,F$
for each
$p$,
we see that both pullback operators are isometric and monotone and preserve boundedness,
and that
$E_1^{\LModel}$
preserves convex combinations.
If
$X$
is completely metrizable,
choose a complete auxiliary metric at the outset.
By \NamedRef{Proposition}{prop:common-marker-closed},
for all
$d,p$
both images are then closed and each pullback metric is complete if and only if
$d$
is complete.
\end{proof}
Since the embeddings are independent of the exponent,
we can compare the pullback metrics for different exponents using a single coupling.
\begin{corollary}\leavevmode\label{cor:common-exponent-order}
Consider the operators of \NamedRef{Corollary}{cor:common-marker-extensor} and let
$d\in\yometsp{A}$.
If
$1\le p\le q<\infty$,
then
\[
 E_p^{\WModel}(d)\le E_q^{\WModel}(d),\qquad
 E_p^{\LModel}(d)\le E_q^{\LModel}(d).
\]
\end{corollary}
\begin{proof}
Fix
$x,y\in X$.
For each coupling
$\pi\in\Gamma(J(x),J(y))$
we obtain by monotonicity of integral norms on a probability space
\[
 \left(\int_{B\times B}\AuxMetric{d}(u,v)^p\,d\pi(u,v)\right)^{1/p}
 \le\left(\int_{B\times B}\AuxMetric{d}(u,v)^q\,d\pi(u,v)\right)^{1/q}.
\]
Taking the infimum over
$\pi$
on both sides proves the inequality for Wasserstein distances.
Taking
$\pi=(F(x),F(y))\Pushforward m$
proves the inequality for functions.
\end{proof}

The coupling obtained by evaluating both functions at the same point of the interval also compares the two operators.
\begin{corollary}\leavevmode\label{cor:common-model-comparison}
Consider the operators of \NamedRef{Corollary}{cor:common-marker-extensor}.
Then for every
$d\in\yometsp{A}$
and
$1\le p<\infty$
we have
\[
 E_p^{\WModel}(d)\le E_p^{\LModel}(d).
\]
\end{corollary}
\begin{proof}
Applying \NamedRef{Lemma}{lem:law-contraction} to the standard interval and
$\MetricSpace{B}{\AuxMetric{d}}$,
we see that the distribution map
$\Law$
is
$1$-Lipschitz.
Since
$J=\Law\circ F$,
for every
$x,y\in X$
we have
$E_p^{\WModel}(d)(x,y)\le E_p^{\LModel}(d)(x,y)$.
\end{proof}

We next vary the input metric along a line segment and keep the exponent fixed.
\begin{corollary}\leavevmode\label{cor:input-convexity}
Consider the operators of \NamedRef{Corollary}{cor:common-marker-extensor} and let
$1\le p<\infty$
and
$d,e\in\yometsp{A}$.
For
$0\le s\le1$
put
$d_s=(1-s)d+se$.
Then
\[
 E_p^{\LModel}(d_s)\le(1-s)E_p^{\LModel}(d)+sE_p^{\LModel}(e).
\]
\end{corollary}
\begin{proof}
Fix
$x,y\in X$.
For the convex combination of the input metrics we have
$\AuxMetric{d_s}=(1-s)\AuxMetric{d}+s\AuxMetric{e}$.
Choose representatives of
$F(x),F(y)$,
denoted by
$f_x,f_y\colon I\to B$,
and put
$h_d(t)=\AuxMetric{d}(f_x(t),f_y(t))$.
Defining
$h_e,h_{d_s}$
with the same representatives,
we obtain
$h_{d_s}=(1-s)h_d+sh_e$.
The Minkowski inequality implies
\[
 \begin{aligned}
 E_p^{\LModel}(d_s)(x,y)&=\norm{h_{d_s}}_p\\
 &\le (1-s)\norm{h_d}_p+s\norm{h_e}_p\\
 &=(1-s)E_p^{\LModel}(d)(x,y)+sE_p^{\LModel}(e)(x,y),
 \end{aligned}
\]
where
$\norm{\cdot}_p$
denotes the integral norm on
$(I,m)$.
\end{proof}

At exponent one each coupling has a cost affine in the input metric.
Taking the infimum over these couplings yields the reverse inequality for the Wasserstein metric.
\begin{corollary}\leavevmode\label{cor:input-concavity}
Consider the operator
$E_1^{\WModel}$
of \NamedRef{Corollary}{cor:common-marker-extensor} at exponent
$1$.
Let
$d,e\in\yometsp{A}$
and
$0\le s\le1$.
Put
$d_s=(1-s)d+se$.
Then
\[
 E_1^{\WModel}(d_s)\ge(1-s)E_1^{\WModel}(d)+sE_1^{\WModel}(e).
\]
\end{corollary}
\begin{proof}
Fix
$x,y\in X$.
As in the proof of \NamedRef{Corollary}{cor:input-convexity},
we have
$\AuxMetric{d_s}=(1-s)\AuxMetric{d}+s\AuxMetric{e}$.
Thus for every
$\pi\in\Gamma(J(x),J(y))$,
\[
 \begin{aligned}
 &\int_{B\times B}\AuxMetric{d_s}(u,v)\,d\pi(u,v)\\
 &\quad=(1-s)\int_{B\times B}\AuxMetric{d}(u,v)\,d\pi(u,v)
   +s\int_{B\times B}\AuxMetric{e}(u,v)\,d\pi(u,v)\\
 &\quad\ge(1-s)E_1^{\WModel}(d)(x,y)+sE_1^{\WModel}(e)(x,y).
 \end{aligned}
\]
Taking the infimum over
$\pi$
on the left proves the assertion.
\end{proof}

\section{Criteria in terms of supports and essential ranges}\label{sec:common-criterion}
Fix a family of measures or functions.
We ask when continuity for one bounded compatible metric implies continuity for all compatible metrics and finite exponents.
\subsection{Proof of Main Theorem~\ref*{thm:main-criterion} (compactness of supports and essential ranges)}\label{subsec:proof-main-criterion}

What can we say about the support of a probability measure whose moment is finite for every compatible metric?

\begin{lemma}\leavevmode\label{lem:universal-compact-support}
Let
$A$
be a nonempty metrizable space and let
$p_0\ge1$
be a finite exponent.
Then a measure
$\mu\in\ProbabilityMeasures(A)$
has finite moment of order
$p_0$
for every
$d\in\yometsp{A}$
if and only if
$\supp\mu$
is compact in
$A$.
\end{lemma}
\begin{proof}
A Radon measure assigns full mass to its support.
If the support is compact,
then for every compatible metric the distance from a base point is bounded on the support.
Thus all moments of finite order are finite.

Conversely,
assume that the moment of order
$p_0$
is finite for every compatible metric.
Fix
$\rho\in\yometsp{A}$
and
$a_0\in A$.
For the sake of contradiction,
suppose that the support is noncompact.
Then it contains a sequence of distinct points
$\set{b_j}_{j\in\Nzero}$
with no accumulation point in
$A$.
Passing to a subsequence avoiding
$a_0$,
we can choose pairwise disjoint open neighborhoods
$U_j$
forming a locally finite family.
For example,
take balls centered at
$b_j$
with radii less than
$2^{-j}$
and less than one third of the distance to the set consisting of the other centers and
$a_0$.
Choose continuous functions
$h_j\colon A\to[0,1]$
with supports contained in
$U_j$
such that each function is equal to
$1$
on an open neighborhood
$V_j$
of
$b_j$.
Put
$m_j=\mu(V_j)$.
By the definition of the support,
$m_j>0$.
By local finiteness the function
\[
 g\colon A\to[0,\infty),\qquad
 g(a)=\sum_{j=0}^\infty m_j^{-1/p_0}h_j(a)
\]
is continuous and satisfies
$g(a_0)=0$.
Define a metric
$d_g\colon A\times A\to[0,\infty)$
by
$d_g(a,b)=\rho(a,b)+\abs{g(a)-g(b)}$.
Then
$d_g$
is compatible with the topology of
$A$.
Integrating over the pairwise disjoint sets
$V_j$,
we obtain
\[
 \int_A d_g(a,a_0)^{p_0}\,d\mu(a)
 \ge\sum_{j=0}^\infty m_j^{-1}\mu(V_j)=\infty,
\]
a contradiction.
Thus the support is compact.
\end{proof}

To obtain a criterion for functions on an arbitrary probability space,
we first specify when the distribution is Radon.
\begin{lemma}\leavevmode\label{lem:compact-essential-radon}
Let
$\MeasuredSpace{P}{\mathcal F}{\lambda}$
be a probability space,
let
$A$
be a nonempty metrizable space,
and let
$f\colon P\to A$
be a strongly measurable map.
If
$\essran f$
is compact,
then the pushforward measure
$f\Pushforward\lambda$
is Radon.
\end{lemma}
\begin{proof}
By \NamedRef{Lemma}{lem:essential-range} we have
$(f\Pushforward\lambda)(\essran f)=1$.
Since a Borel probability measure on a compact metrizable space is regular,
the restriction to the essential range is Radon.
Thus the original pushforward measure is also Radon.
\end{proof}

For the converse implication below we shall use the construction of the metric in \NamedRef{Lemma}{lem:universal-compact-support} directly.
\begin{lemma}\leavevmode\label{lem:universal-compact-range}
Let
$\MeasuredSpace{P}{\mathcal F}{\lambda}$
be a probability space,
let
$A$
be a nonempty metrizable space,
let
$f\colon P\to A$
be a strongly measurable map,
and let
$1\le p_0<\infty$.
Then
$f$
has finite moment of order
$p_0$
for every
$d\in\yometsp{A}$
if and only if
$\essran f$
is compact.
\end{lemma}
\begin{proof}
Put
$\mu=f\Pushforward\lambda$.
Then
$\supp\mu=\essran f$.
If this set is compact,
then sufficiency follows from \NamedRef{Lemmas}{lem:compact-essential-radon} and \ref{lem:universal-compact-support}.
Conversely,
assume that the essential range is noncompact.
Construct the open sets
$V_j$
and the metric
$d_g$
as in the proof of \NamedRef{Lemma}{lem:universal-compact-support},
taking
$m_j=\lambda(f^{-1}(V_j))>0$.
This construction does not require
$\mu$
to be Radon.
Thus
\[
 \int_P d_g(f(t),a_0)^{p_0}\,d\lambda(t)
 \ge\sum_{j=0}^{\infty}m_j^{-1}\lambda(f^{-1}(V_j))=\infty.
\]
This proves necessity.
\end{proof}

We next use the same condition to characterize continuity for families of measures and families of functions.
Let
$X$
be a topological space,
let
$A$
be a nonempty metrizable space,
and fix a probability space
$\MeasuredSpace{P}{\mathcal F}{\lambda}$.
Write
$\Phi$
for either
$J\colon X\to\ProbabilityMeasures(A)$
or
$F\colon X\to M_\lambda(P,A)$.
For
$x\in X$,
$d\in\yometsp{A}$,
and a finite exponent
$p\ge1$,
put
$K_x=\supp J(x)$
and
$D_{p,d}=\WModel_p[d]$
in the case of
$J$,
and put
$K_x=\essran F(x)$
and
$D_{p,d}=\LModel_p[d]$
in the case of
$F$.
For a fixed pair
$d,p$
we say that the family \emph{satisfies the moment condition} if each
$\Phi(x)$
belongs to the corresponding moment space of order
$p$.
Here we fix
$\Phi$
before choosing the input metric.
A space is \emph{first countable} if each point has a countable neighborhood base.
A \emph{closed embedding} is an embedding whose image is closed in the codomain.

\begin{theorem}\leavevmode\label{thm:common-compact-criterion}
Let
$X$
be a first countable space and let
$A$
be a nonempty metrizable space.
Fix
$\Phi$
as above and a finite exponent
$p_0\ge1$.
Then the following two conditions together are necessary and sufficient for
$\Phi$
to satisfy the moment condition of order
$p_0$
and to be continuous with respect to
$D_{p_0,d}$
for every
$d\in\yometsp{A}$.
\begin{enumerate}
\renewcommand*{\theenumi}{\textup{(C\arabic{enumi})}}
\renewcommand*{\labelenumi}{\theenumi}
\item\label{item:bounded-reference} For some bounded
$\rho\in\yometsp{A}$,
the map
$\Phi$
is continuous with respect to
$D_{p_0,\rho}$.
\item\label{item:sequence-host} For every convergent sequence
$x_n\to x$,
the set
\begin{equation}\label{eq:sequence-compact-host}
 \cl_A\left(K_x\cup\bigcup_{n\in\Nzero}K_{x_n}\right)
\end{equation}
is compact.
\end{enumerate}
The same two conditions are necessary and sufficient if we require the moment condition and continuity for all
$d\in\yometsp{A}$
and
$1\le p<\infty$.
\end{theorem}

When
$X$
is metrizable,
we can reformulate the condition on convergent sequences as follows.
The proofs of \NamedRef{Theorem}{thm:common-compact-criterion} and the following corollary appear on pages~\pageref{proof:common-compact-criterion} and~\pageref{proof:compact-host-source},
respectively.
\begin{corollary}\leavevmode\label{cor:compact-host-source}
Use the notation of \NamedRef{Theorem}{thm:common-compact-criterion}.
If
$X$
is metrizable,
then the compactness of \eqref{eq:sequence-compact-host} for every convergent sequence and its limit is equivalent to the following assertion.
For every compact set
$C\subset X$,
the set
\begin{equation}\label{eq:compact-source-host}
 \cl_A\left(\bigcup_{x\in C}K_x\right)
\end{equation}
is compact.
\end{corollary}

\begin{proof}[Proof of \NamedRef{Theorem}{thm:common-compact-criterion}]\phantomsection\label{proof:common-compact-criterion}
We prove necessity.
Continuity for all compatible metrics implies \ref{item:bounded-reference} immediately.
Each
$K_x$
is compact by \NamedRef{Lemmas}{lem:universal-compact-support} and \ref{lem:universal-compact-range}.
For the sake of contradiction,
suppose that \ref{item:sequence-host} fails.
Then for some convergent sequence
$x_n\to x$
the set in \eqref{eq:sequence-compact-host} is noncompact.
Fix a bounded compatible metric
$\rho$.
Take a sequence in \eqref{eq:sequence-compact-host} with no convergent subsequence.
Approximate its term of index
$j$
by a point of
$K_x\cup\bigcup_{n\in\Nzero}K_{x_n}$
with error less than
$2^{-j}$
in the metric
$\rho$.
The resulting sequence still has no convergent subsequence in
$A$.
Since each finite union
$K_x\cup\bigcup_{n=0}^N K_{x_n}$
is compact,
we may pass to a subsequence to obtain
a strictly increasing sequence of indices
$\set{n_j}_{j\in\Nzero}$
and distinct points
$b_j\in K_{x_{n_j}}\setminus K_x$.
As in the proof of \NamedRef{Lemma}{lem:universal-compact-support},
choose balls disjoint from the closed set
$K_x$.
More precisely,
take the radius of the ball centered at
$b_j$
to be less than
$2^{-j}$,
less than
$\rho(b_j,K_x)/3$,
and less than one third of the distance to the set of the other centers.
These balls are pairwise disjoint and locally finite.
For each ball choose a continuous function
$h_j\colon A\to[0,1]$
supported in it.
Require each
$h_j$
to equal
$1$
on an open neighborhood
$V_j$
of
$b_j$,
and put
$m_j=J(x_{n_j})(V_j)$
or
$m_j=\lambda(F(x_{n_j})^{-1}(V_j))$,
as appropriate.
Then
$m_j>0$.
Put
\[
 \begin{aligned}
 g\colon A&\to[0,\infty),& g(a)&=\sum_{j=0}^\infty m_j^{-1/p_0}h_j(a),\\
 d_g\colon A\times A&\to[0,\infty),&
 d_g(a,b)&=\rho(a,b)+\abs{g(a)-g(b)}.
 \end{aligned}
\]
By local finiteness,
$g$
is continuous and
$d_g$
is a compatible metric.
We have
$g\restr_{K_x}=0$,
and for
$a\in V_j$
we have
$g(a)=m_j^{-1/p_0}$.
Thus if
$a\in V_j$
and
$b\in K_x$,
then
$d_g(a,b)^{p_0}\ge m_j^{-1}$.
In the case of measures,
each coupling of
$J(x_{n_j})$
and
$J(x)$
assigns mass
$m_j$
to
$V_j\times K_x$.
In the case of functions,
$F(x)$
takes values in
$K_x$
almost everywhere,
and the set on which
$F(x_{n_j})$
takes values in
$V_j$
has measure
$m_j$.
In either case,
\[
 D_{p_0,d_g}(\Phi(x_{n_j}),\Phi(x))^{p_0}\ge m_j m_j^{-1}=1,
\]
contradicting continuity for
$d_g$.

Conversely,
fix a metric
$\rho$
as in \ref{item:bounded-reference} and assume \ref{item:sequence-host}.
Applying \ref{item:sequence-host} to the constant sequence
$x_n=x$,
we see that each
$K_x$
is compact.
Thus the moment condition holds for all compatible metrics and finite exponents.
To prove continuity,
fix a convergent sequence
$x_n\to x$,
a metric
$d\in\yometsp{A}$,
and a finite exponent
$q\ge1$.
Denote the compact set in \eqref{eq:sequence-compact-host} by
$K$
and put
$M=\diam\MetricSpace{K}{d}$.
For
$\eps>0$
choose
$\eta>0$
such that if
$a,b\in K$
and
$\rho(a,b)<\eta$,
then
$d(a,b)<\eps$.
For
$a,b\in K$
we have
\[
 d(a,b)^q\le\eps^q+M^q\ind_{\set{\rho(a,b)\ge\eta}}
 \le\eps^q+M^q\eta^{-p_0}\rho(a,b)^{p_0}.
\]
Every coupling of
$J(x_n)$
and
$J(x)$
is concentrated on
$K\times K$.
Integrate this inequality and take the infimum over the couplings on both sides.
In the case of functions,
choose representatives
$f_n,f\colon P\to A$
of
$F(x_n),F(x)$,
respectively.
By \NamedRef{Lemma}{lem:essential-range},
for almost every
$t\in P$
we have
$(f_n(t),f(t))\in K\times K$.
Substitute this pair for
$(a,b)$
and integrate with respect to
$\lambda$.
In either case we obtain
\begin{equation}\label{eq:compact-host-metric-transfer}
 D_{q,d}(\Phi(x_n),\Phi(x))^q
 \le\eps^q+M^q\eta^{-p_0}
      D_{p_0,\rho}(\Phi(x_n),\Phi(x))^{p_0}.
\end{equation}
By \ref{item:bounded-reference},
$D_{p_0,\rho}(\Phi(x_n),\Phi(x))\to0$.
Keeping
$\eps$
and
$\eta$
fixed,
we take the upper limit in \eqref{eq:compact-host-metric-transfer}.
Thus
\[
 \limsup_{n\to\infty}D_{q,d}(\Phi(x_n),\Phi(x))^q\le\eps^q.
\]
Since
$\eps>0$
is arbitrary,
we have
$\Phi(x_n)\to\Phi(x)$.
By first countability of
$X$,
sequential continuity implies continuity.
\end{proof}

\begin{proof}[Proof of \NamedRef{Corollary}{cor:compact-host-source}]\phantomsection\label{proof:compact-host-source}
Applying \eqref{eq:compact-source-host} to the compact set consisting of a convergent sequence and its limit,
we obtain the compactness of \eqref{eq:sequence-compact-host}.
Conversely,
assume \ref{item:sequence-host}.
For the sake of contradiction,
suppose that for some compact set
$C\subset X$
the set in \eqref{eq:compact-source-host} is noncompact.
Take a sequence in the closure in \eqref{eq:compact-source-host} with no convergent subsequence.
Approximating its terms by points of the union with errors less than
$2^{-n}$
in a fixed compatible metric and passing to a subsequence,
we obtain
$x_n\in C$
and pairwise distinct points
$a_n\in K_{x_n}$
such that
$\set{a_n\mid n\in\Nzero}$
has no accumulation point in
$A$.
Since
$C$
is compact and metrizable,
there is a subsequence
$\set{x_{n_j}}_{j\in\Nzero}$
converging to some
$x\in C$.
By assumption the set
\[
 \cl_A\left(K_x\cup\bigcup_{j\in\Nzero}K_{x_{n_j}}\right)
\]
is compact.
However,
it contains the infinite set
$\set{a_{n_j}\mid j\in\Nzero}$
with no accumulation point,
a contradiction.
This proves the equivalence of the two compactness conditions.
\end{proof}

Next we show how to test the embedding properties using a bounded compatible metric.

\begin{corollary}\leavevmode\label{cor:common-embedding-transfer}
Let
$X,A,\Phi,p_0$
be as in \NamedRef{Theorem}{thm:common-compact-criterion} and fix a bounded
$\rho\in\yometsp{A}$.
Choose either the embedding property or the closed embedding property.
If \ref{item:sequence-host} holds and
$\Phi$
has the chosen property with respect to
$D_{p_0,\rho}$,
then for all
$d\in\yometsp{A}$
and
$1\le p<\infty$
the map
$\Phi$
has the same property with respect to
$D_{p,d}$.
\end{corollary}
\begin{proof}
Since \ref{item:bounded-reference} also holds,
\NamedRef{Theorem}{thm:common-compact-criterion} implies the moment condition and continuity for each input.
Injectivity is independent of the input.
Fix
$d\in\yometsp{A}$
and
$1\le q<\infty$.
For the continuity of the inverse and the closedness of the image,
we use the following implication.
For the metric
$d$,
consider the moment space of order
$q$.
For a sequence
$\set{\theta_n}_{n\in\Nzero}$
and a point
$\theta$
in this space,
we have
\begin{equation}\label{eq:bounded-reference-transfer}
 D_{q,d}(\theta_n,\theta)\to0
 \quad\Longrightarrow\quad D_{p_0,\rho}(\theta_n,\theta)\to0.
\end{equation}
To prove this implication,
let
$\rho\le R$
and fix
$\eps,\alpha>0$.
Denote the probability measure corresponding to the limit by
$\sigma$.
Thus
$\sigma=\theta$
in the case of measures and
$\sigma=\theta\Pushforward\lambda$
in the case of functions.
For each
$a\in A$
take
$r_a>0$
such that
$\yoopenball{a}{2r_a}{d}\subset \yoopenball{a}{\eps/2}{\rho}$.
By the Radon property or the separability of the essential range,
$\sigma$
is concentrated on a separable subspace.
Countably many of the balls
$\yoopenball{a}{r_a}{d}$
therefore cover this subspace.
We can then take a nonempty finite set
$L\subset A$
such that
\[
 U=\bigcup_{a\in L}\yoopenball{a}{r_a}{d},\qquad
 \sigma(U)>1-\alpha,\qquad \eta=\min_{a\in L}r_a>0.
\]
If
$b\in U$
and
$d(b,c)<\eta$,
then
$b,c\in \yoopenball{a}{2r_a}{d}$
for some
$a\in L$
and hence
$\rho(b,c)<\eps$.
Consequently,
for
$b,c\in A$
we have
\[
 \rho(b,c)^{p_0}
 \le \eps^{p_0}+R^{p_0}\bigl(\ind_{A\setminus U}(b)+\eta^{-q}d(b,c)^q\bigr).
\]
For measures integrate over
$A\times A$
against any coupling of
$\theta$
and
$\theta_n$
in this order,
and take the infimum over these couplings.
For functions take representatives
$f,f_n$
of
$\theta,\theta_n$,
substitute
$(b,c)=(f(t),f_n(t))$,
and integrate over
$P$
with respect to
$\lambda$.
In both cases the integral of the indicator is
$\sigma(A\setminus U)<\alpha$.
Thus we obtain
\[
 D_{p_0,\rho}(\theta_n,\theta)^{p_0}
 \le\eps^{p_0}+R^{p_0}\bigl(\alpha+\eta^{-q}D_{q,d}(\theta_n,\theta)^q\bigr).
\]
Letting
$n\to\infty$
and then taking
$\alpha,\eps$
arbitrarily small,
we obtain \eqref{eq:bounded-reference-transfer}.
For bounded
$\rho$
each
$\theta$
satisfies the moment condition of order
$p_0$.
Setting
$\theta_n=\Phi(x_n)$
and
$\theta=\Phi(x)$,
we obtain
\[
 D_{q,d}(\Phi(x_n),\Phi(x))\to0
 \ \Longrightarrow\ D_{p_0,\rho}(\Phi(x_n),\Phi(x))\to0
 \ \Longrightarrow\ x_n\to x.
\]
The last implication follows from the continuity of the inverse of the assumed embedding.
Assume further that the image is closed with respect to
$D_{p_0,\rho}$.
If
$\theta_n=\Phi(x_n)$
converges with respect to
$D_{q,d}$
to
$\theta$,
then by \eqref{eq:bounded-reference-transfer} it also converges with respect to
$D_{p_0,\rho}$
to
$\theta$.
Thus
$\theta\in\Phi(X)$.
Since the target space is metrizable,
sequences suffice to test both properties.
\end{proof}

\begin{proof}[Proof of \NamedRef{Main Theorem}{thm:main-criterion}]\phantomsection\label{proof:main-criterion}
For any of the chosen properties,
the assumption implies \ref{item:bounded-reference}.
If the chosen property and the moment condition hold for all
$d,p$,
then in particular we have continuity for every metric at exponent
$p_0$.
By \NamedRef{Theorem}{thm:common-compact-criterion} we obtain \ref{item:sequence-host}.
Conversely,
if \ref{item:sequence-host} holds,
then \NamedRef{Theorem}{thm:common-compact-criterion} implies the moment condition and continuity for all
$d,p$.
For an embedding or a closed embedding,
we further apply \NamedRef{Corollary}{cor:common-embedding-transfer} to the pair
$\rho,p_0$
in the hypothesis.
\end{proof}

In \NamedRef{Main Theorem}{thm:main-criterion} we fixed a single map
$\Phi$.
There we choose a compact set for each convergent sequence.
We need no single compact set that works throughout an open neighborhood.
For a discrete target we obtain this stronger local condition.

\begin{corollary}\leavevmode\label{cor:local-finite-alphabet}
Let
$X$
be a first countable space,
let
$A$
be a nonempty discrete space,
and fix
$\Phi,p_0$
as in \NamedRef{Theorem}{thm:common-compact-criterion}.
If for every
$d\in\yometsp{A}$
the map
$\Phi$
satisfies the moment condition of order
$p_0$
and is continuous with respect to
$D_{p_0,d}$,
then for every
$x\in X$
there exist a finite set
$S\subset A$
and an open neighborhood
$U$
of the point such that for every
$y\in U$
we have
$K_y\subset S$.
\end{corollary}
\begin{proof}
By \NamedRef{Theorem}{thm:common-compact-criterion} we have \ref{item:sequence-host}.
Applying this condition to constant sequences,
we see that each
$K_y$
is compact and hence finite since the target is discrete.
For the sake of contradiction,
suppose that some
$x\in X$
has the property that for every open neighborhood
$U$
of this point the union
$\bigcup_{y\in U}K_y$
is infinite.
At
$x$
take a decreasing countable neighborhood base
$\set{U_n}_{n\in\Nzero}$
and inductively choose
$y_n\in U_n$
and
$a_n\in K_{y_n}$
so that
$a_n\notin K_x\cup\bigcup_{j<n}K_{y_j}$.
For
$n=0$
we take
$\bigcup_{j<n}K_{y_j}=\EmptySet$.
The choice is possible since each
$K_y$
is finite.
Then
$y_n\to x$,
but
$\bigcup_{n\in\Nzero}K_{y_n}$
contains all the distinct points
$a_n$.
This contradicts \ref{item:sequence-host}.
\end{proof}

For probability measures this local finiteness condition puts the image of a neighborhood in a finite-dimensional simplex.
\begin{corollary}\leavevmode\label{cor:discrete-local-euclidean}
Let
$X$
be a metrizable space,
let
$A$
be a nonempty discrete space,
and let
$1\le p_0<\infty$.
If a single map
$J\colon X\to\ProbabilityMeasures(A)$
defines an embedding into
$\WModel_{p_0,d}(A)$
for every
$d\in\yometsp{A}$,
then each point of
$X$
has an open neighborhood embeddable into a finite-dimensional Euclidean space.
\end{corollary}
\begin{proof}
Fix
$x\in X$
and apply \NamedRef{Corollary}{cor:local-finite-alphabet} to
$\Phi=J$
to obtain an open neighborhood
$U$
and a finite set
$S$.

On
$A$
take the metric
$\rho_0$
assigning distance
$1$
to any two distinct points.
The image
$J(U)$
lies in the probability simplex on
$S$.
If
$\Card(S)\ge2$,
then by \NamedRef{Theorem}{thm:discrete-w-formula} the distance
$\WModel_{p_0}[\rho_0]$
raised to the power
$p_0$
is half the distance between the coordinate vectors in
$\ell^1$.
Since the last coordinate depends continuously on the others,
this simplex embeds into
$\R^{\Card(S)-1}$.
The same holds when
$\Card(S)=1$
since the simplex then consists of a single point.
Composing
$J\restr_U$
with this embedding of the simplex yields the required map.
\end{proof}

For functions with values in a fixed finite set,
we estimate the density of the target by approximating the inverse images of the individual points.
\begin{corollary}\leavevmode\label{cor:discrete-local-density}
Let
$X$
be a metrizable space,
let
$A$
be a nonempty discrete space,
and let
$1\le p_0<\infty$.
Denote the measure algebra of the probability space
$\MeasuredSpace{P}{\mathcal F}{\lambda}$
by
$\mathfrak A_\lambda$
and put
$\tau=\max\set{\aleph_0,\dens\mathfrak A_\lambda}$.
If a single map
$F\colon X\to M_\lambda(P,A)$
defines an embedding into
$\LModel^{p_0}_{\lambda,d}(P,A)$
for every
$d\in\yometsp{A}$,
then each point of
$X$
has an open neighborhood of density at most
$\tau$.
\end{corollary}
\begin{proof}
For any
$x\in X$
apply \NamedRef{Corollary}{cor:local-finite-alphabet} to
$\Phi=F$
to obtain an open neighborhood
$U$
and a finite set
$S$.
By \NamedRef{Lemma}{lem:essential-range},
for each
$y\in U$
the class
$F(y)$
has an
$S$-valued
representative.
On
$A$
take the discrete metric assigning distance
$1$
to distinct points and denote it by
$\rho_0$.
Well-order
$S$
and fix a dense subset of the measure algebra of cardinality at most
$\tau$.
For an
$S$-valued
function
$f$
and
$\eps>0$,
choose for each
$s\in S$
a representative
$B_s$
of an element of this dense subset such that
$\lambda(B_s\mathbin{\triangle} f^{-1}(\set{s}))<\eps/\Card(S)$.
For
$t\in P$,
among the indices satisfying
$t\in B_s$
take the first
$s$
as
$g(t)$.
If there is no such
$s$,
take the least element of
$S$
instead.
If
$f(t)\ne g(t)$,
then
$t$
belongs to at least one of the symmetric differences above.
Thus
$\LModel_{p_0}[\rho_0](f,g)^{p_0}=\lambda\set{t\in P\mid f(t)\ne g(t)}<\eps$.
Each equivalence class of such functions
$g$
is determined by finitely many elements of the dense subset of the measure algebra.
There are at most
$\tau$
such classes.
Hence the density of
$\LModel^{p_0}_{\lambda,\rho_0}(P,S)$
is at most
$\tau$.
Since the density of a subspace of a metrizable space does not exceed that of the whole space and
$F\restr_U$
is an embedding,
we have
$\dens U=\dens F(U)\le\tau$.
\end{proof}

In a nonseparable Hilbert space every nonempty open set has the density of the whole space.
We shall use the resulting lower bound in \NamedRef{Corollary}{cor:binary-density-sharp}.
\begin{corollary}\leavevmode\label{cor:hilbert-source-density}
Let
$\kappa$
be an uncountable cardinal,
put
$X=\HilbertSpace{\kappa}$,
and let
$A$
be a nonempty discrete space.
Fix a probability space
$\MeasuredSpace{P}{\mathcal F}{\lambda}$
and a finite exponent
$p_0\ge1$.
If there is a single map
$F\colon X\to M_\lambda(P,A)$
which for every
$d\in\yometsp{A}$
is an embedding into
$\LModel^{p_0}_{\lambda,d}(P,A)$,
then
$\dens\mathfrak A_\lambda\ge\kappa$.
\end{corollary}
\begin{proof}
By \NamedRef{Corollary}{cor:discrete-local-density} there exists a nonempty open set
$U\subset X$
with
$\dens U\le\max\set{\aleph_0,\dens\mathfrak A_\lambda}$.
Take an open ball in
$U$
with center
$z$
and radius
$r>0$.
For the standard orthonormal basis
$\set{e_\alpha}_{\alpha<\kappa}$,
the points
$z+(r/2)e_\alpha$
lie in this ball and any two distinct such points are at distance
$r/\sqrt{2}$.
Thus
$\kappa\le\dens U\le\max\set{\aleph_0,\dens\mathfrak A_\lambda}$.
Since
$\kappa$
is uncountable,
we obtain
$\kappa\le\dens\mathfrak A_\lambda$.
\end{proof}
\subsection{Testing with complete metrics and proper metrics}

We can test continuity and the embedding properties for all compatible metrics using only complete compatible metrics or only proper compatible metrics.
A metric is \emph{proper} if every closed ball of finite radius is compact.
If the family of proper compatible metrics is empty,
any assumption on all its members holds vacuously.
We therefore assume the existence of a metric of the kind used in each test.

In the test with proper metrics we shall need to recover convergence in the domain from convergence in a bounded metric on the target.
For each convergent sequence we construct a proper metric that preserves its convergence.
\begin{lemma}\leavevmode\label{lem:slow-proper-metric}
Let
$\MetricSpace{A}{b}$
be a nonempty proper metric space and put
$\rho=\min\set{1,b}$.
Take either measures
$\mu_n,\mu\in\ProbabilityMeasures(A)$
or,
on a probability space
$\MeasuredSpace{P}{\mathcal F}{\lambda}$,
functions
$f_n,f\in M_\lambda(P,A)$,
where
$n\in\Nzero$.
Assume that the measures converge with respect to
$\yowasdis{\rho}$
to
$\mu$
or that the functions converge in measure to
$f$,
respectively.
Then there exists a continuous strictly increasing unbounded concave function
$\varphi\colon[0,\infty)\to[0,\infty)$
such that
$\varphi(0)=0$
and
$v=\varphi\circ b$
is a proper compatible metric.
Moreover,
for this same
$v$
all terms of the sequence and its limit have finite moments of every finite order,
and for each finite
$q\ge1$
we have convergence with respect to
$\WModel_q[v]$
or
$\LModel_q[v]$,
respectively.
\end{lemma}
\begin{proof}
Fix
$a_0\in A$
and define
$r\colon A\to[0,\infty)$
by
$r(a)=b(a,a_0)$.
We have
$A=\bigcup_{n\in\Nzero}\yoclosedball{a_0}{n+1}{b}$.
Each closed ball is a compact metric space and hence separable.
Thus
$A$
is separable.
Every Cauchy sequence lies in a single closed ball and hence converges.
Thus
$\MetricSpace{A}{b}$
is complete.
Therefore
$A$
is a Polish space,
and pushforward measures under strongly measurable functions into this space are Radon.
In the case of functions,
put
$\mu_n=(f_n)\Pushforward\lambda$
and
$\mu=f\Pushforward\lambda$.
Since
$A\times A$
is also Polish,
the pushforward measure under the measurable pair
$(f_n,f)$
is a Radon probability measure.
For every
$\eps>0$
we have
\[
 \yowasdis{\rho}(\mu_n,\mu)\le\LModel_1[\rho](f_n,f)
 \le\eps+\lambda\set{t\in P\mid \rho(f_n(t),f(t))>\eps}.
\]
By convergence in measure,
the upper limit of the right-hand side is at most
$\eps$.
Hence
$\yowasdis{\rho}(\mu_n,\mu)\to0$.

We first show that for each
$\eps>0$
there exists
$L>0$
such that
\[
 \inf_{n\in\Nzero}\mu_n(\yoclosedball{a_0}{L}{b})\ge 1-\eps,\qquad
 \mu(\yoclosedball{a_0}{L}{b})\ge 1-\eps.
\]
For
$R>0$
define a continuous function
$\chi_R\colon A\to[0,1]$
by
$\chi_R(a)=\max\set{0,\min\set{1,2-r(a)/R}}$.
Take
$R$
such that
$\mu(r\le R)>1-\eps$.
By \NamedRef{Lemma}{lem:bounded-weak} the sequence
$\mu_n$
converges weakly to
$\mu$.
Thus for all sufficiently large
$n$,
$\mu_n(r\le2R)\ge\int_A\chi_R\,d\mu_n>1-\eps$.
For the finitely many remaining measures
$\mu_n$,
we also have
$\mu_n(r\le L)\to1$
as
$L\to\infty$.
Hence it suffices to take
$L\ge2R$
sufficiently large.

Choose a strictly increasing sequence
$\set{R_j}_{j\in\Nzero}$
of nonnegative real numbers such that
$R_0=0$,
the differences
$R_{j+1}-R_j$
are nondecreasing,
and
\begin{equation}\label{eq:slow-radial-tails}
 \sup_{n\in\Nzero}\mu_n(r>R_j)\le2^{-j^2},\qquad
 \mu(r>R_j)\le2^{-j^2}
 \quad(j\in\Nzero).
\end{equation}
For
$j=0$
the estimate is automatic since the measures are probability measures.
Taking
$\eps=1/2$
in the uniform bound on the masses of balls,
choose
$R_1>0$
so that \eqref{eq:slow-radial-tails} holds for
$j=1$.
For
$j\in\Nzero$,
after choosing the radii up to
$R_{j+1}$,
choose
$R_{j+2}$
at least as large as
$2R_{j+1}-R_j$
and large enough for the estimate in \eqref{eq:slow-radial-tails} at index
$j+2$
to hold.
Then
$R_j\ge jR_1$,
so
$R_j\to\infty$.
Define
$\varphi\colon[0,\infty)\to[0,\infty)$
by
\[
 \varphi(s)=j+\frac{s-R_j}{R_{j+1}-R_j}\qquad(R_j\le s\le R_{j+1}).
\]
The two adjacent formulas agree at their common endpoint.
Since the slopes are positive and nonincreasing,
$\varphi$
is continuous,
strictly increasing,
unbounded,
and concave.
By concavity and
$\varphi(0)=0$,
for
$s,t>0$
we have
\[
 \varphi(s)\ge\frac{s}{s+t}\varphi(s+t),\qquad
 \varphi(t)\ge\frac{t}{s+t}\varphi(s+t).
\]
Hence
$\varphi(s+t)\le\varphi(s)+\varphi(t)$.
Thus
$v=\varphi\circ b$
is a metric.
By continuity at zero and strict monotonicity it induces the same topology as
$b$.
Since
$\yoclosedball{a}{R}{v}=\yoclosedball{a}{\varphi^{-1}(R)}{b}$
is compact,
$v$
is proper.

Fix a finite exponent
$q\ge1$.
For
$j\in\Nzero$
we have
$\varphi(r(a))\le j+1$
whenever
$R_j<r(a)\le R_{j+1}$.
Summing over the annuli with
$j\ge J$
and applying \eqref{eq:slow-radial-tails},
we obtain
\begin{equation}\label{eq:slow-moment-tails}
 \sup_{n\in\Nzero}\int_{\set{r>R_J}}\varphi(r(a))^q\,d\mu_n(a)
 \le\sum_{j\ge J}(j+1)^q2^{-j^2}\longrightarrow0
 \quad(J\to\infty),
\end{equation}
and the same estimate holds for
$\mu$.
In particular all the moments of order
$q$
are finite.
For measures choose couplings
$\pi_n\in\Gamma(\mu_n,\mu)$
such that
$\int_{A\times A}\rho(a,c)\,d\pi_n(a,c)\le\yowasdis{\rho}(\mu_n,\mu)+2^{-n}$,
and for functions use the pushforward measure
$\pi_n=(f_n,f)\Pushforward\lambda$
of the pair evaluated at the same time.
In both cases
$\int_{A\times A}\rho(a,c)\,d\pi_n(a,c)\to0$.
On the compact ball
$K_J=\yoclosedball{a_0}{R_J}{b}$,
the metric
$v$
is bounded and uniformly continuous with respect to
$\rho$.
In fact,
for
$0<\eta<1$
and
$a,c\in K_J$
we have
$v(a,c)\le\varphi(\eta)$
if
$\rho(a,c)<\eta$,
and
$v(a,c)\le 2J$
in all cases.
As in \eqref{eq:compact-host-metric-transfer},
we obtain
\[
 \int_{K_J\times K_J}v(a,c)^q\,d\pi_n(a,c)
 \le\varphi(\eta)^q+\frac{(2J)^q}{\eta}\int_{A\times A}\rho(a,c)\,d\pi_n(a,c).
\]
Letting
$n\to\infty$
and then
$\eta\to0$
shows that the integral over
$K_J\times K_J$
tends to zero for each fixed
$J$.
On the other hand,
for
$(a,c)\in(A\times A)\setminus(K_J\times K_J)$
we have
\[
 v(a,c)^q
 \le 2^q\left(\varphi(r(a))^q\ind_{\set{r(a)>R_J}}
              +\varphi(r(c))^q\ind_{\set{r(c)>R_J}}\right).
\]
Indeed,
if only one point lies outside the ball,
then the value of
$\varphi$
at the radius of the point inside is at most
$J$
and hence at most the corresponding value for the point outside.
If both points lie outside,
use the triangle inequality and
$(u+w)^q\le2^{q-1}(u^q+w^q)$.
Integrating over the complement of
$K_J\times K_J$
and using the marginals
$\mu_n,\mu$,
we see from \eqref{eq:slow-moment-tails} that
\[
 \limsup_{n\to\infty}\int_{A\times A}v(a,c)^q\,d\pi_n(a,c)
 \le 2^{q+1}\sum_{j\ge J}(j+1)^q2^{-j^2}.
\]
This integral bounds
$\WModel_q[v](\mu_n,\mu)^q$
from above in the measure case and equals
$\LModel_q[v](f_n,f)^q$
in the function case.
Letting
$J\to\infty$
yields the asserted convergence.
\end{proof}

We first consider complete metrics.
In this case we can take the bounded reference metric itself to be complete.
\begin{proposition}\leavevmode\label{prop:complete-proper-testing}
Let
$X$
be a first countable space and let
$A$
be a nonempty metrizable space.
Fix a map
$\Phi$
as in \NamedRef{Theorem}{thm:common-compact-criterion} and a finite exponent
$p_0\ge1$.
Choose one of the properties of being continuous,
being an embedding,
or being a closed embedding.
Assume that
$A$
admits a complete compatible metric.
Then the requirement that for every complete compatible metric
$d$
the map
$\Phi$
satisfy the moment condition of order
$p_0$
and have the chosen property with respect to
$D_{p_0,d}$
is equivalent to requiring that for all
$d\in\yometsp{A}$
and
$1\le p<\infty$
the map
$\Phi$
satisfy the moment condition of order
$p$
and have the same property with respect to
$D_{p,d}$.
\end{proposition}
\begin{proof}
We deduce the condition for all compatible metrics and finite exponents from the condition for complete compatible metrics at exponent
$p_0$.
The converse is immediate.
Take a complete compatible metric
$b$.
Since
$\rho=\min\set{1,b}$
is complete as well,
by assumption
$\Phi$
has the chosen property with respect to
$D_{p_0,\rho}$.
In the proofs of \NamedRef{Lemmas}{lem:universal-compact-support} and \ref{lem:universal-compact-range} and \NamedRef{Theorem}{thm:common-compact-criterion} replace the auxiliary metric by
\[
 d_g(u,v)=b(u,v)+\abs{g(u)-g(v)}\qquad(u,v\in A).
\]
This metric is complete since it dominates
$b$
and induces the same topology as
$b$.
If some
$K_x$
were noncompact,
then for a complete metric of this form the moment of order
$p_0$
would be infinite.
If \ref{item:sequence-host} failed,
then continuity with respect to
$D_{p_0,d_g}$
would fail along some convergent sequence.
Both cases contradict the assumption.
Thus \ref{item:sequence-host} holds.
We can now apply \NamedRef{Main Theorem}{thm:main-criterion} with the bounded metric
$\rho$.
\end{proof}

A bounded compatible metric on a noncompact space cannot be proper.
For the inverse of an embedding we shall instead apply \NamedRef{Lemma}{lem:slow-proper-metric} to each convergent sequence.
\begin{proposition}\leavevmode\label{prop:proper-testing}
Fix
$X,A,\Phi,p_0$
and one of the three properties as in \NamedRef{Proposition}{prop:complete-proper-testing}.
Assume that
$A$
admits a proper compatible metric.
Then the requirement that for every proper compatible metric
$d$
the map
$\Phi$
satisfy the moment condition of order
$p_0$
and have the chosen property with respect to
$D_{p_0,d}$
is equivalent to requiring that for all
$d\in\yometsp{A}$
and
$1\le p<\infty$
the map
$\Phi$
satisfy the moment condition of order
$p$
and have the same property with respect to
$D_{p,d}$.
\end{proposition}
\begin{proof}
Assume that the condition holds for every proper compatible metric.
We prove the conclusion for all compatible metrics and finite exponents.
The converse is immediate.
Take a proper compatible metric
$b$
and a continuous function
$g\colon A\to[0,\infty)$.
As in the proof of \NamedRef{Proposition}{prop:complete-proper-testing},
put
$d_g(a,u)=b(a,u)+\abs{g(a)-g(u)}$
for
$a,u\in A$.
Since
$d_g\ge b$,
for
$a\in A$
and
$R>0$
we have
\[
 \set{u\in A\mid d_g(a,u)\le R}\subset\set{u\in A\mid b(a,u)\le R}.
\]
The set on the left is closed and the set on the right is compact.
Thus
$d_g$
is proper.
We again obtain the compactness of each
$K_x$
and condition \ref{item:sequence-host}.
Since
$\rho=\min\set{1,b}\le b$,
continuity for
$b$
implies continuity for
$\rho$.
The moment condition and continuity for all compatible metrics and finite exponents follow from \NamedRef{Theorem}{thm:common-compact-criterion}.

For embeddings,
injectivity follows from the assumption for
$b$.
Assume that
$\Phi(x_n)$
converges with respect to
$D_{p_0,\rho}$
to
$\Phi(x)$.
For measures the monotonicity of integral norms on a probability space implies
$\yowasdis{\rho}\le\WModel_{p_0}[\rho]$.
For functions Markov's inequality implies convergence in measure with respect to
$\rho$.
Thus by \NamedRef{Lemma}{lem:slow-proper-metric} we can take a proper compatible metric
$v$
such that
$\Phi(x_n)$
also converges with respect to
$D_{p_0,v}$
to
$\Phi(x)$.
By the continuity of the inverse for
$v$,
we have
$x_n\to x$.
Thus
$\Phi$
is an embedding with respect to
$D_{p_0,\rho}$.
For closed embeddings,
assume that
$\Phi(x_n)$
converges with respect to
$D_{p_0,\rho}$
to some point
$\theta$
of the corresponding moment space.
Applying \NamedRef{Lemma}{lem:slow-proper-metric} with
$\theta$
as the limit,
we see that
$\theta$
has finite moment with respect to
$v$
of order
$p_0$
and that
$\Phi(x_n)\to\theta$
with respect to
$D_{p_0,v}$.
Since the image is closed for this
$v$,
we have
$\theta\in\Phi(X)$.
Hence the image is also closed with respect to
$D_{p_0,\rho}$.
Applying \NamedRef{Corollary}{cor:common-embedding-transfer} in these two cases proves the respective conclusions for all compatible metrics and finite exponents.
In this argument we chose
$v$
according to the sequence while keeping the map
$\Phi$
and its values fixed.
\end{proof}

\section{Common extensions by functions and extension of kernels}\label{sec:common-functions}
We replace the auxiliary points of \NamedRef{Section}{sec:common-noncomplete} by functions with two values to obtain a family of
$A$-valued
functions.
To extend continuous kernels by this family we use the criterion for essential ranges from \NamedRef{Section}{sec:common-criterion}.
\subsection{Proof of Main Theorem~\ref*{thm:main-functions} (replacing auxiliary points by two-valued functions)}\label{subsec:proof-main-functions}

If
$A$
has at least two points,
then we can retain
$A$
as the target by replacing the auxiliary points by independent two-valued functions.
This construction works for arbitrary densities.
We choose the density of the measure algebra of the probability space according to the density of
$X$.
In the separable case we can subsequently transfer the construction to the standard interval.

\begin{theorem}\leavevmode\label{thm:large-probability-lp}
Let
$X$
be a metrizable space and let
$A$
be a closed subspace of it.
Put
$\kappa=\max\set{\aleph_0,\dens X}$
and equip
$P=I\times\set{0,1}^\kappa$
with the completion
$\lambda$
of the Radon product of Lebesgue measure and the fair Bernoulli measures.
If
$A$
has at least two points,
then there exists a single map
$G\colon X\to M_\lambda(P,A)$
such that
$G(a)=c_a$
for every
$a\in A$
and such that for each
$d\in\yometsp{A}$
and
$1\le p<\infty$
the map
\[
 G\colon X\to\LModel^p_{\lambda,d}(P,A)
\]
is an embedding.
For every
$x\in X$
the class
$G(x)$
has a representative with finite range.
Define the pullback operator
$E_p\colon\yometsp{A}\to\yometsp{X}$
for
$d\in\yometsp{A}$
and
$x,y\in X$
by
\[
 E_p(d)(x,y)=\LModel_{p}[d](G(x),G(y)).
\]
This operator is isometric,
monotone,
and positively homogeneous on all of
$\yometsp{A}$
and preserves diameter.
Moreover,
$E_1$
is additive.
If
$X$
is completely metrizable,
then we can choose
$G$
so that for all
$d,p$
the image
$G(X)$
is closed and
$E_p(d)$
is complete if and only if
$d$
is complete.
\end{theorem}
\begin{proof}
Fix two distinct points
$a_0,a_1$
of
$A$.
In \NamedRef{Theorem}{thm:common-marker-embedding} use
$a_0$
as the base point and take
$\Card(Z)=\kappa$.
Identify
$Z$
with
$\kappa$
by a bijection,
and let
$F$
be the family of functions constructed in that theorem.
On
$\set{0,1}^Z$
take the Radon product probability measure under which the coordinates are independent and take the values
$0,1$
with probability
$1/2$
each.
Denote this measure by
$\beta$.
Equip
$P=I\times\set{0,1}^Z$
with the completion
$\lambda$
of the Radon product measure.
To see that these measures exist,
first consider the space
$\set{0,1}^Z$.
We call a continuous real-valued function on this space a \emph{cylinder function} if it depends on only finitely many coordinates.
These functions form an algebra containing the constants and separating points.
By the Stone--Weierstrass theorem this algebra is dense in the space of continuous real-valued functions in the uniform norm.
To each cylinder function assign its uniform average over the coordinates on which it depends.
Enlarging the finite set of coordinates used for averaging leaves the value unchanged.
This positive linear functional has norm
$1$
and hence extends uniquely to a continuous linear functional on the space of all continuous real-valued functions.
The extension is positive since we can approximate a nonnegative function by the positive parts of approximating cylinder functions.
The Radon probability measure obtained by the Riesz representation theorem is
$\beta$.
For the product with
$I$
we integrate the averages over finitely many binary coordinates with respect to Lebesgue measure on
$I$
and apply the same argument.
For each
$z\in Z$
define the coordinate projection
$\pi_z\colon\set{0,1}^Z\to\set{0,1}$
by
$\pi_z(\omega)=\omega_z$.
Each
$\pi_z$
is measurable.
Put
$\sigma=(\DiracProbability_0+\DiracProbability_1)/2$.
Then
$(\pi_z)\Pushforward\beta=\sigma$,
and for distinct
$z,w\in Z$
we have
$(\pi_z,\pi_w)\Pushforward\beta=\sigma\otimes\sigma$.
In this proof
$\LModel_{p;P}[d]$
denotes the integral metric for the measure
$\lambda$
and
$\LModel_{p;I}[d]$
denotes the integral metric for the measure
$m$.
For each
$c\in B=A\sqcup Z$
define a measurable map
$H_c\colon\set{0,1}^Z\to A$
as follows.
For
$a\in A$
put
$H_a(\omega)=a$,
and for
$z\in Z$
put
$H_z(\omega)=a_{\omega_z}$.
Put
$\tau=(\DiracProbability_{a_0}+\DiracProbability_{a_1})/2$.
For
$a\in A$
and distinct
$z,w\in Z$
we obtain from independence
\[
 (H_a)\Pushforward\beta=\DiracProbability_a,\quad (H_z)\Pushforward\beta=\tau,\quad
 (H_z,H_w)\Pushforward\beta=\tau\otimes\tau\quad(z,w\in Z,\ z\ne w).
\]
Thus for
$z\ne w$
the functions
$H_z$
and
$H_w$
have the same distribution,
yet
\[
 \beta\set{\omega\mid H_z(\omega)\ne H_w(\omega)}=\frac12.
\]
The integral metric detects this difference and hence distinguishes the auxiliary points.

For each
$x\notin A$
take the representative
$f_x\colon I\to B$
of
$F(x)$
chosen in \NamedRef{Theorem}{thm:common-marker-embedding} using \NamedRef{Lemma}{lem:interval-realization}.
For
$x\in A$
take the constant function.
In both cases
$f_x$
is a Borel measurable map with at most countable range.
For each
$x\in X$
define a function
$g_x$
by
\[
 g_x\colon P\to A,\qquad g_x(t,\omega)=H_{f_x(t)}(\omega).
\]
For each
$c\in f_x(I)$
the set
$f_x^{-1}(\set{c})$
is Borel,
and
on
$f_x^{-1}(\set{c})\times\set{0,1}^Z$
we have
$g_x(t,\omega)=H_c(\omega)$.
Since this partition is at most countable,
$g_x$
is measurable.
If
$x\notin A$,
then
$g_x$
takes values only among the finitely many anchors and
$a_0,a_1$.
If
$x\in A$,
then
$g_x$
is constant.
Thus
$g_x$
is strongly measurable and has finite moment for all
$d,p$.
Changing
$f_x$
on a null set
$N$
changes
$g_x$
only on the
$\lambda$-null
set
$N\times\set{0,1}^Z$.
Thus we define
$G\colon X\to M_\lambda(P,A)$
by
$G(x)=[g_x]$.

We show that this map is an embedding for every input.
Fix
$d,p$
and put
$s=d(a_0,a_1)>0$.
Define a metric
$b_{p,d}\colon B\times B\to[0,\infty)$
for
$u,v\in B$
by
\[
 b_{p,d}(u,v)=\left(\int_{\set{0,1}^Z}d(H_u(\omega),H_v(\omega))^p\,d\beta(\omega)\right)^{1/p}.
\]
For
$a,b\in A$
and
$z,w\in Z$,
independence implies
\[
 b_{p,d}(a,b)=d(a,b),\qquad
 b_{p,d}(a,z)=\left(\frac{d(a,a_0)^p+d(a,a_1)^p}{2}\right)^{1/p},
\]
\[
 b_{p,d}(z,w)=2^{-1/p}s\quad(z\ne w),\qquad b_{p,d}(z,z)=0.
\]
The triangle inequality follows from that for the integral metric.
Moreover,
by the triangle inequality and the power mean inequality,
for
$r=d(a,a_0)$
we obtain
\[
 s/2\le b_{p,d}(a,z),\qquad
 r\le b_{p,d}(a,z)+s,\qquad
 b_{p,d}(a,z)\le r+s.
\]
In particular the distance between any two distinct points is positive.
These estimates imply
$r\le3b_{p,d}(a,z)$
and
$1\le(2/s)b_{p,d}(a,z)$.
Thus,
putting
\[
 c=\min\set{1,2^{-1/p}s,(3+2/s)^{-1}},\qquad
 C=\max\set{1,2^{-1/p}s,s},
\]
we obtain on each of
$A\times A$,
$Z\times Z$,
and
$A\times Z$
the inequalities
\begin{equation}\label{eq:binary-metric-comparison}
 c\,\AuxMetric{d}\le b_{p,d}\le C\,\AuxMetric{d}.
\end{equation}
Fix
$x,y\in X$
and put
$D=(f_x(I)\cup f_y(I))\cap Z$.
The set
$D$
is at most countable.
Consider the projection
\[
 \pi_D\colon\set{0,1}^Z\to\set{0,1}^D,\qquad \omega\mapsto\omega\restr_D.
\]
By the definition of the product measure on finitely many coordinates,
on Borel sets we have
\[
 (\id_I\times\pi_D)\Pushforward\lambda=m\otimes(\pi_D)\Pushforward\beta.
\]
Indeed,
for every Borel subset
$E$
of
$I$,
finite set
$D_0\subset D$,
and
$\xi\in\set{0,1}^{D_0}$,
both measures assign to the set
\[
 E\times\set{\omega\in\set{0,1}^D\mid\omega\restr_{D_0}=\xi}
\]
the same mass
$m(E)2^{-\Card(D_0)}$.
These sets,
together with the empty set,
form a family closed under finite intersections.
Since
$D$
is at most countable,
they generate the Borel sets of
$I\times\set{0,1}^D$.
The uniqueness of probability measures on this generating family proves the equality.
The functions
$g_x,g_y$
both factor through this projection.
The countable partitions above show that the induced maps on the target of the projection are Borel measurable.
Applying Fubini's theorem on this product space and writing the inner integral as an integral with respect to
$\beta$,
we obtain
\begin{equation}\label{eq:binary-integral-transfer}
 \begin{aligned}
 &\LModel_{p;P}[d](G(x),G(y))^p\\
 &\quad=\int_I\int_{\set{0,1}^Z}
 d(H_{f_x(t)}(\omega),H_{f_y(t)}(\omega))^p\,d\beta(\omega)\,dm(t)\\
 &\quad=\int_I b_{p,d}(f_x(t),f_y(t))^p\,dm(t)
 =\LModel_{p;I}[b_{p,d}](F(x),F(y))^p.
 \end{aligned}
\end{equation}
By \eqref{eq:binary-metric-comparison} and \eqref{eq:binary-integral-transfer},
the continuity of
$F$
and of its inverse on its image implies that
$G$
is also an embedding.
The construction of
$G$
is independent of
$d,p$.

Let
$d,e\in\yometsp{A}$.
If
$\yometdis{A}(d,e)<\infty$,
then by the Minkowski inequality,
\[
 \begin{aligned}
 \abs{E_p(d)(x,y)-E_p(e)(x,y)}
 &\le\left(\int_P\abs{(d-e)(g_x(u),g_y(u))}^p\,d\lambda(u)\right)^{1/p}\\
 &\le\yometdis{A}(d,e).
 \end{aligned}
\]
Since
$E_p(d)\restr_{A\times A}=d$,
the supremum of the left-hand side over
$x,y$
is at least
$\yometdis{A}(d,e)$.
This lower bound also holds when the right-hand side is infinite.
Thus
$E_p$
is isometric.
If
$d\le e$,
then the integrands satisfy
$d(g_x(u),g_y(u))^p\le e(g_x(u),g_y(u))^p$
for
$u\in P$.
This proves monotonicity.
Moreover,
for
$\alpha>0$
we have
\[
 E_p(\alpha d)(x,y)^p
 =\int_P\alpha^p d(g_x(u),g_y(u))^p\,d\lambda(u)
 =\alpha^p E_p(d)(x,y)^p,
\]
which proves positive homogeneity.
Since the functions take values in
$A$,
the diameter of the output is at most the diameter of the input.
The presence of the constant functions implies equality.
For
$p=1$
we have
\[
 \begin{aligned}
 E_1(d+e)(x,y)
 &=\int_P(d+e)(g_x(u),g_y(u))\,d\lambda(u)\\
 &=E_1(d)(x,y)+E_1(e)(x,y),
 \end{aligned}
\]
proving additivity.
Here we used the independence of
$G$
from the input metric.

Equip
$Y=G(X)$
with the topology transported by
$G$
from
$X$.
Then the embedding
$i\colon A\to Y$
defined by
$i(a)=c_a$
and
the metric
$\Delta_{p,d}\colon Y\times Y\to[0,\infty)$
defined by
$\Delta_{p,d}=\LModel_p[d]\restr_{Y\times Y}$
satisfy conditions \ref{item:osmotic-restriction}--\ref{item:osmotic-isometry} of \NamedRef{Section}{sec:common-noncomplete}.
Indeed,
the distance on constant functions is
$d$,
and each
$\Delta_{p,d}$
induces the topology transported by
$G$
from
$X$.
Moreover,
the isometry of
$E_p$
proved above and the surjectivity of
$G\colon X\to Y$
imply
$\yometdis{Y}(\Delta_{p,d},\Delta_{p,e})=\yometdis{A}(d,e)$.

Finally,
we prove the assertions on closed images and completeness.
If
$X$
is completely metrizable,
choose the auxiliary metric
$\rho$
to be complete.
Let
$G(x_j)\to g\in\LModel^p_{\lambda,d}(P,A)$.
By \eqref{eq:binary-metric-comparison} and \eqref{eq:binary-integral-transfer} the sequence
$F(x_j)$
is Cauchy with respect to
$\LModel_{p}[\AuxMetric{d}]$.
Applying \NamedRef{Lemma}{lem:law-contraction} to
$\MetricSpace{B}{\AuxMetric{d}}$
and the standard interval,
we see that the sequence
$J(x_j)=(f_{x_j})\Pushforward m$
in \eqref{eq:common-mixture} is also Cauchy with respect to the Wasserstein metric.
Using the discrete projection in \eqref{eq:common-recovery},
we obtain
\[
 \abs{t_{x_j}-t_{x_l}}\le\norm{u_{x_j}-u_{x_l}}_1
 \le 2\WModel_p[\AuxMetric{d}](J(x_j),J(x_l))^p\longrightarrow0.
\]
Hence
$t_{x_j}$
has a limit
$t$.
If
$t>0$,
then
$t_{x_j}\ge t/2$
for all sufficiently large
$j$.
By \eqref{eq:common-recovery},
for all sufficiently large
$j,l$
we have
\[
 \norm{\nu_{x_j}-\nu_{x_l}}_1
 \le \frac{2}{t}\bigl(\norm{u_{x_j}-u_{x_l}}_1+\abs{t_{x_j}-t_{x_l}}\bigr)\to0.
\]
Since
$\rho$
is complete,
the image of the discrete code is closed in
$\ell^1(Z)$
by \NamedRef{Lemma}{lem:mesh-code}.
Hence the limit is
$\nu_x$
for some
$x\in X$.
The continuity of the inverse of the code implies
$x_j\to x$,
so
$g=G(x)$
by continuity of
$G$.
If
$t=0$,
then on
$P$
we consider the map
$\Law$
of \NamedRef{Lemma}{lem:law-contraction} and use the equality
\begin{equation}\label{eq:binary-law}
 \Law(G(x))=(1-t_x)\mu_x
             +\frac{t_x}2(\DiracProbability_{a_0}+\DiracProbability_{a_1})\qquad(x\in X).
\end{equation}
To verify this equality,
apply the formulas for each value of
$f_x$,
namely
$(H_a)\Pushforward\beta=\DiracProbability_a$
and
$(H_z)\Pushforward\beta=\tau$,
and sum the weights according to \eqref{eq:common-mixture}.
Since
$P$
is a compact Hausdorff space and
$\lambda$
is the completion of a Radon probability measure,
\NamedRef{Lemma}{lem:law-contraction} implies
\[
 \WModel_p[d](\Law(G(x_j)),\Law(g))
 \le\LModel_p[d](G(x_j),g)\longrightarrow0.
\]
Hence
$\Law(G(x_j))$
converges weakly to
$\Law(g)$.
By \eqref{eq:binary-law},
for every bounded continuous function
$h\colon A\to\R$
we have
\[
 \abs*{\int_A h\,d\Law(G(x_j))-\int_Ah\,d\mu_{x_j}}
 \le 2t_{x_j}\norm{h}_\infty\longrightarrow0.
\]
Thus
$\mu_{x_j}$
also converges weakly to
$\Law(g)$.
Moreover,
$t_{x_j}\to0$
implies
$\delta(x_j)\to0$.
Applying the argument in the proof of \NamedRef{Proposition}{prop:common-marker-closed} for the case in which the diameters of the supports of the anchor measures tend to
$0$,
we obtain
a point
$a\in A$
such that
$\Law(g)=\DiracProbability_a$
and
$x_j\to a$.
By continuity,
$g=G(a)$.
Thus the image is closed for every
$d,p$.
Next assume that
$d$
is complete.
For the metric
$E_p(d)$
take a Cauchy sequence
$\set{x_j}_{j\in\Nzero}$.
By \eqref{eq:binary-metric-comparison} and \eqref{eq:binary-integral-transfer} the sequence
$F(x_j)$
is also Cauchy.
By \NamedRef{Proposition}{prop:common-marker-closed} the sequence
$x_j$
converges in
$X$.
By the continuity of
$G$
the sequence also converges with respect to
$E_p(d)$,
so that the output metric is complete.
The converse follows by restriction to the closed subspace
$A$.
\end{proof}

We compare the number of binary coordinates in this construction with the density of the measure algebra.
\begin{proposition}\leavevmode\label{prop:binary-density}
Let
$\kappa$
be an infinite cardinal and let
$Z$
be a set of cardinality
$\kappa$.
Equip
$P=I\times\set{0,1}^Z$
with the same completed product probability measure
$\lambda$
as in \NamedRef{Theorem}{thm:large-probability-lp}.
Then the density of the measure algebra is
$\kappa$.
\end{proposition}
\begin{proof}
Intersect
$I$
with open intervals having rational endpoints and take products of these intersections with cylinder sets specifying finitely many binary coordinates.
The resulting base
$\mathcal B$
has cardinality at most
$\kappa$.
For every measurable set
$E\subset P$
and
$\eps>0$,
by the Radon property and the definition of completion we can choose a compact set
$K$
and an open set
$U$
such that
\[
 K\subset E\subset U,\qquad \lambda(U\setminus K)<\eps.
\]
Cover
$K$
by finitely many members of
$\mathcal B$
contained in
$U$
and denote their union by
$V$.
Then
$\lambda(E\mathbin{\triangle}V)<\eps$.
Since the family of such finite unions has cardinality at most
$\kappa$,
we obtain the upper bound.
Conversely,
for each
$z\in Z$
put
$B_z=\set{(t,\omega)\in P\mid\omega_z=1}$.
For distinct
$z,w$,
independence implies
\[
 \lambda(B_z\mathbin{\triangle}B_w)=\tfrac14+\tfrac14=\tfrac12.
\]
Thus the density of the measure algebra is at least
$\Card(Z)=\kappa$.
\end{proof}

The lower bound in \NamedRef{Corollary}{cor:hilbert-source-density} is attained for the following closed discrete subspace.
\begin{corollary}\leavevmode\label{cor:binary-density-sharp}
Let
$\kappa$
be an uncountable cardinal,
put
$X=\HilbertSpace{\kappa}$,
and let
$A$
be the set of all standard unit vectors.
Consider probability spaces
$\MeasuredSpace{P}{\mathcal F}{\lambda}$
admitting a common embedding
$G\colon X\to\LModel^p_{\lambda,d}(P,A)$
for all
$d\in\yometsp{A}$
and
$1\le p<\infty$
such that
$G(a)=c_a$
for
$a\in A$.
Then the minimum value of
$\dens\mathfrak A_\lambda$
is
$\kappa$.
\end{corollary}
\begin{proof}
Since
$A$
is an infinite closed discrete subset,
\NamedRef{Corollary}{cor:hilbert-source-density} implies that the density of the measure algebra is at least
$\kappa$.
By \NamedRef{Proposition}{prop:binary-density} the probability space used for the common embedding in \NamedRef{Theorem}{thm:large-probability-lp} attains this lower bound.
\end{proof}

For a separable space the construction uses only countably many binary coordinates.
We can therefore transfer the whole family of functions to the standard interval by one measure space isomorphism.
\begin{theorem}\leavevmode\label{thm:common-binary-lp}
Let
$X$
be a separable metrizable space and let
$A$
be a closed subspace of it.
If
$A$
has at least two points,
then there exists a single map
$G\colon X\to M(I,A)$
such that
$G(a)=c_a$
for every
$a\in A$
and such that for each
$d\in\yometsp{A}$
and
$1\le p<\infty$
the map
\[
 G\colon X\to\LModel^p_d(I,A)
\]
is an embedding.
For every
$x\in X$
the class
$G(x)$
has a representative with finite range.
Define the pullback operator
$E_p\colon\yometsp{A}\to\yometsp{X}$
for
$d\in\yometsp{A}$
and
$x,y\in X$
by
\[
 E_p(d)(x,y)=\LModel_{p}[d](G(x),G(y)).
\]
This operator is isometric,
monotone,
and positively homogeneous on all of
$\yometsp{A}$
and preserves diameter.
Moreover,
$E_1$
is additive.
If
$X$
is completely metrizable,
then we can choose
$G$
so that for all
$d,p$
the image
$G(X)$
is closed and
$E_p(d)$
is complete if and only if
$d$
is complete.
\end{theorem}
\begin{proof}[Proof of \NamedRef{Theorem}{thm:common-binary-lp}]
Fix a base point
$a_0\in A$.
Apply \NamedRef{Theorem}{thm:large-probability-lp} with
$\kappa=\aleph_0$
and write
$\widetilde G$
for the resulting family of functions.
Let
$Z$
be a countably infinite set and let
$\beta$
be the fair Bernoulli product measure on
$\set{0,1}^Z$.
Since
$\Omega=I\times\set{0,1}^Z$
is compact and metrizable,
it is Polish.
Denote the Borel product measure on
$\Omega$
by
$\lambda_0$
and take a Borel set
$E\subset\Omega$
such that
$\lambda_0(E)>0$.
For
$s\in I$
put
$E_s=E\cap([0,s]\times\set{0,1}^Z)$.
Since the first marginal is
$m$,
for
$0\le s\le t\le1$
we have
\[
 0\le\lambda_0(E_t)-\lambda_0(E_s)\le t-s.
\]
Hence
$s\mapsto\lambda_0(E_s)$
is continuous with endpoint values
$0,\lambda_0(E)$.
By the intermediate value theorem,
$\lambda_0$
is atomless.
Denote its completion by
$\lambda$.
In \NamedRef{Theorem}{thm:standard-atomless} and \NamedRef{Lemma}{lem:domain-transfer} take
$Q=\Omega$
with its Borel probability measure
$\lambda_0$.
Fix the resulting isomorphism
$\theta\colon\Omega_0\to I_0$
and denote its inverse by
$\Psi=\theta^{-1}\colon I_0\to\Omega_0$.
The sets
$I_0\subset I$
and
$\Omega_0\subset\Omega$
are Borel sets of full measure,
and
$\Psi\Pushforward(m\restr_{I_0})=\lambda_0\restr_{\Omega_0}$
on Borel sets.
The isomorphism also preserves the completed measures.
With
$U$
denoting the isomorphism in \NamedRef{Lemma}{lem:domain-transfer},
put
$G=U^{-1}\circ\widetilde G$.
For each
$x\in X$
choose a representative
$\widetilde g_x\colon\Omega\to A$
of
$\widetilde G(x)$
with finite range.
Then a representative of
$G(x)$
is the function
$g_x\colon I\to A$
defined by
\[
 g_x(t)=
 \begin{cases}
 \widetilde g_x(\Psi(t)),&t\in I_0,\\
 a_0,&t\notin I_0.
 \end{cases}
\]
Since
$I\setminus I_0$
is a null set,
the values there do not affect the equivalence class.
Each
$U_{p,d}^{-1}$
is an isometric isomorphism fixing the constant functions.
Thus
$G=U_{p,d}^{-1}\circ\widetilde G$
is an embedding into
$\LModel^p_d(I,A)$
with
$G(a)=c_a$
for
$a\in A$.
Since we fixed
$\Psi$
independently of
$d,p$,
the embedding is common to all inputs.

Each
$U_{p,d}$
is an isometric isomorphism,
so its inverse maps closed sets to closed sets.
The pullback metrics are unchanged by the transfer.
Thus we obtain the closed image assertion,
the properties of the operators,
and the equivalence of completeness in \NamedRef{Theorem}{thm:large-probability-lp}.
\end{proof}

\begin{proof}[Proof of \NamedRef{Main Theorem}{thm:main-functions}]\phantomsection\label{proof:main-functions}
For general
$X$
apply \NamedRef{Theorem}{thm:large-probability-lp}.
The space
$P=I\times\set{0,1}^{\kappa}$
used there is compact Hausdorff.
If
$\kappa$
is uncountable,
then at each point any countable family of basic neighborhoods specifies at most countably many binary coordinates in total.
A neighborhood fixing one of the unspecified coordinates contains none of those basic neighborhoods.
Thus this
$P$
is neither first countable nor Polish.
If
$X$
is separable,
then by \NamedRef{Theorem}{thm:common-binary-lp} we may take
$(P,\lambda)=(I,m)$.
In either case choose for each
$x\in X$
a representative
$g_x\colon P\to A$
of
$G(x)$
with finite range.
For
$d\in\yometsp{A}$,
$1\le p<\infty$,
and
$x,y\in X$,
the definition of the integral metric yields
\[
 \LModel_p[d](G(x),G(y))^p=\int_P d(g_x(u),g_y(u))^p\,d\lambda(u).
\]
Hence both pullback operators coincide in their respective settings with the operator
$E_p$
of \NamedRef{Main Theorem}{thm:main-functions}.
In particular,
for
$s,t>0$
additivity and positive homogeneity imply
$E_1(sd+te)=sE_1(d)+tE_1(e)$.
\end{proof}

\subsection{Proof of Main Theorem~\ref*{thm:main-kernels} (extension of continuous kernels and preservation of negative type)}\label{subsec:proof-main-kernels}

The common family of functions extends both metrics and continuous real-valued functions of two variables.
For a topological space
$Y$
let
$C(Y)$
denote the set of continuous real-valued functions on it.
The \emph{topology of pointwise convergence} is the topology induced by the evaluations at individual points.
The \emph{compact-open topology} is the topology of uniform convergence on compact sets.
For
$g,h\in C(Y)$
put
$\norm{g-h}_{\infty,Y}=\sup_{y\in Y}\abs{g(y)-h(y)}$,
allowing the value
$\infty$.

By a \emph{kernel} we mean a function
$k\colon A\times A\to\R$
of two variables.
A linear map
$T$
acting on kernels is \emph{positive} if
$g\ge0$
implies
$Tg\ge0$.
A symmetric kernel
$k$
is \emph{positive semidefinite} if for every
$n\in\Nzero$,
$a_0,\ldots,a_n\in A$,
and
$c_0,\ldots,c_n\in\R$
we have
$\sum_{i,j=0}^n c_ic_jk(a_i,a_j)\ge0$.
A symmetric kernel
$k$
is \emph{conditionally negative definite} if for all such finite sequences satisfying
$\sum_{i=0}^n c_i=0$
we have
$\sum_{i,j=0}^n c_ic_jk(a_i,a_j)\le0$.
Let
$d$
be a metric on
$A$
and let
$p>0$.
If the pointwise power of the metric
$d$
with exponent
$p$,
denoted by
$d^p$,
is conditionally negative definite,
then we say that
$\MetricSpace{A}{d}$
has \emph{$p$-negative
type}.
Schoenberg (\cite[Section~3, pp.~525--527]{Schoenberg1938}) described the relation between conditional negative definiteness of the square of a metric and isometric embeddability into a Hilbert space.
In particular,
a separable metric space
$\MetricSpace{A}{d}$
admits an isometric embedding into a Hilbert space if and only if for every
$t>0$
the kernel
$k_t\colon A\times A\to\R$
defined by
$k_t(a,b)=\exp(-t d(a,b)^2)$
is positive semidefinite (\cite[Theorem~1, p.~527]{Schoenberg1938}).
We study the properties preserved by integrating kernels along the same family of functions.

\begin{theorem}\leavevmode\label{thm:common-kernel-extensor}
Let
$X$
be a metrizable space,
let
$A$
be a nonempty closed subspace of it,
and let
$\MeasuredSpace{P}{\mathcal F}{\lambda}$
be a probability space.
Let
$1\le p_0<\infty$
and fix a map
$F\colon X\to M_\lambda(P,A)$
satisfying
$F(a)=c_a$
for
$a\in A$.
For each
$x\in X$
let
$f_x\colon P\to A$
be a representative of
$F(x)$.
Assume that for every
$d\in\yometsp{A}$
the map
$F$
satisfies the moment condition of order
$p_0$
and is continuous with respect to
$\LModel_{p_0}[d]$.
Then for
$g\in C(A\times A)$
and
$x,y\in X$
the formula
\[
 (Tg)(x,y)=\int_Pg(f_x(u),f_y(u))\,d\lambda(u)
\]
defines a positive linear operator
$T\colon C(A\times A)\to C(X\times X)$
independent of the representatives.
This operator
preserves the constant function
$1$,
and satisfies
$(Tg)\restr_{A\times A}=g$.
Moreover,
$T$
is continuous in the compact-open topology,
and for all
$g,h\in C(A\times A)$
we have
\[
 \norm{Tg-Th}_{\infty,X\times X}=\norm{g-h}_{\infty,A\times A}.
\]
\end{theorem}
\begin{proof}
Fix
$g\in C(A\times A)$
and put
$K_x=\essran F(x)$
for each
$x\in X$.
By \NamedRef{Theorem}{thm:common-compact-criterion} and \NamedRef{Corollary}{cor:compact-host-source} each
$K_x$
is compact,
and
for every compact set
$C\subset X$
the set
$K_C=\cl_A\left(\bigcup_{x\in C}K_x\right)$
is compact as well.
By \NamedRef{Lemma}{lem:essential-range},
for every
$x\in X$
we may take a representative
$f_x$
of
$F(x)$
with values in
$K_x$.
Fix
$x,y\in X$.
Since
$K_x,K_y$
are compact and metrizable,
$K_x\times K_y$
has a countable base of open rectangles.
The preimage of each such rectangle
$U\times V$
is
$f_x^{-1}(U)\cap f_y^{-1}(V)$,
so the pair
$(f_x,f_y)$
is measurable.
Put
$\gamma_{x,y}=(f_x,f_y)\Pushforward\lambda$,
considered as a probability measure on
$K_x\times K_y$.
The change of variables formula yields
\[
 (Tg)(x,y)=\int_{K_x\times K_y}g(a,b)\,d\gamma_{x,y}(a,b).
\]
Since
$g$
is bounded on this compact set,
the integral is finite.
Changing the representatives affects the integrand only on a null set,
so the value depends only on the equivalence classes.

Let
$x_n\to x$
and
$y_n\to y$.
Since
$C=\set{x,y}\cup\set{x_n,y_n\mid n\in\Nzero}$
is compact,
$g$
is bounded and uniformly continuous on
$K_C\times K_C$.
Fix a bounded
$\rho\in\yometsp{A}$
and equip
$K_C\times K_C$
with the maximum metric induced by
$\rho$.
For
$u\in P$
put
$v_n(u)=(f_{x_n}(u),f_{y_n}(u))$
and
$v(u)=(f_x(u),f_y(u))$.
By assumption and Markov's inequality,
each coordinate converges in measure.
For
$\eta>0$
the set on which the maximum distance between
$v_n$
and
$v$
exceeds
$\eta$
is the union of the two sets on which the respective coordinate distances exceed
$\eta$.
Hence
$v_n$
converges in measure to
$v$.
By the uniform continuity of
$g$,
the sequence
$g\circ v_n$
converges in measure to
$g\circ v$.
Put
$M=\max_{K_C\times K_C}\abs{g}$.
For every
$\eps>0$
we have
\[
 \abs{(Tg)(x_n,y_n)-(Tg)(x,y)}
 \le\eps+2M\lambda\set{u\in P\mid\abs{g(v_n(u))-g(v(u))}>\eps}.
\]
As
$n\to\infty$,
the second term on the right tends to
$0$.
Since
$\eps>0$
is arbitrary,
$Tg$
is continuous.
Positivity,
linearity,
and the identity
$T1=1$
follow from the corresponding properties of the integral.
For
$a,b\in A$
we have
$F(a)=c_a$
and
$F(b)=c_b$,
so
$(Tg)(a,b)=g(a,b)$.

Take
$g,h\in C(A\times A)$
and a nonempty compact set
$H\subset X\times X$.
For the coordinate projections
$\pi_0,\pi_1\colon X\times X\to X$,
put
$C=\pi_0(H)\cup\pi_1(H)$.
Since
$C$
is compact,
so is
$K_C$.
For
$(x,y)\in H$
the measure
$\gamma_{x,y}$
is concentrated on
$K_C\times K_C$.
Hence
\begin{equation}\label{eq:kernel-compact-control}
 \sup_{(x,y)\in H}\abs{(Tg)(x,y)-(Th)(x,y)}
 \le\sup_{(a,b)\in K_C\times K_C}\abs{g(a,b)-h(a,b)}.
\end{equation}
By \eqref{eq:kernel-compact-control},
$T$
is continuous in the compact-open topology.
Applying the estimate to singletons and taking the supremum over all
$(x,y)\in X\times X$,
we obtain
$\norm{Tg-Th}_{\infty,X\times X}\le\norm{g-h}_{\infty,A\times A}$,
and restriction to
$A\times A$
yields the reverse inequality.
This restriction also implies equality when the right-hand side is infinite.
\end{proof}

For a finite family of points of
$X$
we can integrate the quadratic form of a kernel using the same parameter at every point.
\begin{corollary}\leavevmode\label{cor:kernel-psd}
Under the assumptions of \NamedRef{Theorem}{thm:common-kernel-extensor},
let
$k\in C(A\times A)$.
If
$k$
is positive semidefinite,
then
$Tk$
is positive semidefinite.
\end{corollary}
\begin{proof}
Since
$k$
is symmetric,
so is
$Tk$.
Take
$n\in\Nzero$,
$x_0,\ldots,x_n\in X$,
and
$c_0,\ldots,c_n\in\R$.
By positive semidefiniteness of
$k$
we have
\[
 \sum_{i,j=0}^n c_ic_j(Tk)(x_i,x_j)
 =\int_P\sum_{i,j=0}^n c_ic_jk(f_{x_i}(u),f_{x_j}(u))\,d\lambda(u)\ge0.
\]
Hence
$Tk$
is positive semidefinite.
\end{proof}

The same argument applies when the coefficients sum to zero.
\begin{corollary}\leavevmode\label{cor:kernel-definiteness}
Under the assumptions of \NamedRef{Theorem}{thm:common-kernel-extensor},
let
$k\in C(A\times A)$.
If
$k$
is conditionally negative definite,
then
$Tk$
is conditionally negative definite.
\end{corollary}
\begin{proof}
The kernel
$Tk$
is symmetric.
Take
$n\in\Nzero$,
$x_0,\ldots,x_n\in X$,
and
$c_0,\ldots,c_n\in\R$
satisfying
$\sum_{i=0}^n c_i=0$.
For each
$u\in P$
we have
\[
 \sum_{i,j=0}^n c_ic_jk(f_{x_i}(u),f_{x_j}(u))\le0.
\]
Integrating both sides with respect to
$\lambda$,
we obtain
$\sum_{i,j=0}^n c_ic_j(Tk)(x_i,x_j)\le0$.
\end{proof}

Continuity for pointwise convergence depends on how many values occur in each essential range.
\begin{proposition}\leavevmode\label{prop:kernel-pointwise}
Under the assumptions of \NamedRef{Theorem}{thm:common-kernel-extensor},
the operator
$T$
is continuous in the topology of pointwise convergence if and only if for each
$x\in X$
the set
$\essran F(x)$
is finite.
\end{proposition}
\begin{proof}
Put
$K_x=\essran F(x)$.
If each
$K_x$
is finite,
then for each fixed
$(x,y)$
the value
$(Tg)(x,y)$
is a linear combination of finitely many evaluations on
$K_x\times K_y$.
Thus
$T$
is continuous in the topology of pointwise convergence.
Conversely,
assume that for some
$x$
the set
$K_x$
is infinite.
On
$A$
fix a compatible metric
$\rho$.
By \NamedRef{Lemma}{lem:universal-compact-range} the set
$K_x$
is compact.
Thus in this set we may take a sequence of distinct points
$\set{a_n}_{n\in\Nzero}$
converging to a point
$a_*$
distinct from every term.
Put
$D=\set{a_*}\cup\set{a_n\mid n\in\Nzero}$.
Since each
$a_n$
is an isolated point of
$D$,
we can put
\[
 r_n=\rho(a_n,D\setminus\set{a_n})/3>0,\qquad
 h_n(a)=\max\set{0,1-\rho(a,a_n)/r_n}\quad(a\in A).
\]
Each
$h_n\colon A\to[0,1]$
is continuous and satisfies
$h_n(a_n)=1$.
Their supports are pairwise disjoint and omit
$a_*$.
Since
$a_n\in\essran F(x)$,
we have
$b_n=\int_Ph_n(f_x(u))^2\,d\lambda(u)>0$.
Define kernels
$g_n\colon A\times A\to\R$
by
$g_n(a,b)=b_n^{-1}h_n(a)h_n(b)$.
Since the supports are pairwise disjoint,
$g_n\to0$
pointwise,
whereas
$(Tg_n)(x,x)=1$.
Thus
$T$
is discontinuous in the topology of pointwise convergence.
\end{proof}

We use the following criterion for isometric embeddability into a Hilbert space.
\begin{theorem}[{Schoenberg's criterion, see Bekka--de la Harpe--Valette \cite[authors' version, Example~C.2.2\textup{(i)} and Theorem~C.2.3]{BekkaHarpeValette2008}}]\leavevmode\label{thm:hilbert-kernel}
Let
$\MetricSpace{Y}{\rho}$
be a metric space.
Then
$\MetricSpace{Y}{\rho}$
admits an isometric embedding into a real Hilbert space if and only if the kernel
$\rho^2$
is conditionally negative definite.
\end{theorem}

We now apply the extension operator for kernels to the powers of compatible metrics.
\begin{corollary}\leavevmode\label{cor:kernel-power}
Take the common family
$G$
of \NamedRef{Theorem}{thm:large-probability-lp} or,
when
$X$
is separable,
of \NamedRef{Theorem}{thm:common-binary-lp}.
Write
$(P,\lambda)$
for the corresponding probability space.
Then the operator
$T$
of \NamedRef{Theorem}{thm:common-kernel-extensor} is continuous in both the topology of pointwise convergence and the compact-open topology,
and
for all
$d\in\yometsp{A}$
and
$1\le p<\infty$
we have
\[
 E_p(d)^p=T(d^p).
\]
In particular,
$E_1(d)=T(d)$
and
$E_2(d)=\sqrt{T(d^2)}$.
\end{corollary}
\begin{proof}
Taking
$F=G$
in \NamedRef{Theorem}{thm:common-kernel-extensor},
we see that
$T$
is continuous in the compact-open topology.
Since each
$G(x)$
has finite essential range,
\NamedRef{Proposition}{prop:kernel-pointwise} implies continuity in the topology of pointwise convergence as well.
For
$x,y\in X$
take representatives
$g_x,g_y$
of
$G(x),G(y)$.
For each
$d\in\yometsp{A}$
and
$1\le p<\infty$
the definition of the pullback metric yields
\[
 E_p(d)(x,y)^p=\int_P d(g_x(u),g_y(u))^p\,d\lambda(u)=(T(d^p))(x,y).\qedhere
\]
\end{proof}

At exponent one we can allow zero distance between distinct points.
\begin{corollary}\leavevmode\label{cor:kernel-pseudometrics}
For a topological space
$Y$
let
$\yocpm{Y}$
denote the set of all continuous pseudometrics on it.
Then the operator
$T$
of \NamedRef{Corollary}{cor:kernel-power} defines an isometric extension operator from
$\yocpm{A}$
to
$\yocpm{X}$.
\end{corollary}
\begin{proof}
For a continuous pseudometric
$h$
the kernel
$Th$
is symmetric and vanishes on the diagonal.
For
$x,y,z\in X$
choose representatives
$g_x,g_y,g_z$
of
$G(x),G(y),G(z)$,
respectively.
For each
$u\in P$
we have
\[
 h(g_x(u),g_z(u))\le h(g_x(u),g_y(u))+h(g_y(u),g_z(u)).
\]
Integrating,
we obtain
$(Th)(x,z)\le(Th)(x,y)+(Th)(y,z)$.
The continuity of
$Th$
and the isometry of
$T$
follow from \NamedRef{Theorem}{thm:common-kernel-extensor}.
\end{proof}

Since $E_1$ is nonexpansive, the restriction of $T$ to continuous pseudometrics is the unique isometric extension of $E_1$ to that space (Ishiki, \cite[Proposition~2.17]{IshikiAnchored}).
\begin{corollary}\leavevmode\label{cor:kernel-closed}
For the operator
$E_1$
of \NamedRef{Corollary}{cor:kernel-power},
the image
$E_1(\yometsp{A})$
is closed in
$\yometsp{X}$
in the topology of the supremum distance.
\end{corollary}
\begin{proof}
Define the restriction map
$r\colon\yometsp{X}\to\yometsp{A}$
by
$r(D)=D\restr_{A\times A}$.
For the supremum distance this map is
$1$-Lipschitz.
Since
$r\circ E_1=\id_{\yometsp{A}}$,
we have
\[
 E_1(\yometsp{A})=\set{D\in\yometsp{X}\mid E_1(r(D))=D}.
\]
The right-hand side is closed since it is the fixed point set of the continuous self-map
$E_1\circ r$.
\end{proof}

We next apply the identity for powers of metrics to conditional negative definiteness.
\begin{corollary}\leavevmode\label{cor:kernel-negative}
Take
$T$
and
$E_p$
as in \NamedRef{Corollary}{cor:kernel-power}.
Let
$d\in\yometsp{A}$
and
$1\le p<\infty$.
Then
$\MetricSpace{X}{E_p(d)}$
has
$p$-negative
type if and only if
$\MetricSpace{A}{d}$
has
$p$-negative
type.
\end{corollary}
\begin{proof}
By \NamedRef{Corollary}{cor:kernel-power} we have
$E_p(d)^p=T(d^p)$.
The function
$d^p$
is a continuous kernel on
$A\times A$.
If this kernel is conditionally negative definite,
then by \NamedRef{Corollary}{cor:kernel-definiteness} the kernel
$T(d^p)$
is conditionally negative definite as well.
Conversely,
if
$T(d^p)$
is conditionally negative definite,
then its restriction to
$A\times A$,
namely
$d^p$,
is also conditionally negative definite.
\end{proof}

For the square of a metric we can apply \NamedRef{Theorem}{thm:hilbert-kernel}.
\begin{corollary}\leavevmode\label{cor:kernel-hilbert}
Take
$E_2$
as in \NamedRef{Corollary}{cor:kernel-power} and let
$d\in\yometsp{A}$.
If
$\MetricSpace{A}{d}$
admits an isometric embedding into a real Hilbert space,
then so does
$\MetricSpace{X}{E_2(d)}$.
\end{corollary}
\begin{proof}
Assume that
$\MetricSpace{A}{d}$
admits an isometric embedding into a real Hilbert space.
By \NamedRef{Theorem}{thm:hilbert-kernel} the kernel
$d^2$
is conditionally negative definite.
Thus by \NamedRef{Corollary}{cor:kernel-negative} the kernel
$E_2(d)^2=T(d^2)$
is also conditionally negative definite.
Applying \NamedRef{Theorem}{thm:hilbert-kernel} to
$\MetricSpace{X}{E_2(d)}$,
we obtain the desired isometric embedding.
\end{proof}

\begin{proof}[Proof of \NamedRef{Main Theorem}{thm:main-kernels}]\phantomsection\label{proof:main-kernels}
The map
$G$
of \NamedRef{Main Theorem}{thm:main-functions} satisfies the moment condition and is continuous at exponent
$1$
for every compatible metric.
Thus we can apply \NamedRef{Theorem}{thm:common-kernel-extensor} with
$F=G$.
The resulting operator
$T$
is positive and linear,
preserves constants and the supremum distance,
and is continuous in the compact-open topology.
Since each
$g_x$
has finite range,
\NamedRef{Proposition}{prop:kernel-pointwise} implies that
$T$
is also continuous in the topology of pointwise convergence.
By \NamedRef{Corollarys}{cor:kernel-psd} and \ref{cor:kernel-definiteness} the operator
$T$
preserves positive semidefiniteness and conditional negative definiteness,
respectively.
For
$d\in\yometsp{A}$,
$1\le p<\infty$,
and
$x,y\in X$
we have
\[
 (T(d^p))(x,y)=\int_P d(g_x(u),g_y(u))^p\,d\lambda(u)=E_p(d)(x,y)^p.
\]
Thus conditional negative definiteness of
$d^p$
implies that of
$E_p(d)^p$.
The converse follows by restriction to
$A\times A$.
Taking
$p=2$,
we obtain the last assertion from \NamedRef{Theorem}{thm:hilbert-kernel}.
\end{proof}

For closed subspaces with at least two points,
Banakh (\cite[Theorem~3.1]{BanakhRegular1992}) constructed a positive linear extension operator continuous in the topologies of pointwise and uniform convergence and in the compact-open topology.
Banakh and Bessaga (\cite[Theorems~1--2]{BanakhBessaga2000}) obtained such an operator by a different construction.
Their operator preserves the extended supremum distance between compatible metrics by positivity and preservation of constants (Ishiki, \cite[Corollary~2.20]{IshikiAnchored}).
The operator obtained here by integrating along one family of functions preserves positive semidefiniteness and conditional negative definiteness.
In particular,
$E_2$
preserves Hilbert metrics.

\section{Common embeddings for compact and discrete targets}\label{sec:common-dirac}
We return to the problem of extending the Dirac embedding using only probability measures on
$A$.
We first consider infinite compact spaces and then compare the two extension problems for infinite discrete spaces.
\subsection{Proof of Main Theorem~\ref*{thm:main-dirac} (common Dirac extensions and metric completions)}\label{subsec:proof-main-dirac}

Passing from functions to their distributions may destroy the injectivity of the original family.
For an infinite compact target,
we can use the Hilbert cube structure of the space of probability measures itself to construct a common Dirac extension.
In this case we can also prescribe the metric completion of the image.

We use the following theorem to extend a prescribed homeomorphism onto the Dirac image.
\begin{theorem}[{Anderson, see Niemiec \cite[p.~1]{NiemiecContinuation}}]\leavevmode\label{thm:cube-unknotting}
Let
$Y,Z$
be spaces homeomorphic to the Hilbert cube,
and let
$P_0\subset Y$
and
$P_1\subset Z$
be closed Z-sets.
Then every homeomorphism
$u\colon P_0\to P_1$
extends to a homeomorphism
$H\colon Y\to Z$.
\end{theorem}

In the next theorem we construct the embedding of \NamedRef{Main Theorem}{thm:main-dirac} on a compactification.
\begin{theorem}\leavevmode\label{thm:compact-common-w}
Let
$X$
be a separable metrizable space,
let
$A$
be an infinite compact closed subspace of it,
and let
$C$
be a metrizable compactification of
$X$.
Then there exists an embedding
$J_C\colon C\to\ProbabilityMeasures(A)$
such that
$J_C(a)=\DiracProbability_a$
for
$a\in A$
and such that for all
$d\in\yometsp{A}$
and
$1\le p<\infty$
it is an embedding into
$\WModel_{p,d}(A)$.
\end{theorem}
\begin{proof}[Proof of \NamedRef{Theorem}{thm:compact-common-w}]
On the compact space
$A$
every compatible metric
$d$
is bounded.
Hence each
$\mu\in\ProbabilityMeasures(A)$
has finite moments of all orders.
Fix
$1\le p<\infty$
and put
$D=\diam\MetricSpace{A}{d}>0$.
For
$\mu,\nu\in\ProbabilityMeasures(A)$
and any coupling
$\pi\in\Gamma(\mu,\nu)$,
the integral norm of
$d$
of order one is at most that of order
$p$.
Also,
$d(a,b)^p\le D^{p-1}d(a,b)$
for
$a,b\in A$.
Integrating with respect to
$\pi$
and taking infima over the couplings,
we obtain
\begin{equation}\label{eq:compact-wasserstein-topology}
 \yowasdis{d}(\mu,\nu)\le\WModel_p[d](\mu,\nu),\qquad
 \WModel_p[d](\mu,\nu)^p\le D^{p-1}\yowasdis{d}(\mu,\nu).
\end{equation}
Thus by \NamedRef{Lemma}{lem:bounded-weak} the induced topology coincides with the weak topology for all
$d,p$.

By \NamedRef{Theorem}{thm:radon-compact} we have
$\ProbabilityMeasures(A)\cong\Qcube$.
This is also an application of Keller's theorem to the space of probability measures (\cite[Theorem~2.1, pp.~4--5]{NiemiecContinuation}).
We verify that the Dirac image is a closed Z-set.
Take distinct
$a_0,a_1\in A$
and put
$\eta=(\DiracProbability_{a_0}+\DiracProbability_{a_1})/2$.
For
$0<r<1$
define
\[
 H_r\colon\ProbabilityMeasures(A)\to\ProbabilityMeasures(A),\qquad
 H_r(\mu)=(1-r)\mu+r\eta.
\]
This map is continuous in the weak topology.
Each
$H_r(\mu)$
assigns positive mass to both
$a_0,a_1$
and hence cannot be a Dirac measure.
Define the diagonal map
$\iota\colon A\to A\times A$
by
$\iota(a)=(a,a)$.
Then
$(1-r)\iota\Pushforward\mu+r(\eta\otimes\mu)$
is a coupling of
$H_r(\mu)$
and
$\mu$.
The first term has zero cost,
so
$\yowasdis{d}(H_r(\mu),\mu)\le rD$.
For each continuous map
$f\colon\Qcube\to\ProbabilityMeasures(A)$,
the map
$H_r\circ f$
misses the Dirac image and,
as
$r\to0$,
converges uniformly to
$f$.
The Dirac image is compact and hence closed,
and it satisfies the condition in \NamedRef{Definition}{def:zset}.

For the compact metrizable space
$C$
take an embedding
$e_0\colon C\to\Qcube$
and define
$e\colon C\to\Qcube\times I$
by
$e(x)=(e_0(x),0)$.
For
$0<r<1$
the continuous map
\[
 P_r\colon\Qcube\times I\to\Qcube\times I,\qquad (u,t)\mapsto(u,\max\set{r,t})
\]
has image disjoint from the face
$\Qcube\times\set{0}$.
As
$r\to0$,
the maps
$P_r$
converge uniformly to the identity.
Hence this face and its closed subset
$e(A)$
are Z-sets.
Apply \NamedRef{Theorem}{thm:cube-unknotting} to the homeomorphism
$e(A)\to\DiracProbability_A(A)$
defined by
$e(a)\mapsto\DiracProbability_a$.
Since both ambient spaces are homeomorphic to the Hilbert cube,
we obtain a homeomorphism
$H\colon\Qcube\times I\to\ProbabilityMeasures(A)$
satisfying
$H(e(a))=\DiracProbability_a$.
Define
$J_C\colon C\to\ProbabilityMeasures(A)$
by
$J_C=H\circ e$.
The map
$J_C$
is independent of
$d,p$
and by \eqref{eq:compact-wasserstein-topology} is an embedding for every
$d,p$.
\end{proof}

\begin{proof}[Proof of \NamedRef{Main Theorem}{thm:main-dirac}]\phantomsection\label{proof:main-dirac}
Assume that a common embedding exists.
Fix
$d\in\yometsp{A}$
and take
$p=1$.
By \NamedRef{Lemma}{lem:bounded-weak} the space
$X$
embeds into
$\ProbabilityMeasures(A)$
with the weak topology.
By \NamedRef{Theorem}{thm:radon-compact} the latter space is homeomorphic to the Hilbert cube.
Thus
$X$
is separable.

Conversely,
assume that
$X$
is separable.
Embedding
$X$
into the Hilbert cube and taking the closure of its image yields a metrizable compactification.
Take any metrizable compactification
$C$.
With the map
$J_C$
of \NamedRef{Theorem}{thm:compact-common-w} put
$J=J_C\restr_X$.
Then
$J$
is a Dirac extension common to all
$d,p$.
Since
$C$
is compact and
$X$
is dense in
$C$,
for each
$d,p$
we have
\[
 \cl_{\WModel_{p,d}(A)}(J(X))=J_C(\cl_C(X))=J_C(C).
\]
The right-hand side is compact and hence complete with respect to
$\WModel_p[d]$.
Thus the pullback under
$J_C$
makes
$C$
a metric completion of the space obtained by pulling the metric back under
$J$
to
$X$.
\end{proof}

Next we study the metric extension operator obtained from this embedding.
\begin{corollary}\leavevmode\label{cor:compact-dirac-extensor}
Take
$J_C$
as in \NamedRef{Theorem}{thm:compact-common-w} and put
$J=J_C\restr_X$.
Fix
$1\le p<\infty$.
Then for
$d\in\yometsp{A}$
and
$x,y\in X$
the formula
\[
 E_p(d)(x,y)=\WModel_p[d](J(x),J(y))
\]
defines an isometric,
monotone,
positively homogeneous metric extension operator
$E_p\colon\yometsp{A}\to\yometsp{X}$
preserving diameter.
\end{corollary}
\begin{proof}
Since
$J$
is an embedding whose restriction to
$A$
is the Dirac embedding,
$E_p(d)$
is a compatible metric extending
$d$.
As in the proof of \NamedRef{Corollary}{cor:common-marker-extensor},
we apply the Minkowski inequality to each coupling and take the infimum.
For
$d,e\in\yometsp{A}$
and
$x,y\in X$
we obtain
\[
 \abs{E_p(d)(x,y)-E_p(e)(x,y)}\le\yometdis{A}(d,e).
\]
Restriction to
$A$
yields the reverse inequality for the supremum.
Thus
$E_p$
is isometric.
Monotonicity and positive homogeneity follow since integration and taking infima preserve order and commute with multiplication by positive scalars.
Put
$D=\diam\MetricSpace{A}{d}$.
For
$x,y\in X$
and
$\pi\in\Gamma(J(x),J(y))$
we have
$\int_{A\times A}d(a,b)^p\,d\pi(a,b)\le D^p$.
Thus
$E_p(d)\le D$,
and by restriction to
$A$
we obtain
$\diam\MetricSpace{X}{E_p(d)}=D$.
\end{proof}

The compactification also determines when the pullback metrics are complete.
\begin{corollary}\leavevmode\label{cor:compact-dirac-completeness}
Take
$E_p$
as in \NamedRef{Corollary}{cor:compact-dirac-extensor} and let
$d\in\yometsp{A}$.
Then completeness of
$E_p(d)$,
properness of
$E_p(d)$,
and compactness of
$X$
are equivalent.
\end{corollary}
\begin{proof}
Since
$J_C(C)$
is compact,
$\MetricSpace{J(X)}{\WModel_p[d]}$
is totally bounded.
The map
$J\colon\MetricSpace{X}{E_p(d)}\to\MetricSpace{J(X)}{\WModel_p[d]}$
is an isometric isomorphism,
so
$\MetricSpace{X}{E_p(d)}$
is also totally bounded.
Hence it is compact if complete.
If
$E_p(d)$
is proper,
then
$X$
is a single closed ball and hence compact.
Conversely,
if
$X$
is compact,
then each compatible metric is complete and proper.
\end{proof}

\subsection{An obstruction to common Dirac extensions without enlarging the target}

We now compare extensions of the two embeddings when the target contains no auxiliary points.
For the family of \NamedRef{Theorem}{thm:large-probability-lp} the distribution of each
$G(x)$
is determined by \eqref{eq:binary-law},
which does not involve the code
$\nu_x$.
The transfer to the standard interval in \NamedRef{Theorem}{thm:common-binary-lp} also preserves distributions.
Thus injectivity of these families of functions alone does not imply injectivity of the corresponding families of distributions.
We exhibit a closed pair for which no common Dirac extension exists.

Banakh and Pikhurko (\cite[p.~345, Corollary]{BanakhPikhurko1997}) proved that the probability measure functor on the category of compact metrizable spaces admits no linear functorial pseudometric extension operator.
Functoriality there means that extension commutes with pullback by every continuous map (for the diagram on p.~344 of the original paper we use the correction in \cite[p.~815]{BanakhPikhurkoCorrection1997}).
In the following proposition we fix a single closed pair and assume neither linearity nor functoriality.
We use the restriction on supports imposed by the moment condition and continuity for all compatible metrics,
together with the dimension of the probability simplex on a finite set.

\begin{proposition}\leavevmode\label{prop:common-w-obstruction}
Let
$A$
be a countably infinite discrete space and put
$X=A\sqcup\Qcube$.
Fix
$1\le p<\infty$.
Then there is no map
$J\colon X\to\ProbabilityMeasures(A)$
which defines an embedding
$X\to\WModel_{p,d}(A)$
for every
$d\in\yometsp{A}$.
\end{proposition}
\begin{proof}
For the sake of contradiction,
suppose that such a family
$J$
exists.
By \NamedRef{Corollary}{cor:discrete-local-euclidean} each point of
$\Qcube$
has an open neighborhood
$U$
embeddable into a finite-dimensional Euclidean space
$\R^m$.
Take a nonempty basic open subset of
$U\cap\Qcube$.
Since it restricts only finitely many coordinates,
we may choose
$m+1$
unrestricted coordinates.
Fixing all the other coordinates at those of a point of the basic open set,
we obtain in
$U$
a subspace homeomorphic to the closed cube of dimension
$(m+1)$.
The image of this cube is a closed subset of
$\R^m$
and hence has covering dimension at most
$m$.
By topological invariance its covering dimension is also
$m+1$,
a contradiction.
Thus no common embedding
$J$
exists.
\end{proof}

Even in this example we can use a single embedding if we restrict the compatible metrics to one uniform component.
We first compare the Wasserstein metrics on that component.

\begin{lemma}\leavevmode\label{lem:component-w-metrics}
Let
$A$
be a countably infinite discrete space and let
$1\le p<\infty$
and
$d_0\in\yometsp{A}$.
Put
$Y=\WModel_{p,d_0}(A)$,
define
$i\colon A\to Y$
by
$i(a)=\DiracProbability_a$,
and take
$\Delta_d=\WModel_p[d]$
for
$d\in\yocclq{d_0}$.
Then for
$\mathcal E=\yocclq{d_0}$
these data satisfy conditions \ref{item:osmotic-restriction}--\ref{item:osmotic-isometry} of \NamedRef{Section}{sec:common-noncomplete}.
Here we equip
$Y$
with the topology induced by
$\WModel_p[d_0]$.
\end{lemma}
\begin{proof}
For
$d\in\yocclq{d_0}$
put
$q=\yometdis{A}(d,d_0)<\infty$.
Fix
$a_0\in A$.
For every
$a\in A$
we have
\[
 d(a,a_0)^p\le 2^{p-1}\bigl(d_0(a,a_0)^p+q^p\bigr),
\]
and the same estimate holds with
$d$
and
$d_0$
interchanged.
Thus
$\WModel_{p,d}(A)=\WModel_{p,d_0}(A)$,
and the two families of continuous functions in condition \ref{item:moment-tests} of \NamedRef{Lemma}{lem:moment-convergence} coincide.
Hence the convergent sequences and their limits are the same for both metrics,
so the metrics induce the same topology.
This proves \ref{item:osmotic-topology}.

Since the Dirac embedding is isometric,
\ref{item:osmotic-restriction} holds.
For
$d,e\in\yocclq{d_0}$
and
$\mu,\nu\in Y$,
applying the Minkowski inequality to the same coupling and taking the infimum,
we obtain
\[
 \Delta_d(\mu,\nu)\le\Delta_e(\mu,\nu)+\yometdis{A}(d,e).
\]
Interchanging
$d,e$
and taking the supremum,
we obtain
$\yometdis{Y}(\Delta_d,\Delta_e)\le\yometdis{A}(d,e)$.
Since
$\Delta_d(i(a),i(b))=d(a,b)$,
the reverse inequality also holds,
proving \ref{item:osmotic-isometry}.
\end{proof}

We apply this observation to the pair in \NamedRef{Proposition}{prop:common-w-obstruction}.
\begin{proposition}\leavevmode\label{prop:component-w-extension}
Let
$A$
be a countably infinite discrete space and put
$X=A\sqcup\Qcube$.
Fix
$1\le p<\infty$
and
$d_0\in\yometsp{A}$.
Then there exists a map
$J_0\colon X\to\ProbabilityMeasures(A)$
that satisfies
$J_0(a)=\DiracProbability_a$
for
$a\in A$
and defines an embedding into
$\WModel_{p,d}(A)$
for every
$d\in\yocclq{d_0}$.
\end{proposition}
\begin{proof}
Since
$A$
is noncompact and
$\dens X=\dens A=\aleph_0$,
by \NamedRef{Theorem}{thm:noncomplete-relative} the Dirac embedding extends to an embedding
$J_0\colon X\to\WModel_{p,d_0}(A)$.
By \NamedRef{Lemma}{lem:component-w-metrics},
for every
$d\in\yocclq{d_0}$
the spaces
$\WModel_{p,d}(A)$
and
$\WModel_{p,d_0}(A)$
coincide as sets and have the same topology.
Thus the same map
$J_0$
is an embedding for every such
$d$.
\end{proof}
\subsection{Two classifications for infinite closed discrete subspaces}

For discrete
$A$,
\NamedRef{Corollary}{cor:local-finite-alphabet} restricts the measures near each point to a single finite simplex.
For functions on the interval, even two values suffice to distinguish the points of a separable metrizable space.
This difference accounts for the two local conditions below.
We call a space \emph{locally separable} if each point has a separable open neighborhood.

\begin{theorem}\leavevmode\label{thm:discrete-classification-cited}
Let
$X$
be a metrizable space and let
$A$
be an infinite closed discrete subspace of
$X$.
Fix a finite exponent
$p_0\ge1$.
Then there exists a map
$J\colon X\to\ProbabilityMeasures(A)$
that satisfies
$J(a)=\DiracProbability_a$
for
$a\in A$
and defines an embedding into
$\WModel_{p_0,d}(A)$
for every
$d\in\yometsp{A}$
if and only if
$\dens X\le\Card(A)$
and each point of
$X$
has an open neighborhood embeddable into a finite-dimensional Euclidean space.
Under these conditions we can choose
$J$
common to all finite exponents.
Moreover, we can choose a single map
$F\colon X\to M(I,A)$
such that
$F(a)=c_a$
for
$a\in A$,
$\Law(F(x))=J(x)$
for
$x\in X$,
and
$F$
is an embedding into
$\LModel^p_d(I,A)$
for every
$d\in\yometsp{A}$
and
$1\le p<\infty$.
\end{theorem}

\begin{theorem}\leavevmode\label{thm:discrete-w-closed}
Let
$X,A,p_0$
be as in \NamedRef{Theorem}{thm:discrete-classification-cited}.
Assume the density bound and the local embeddability into finite-dimensional Euclidean spaces in that theorem.
Then we can choose
$J$
to be a closed embedding into
$\WModel_{p_0,d}(A)$
for every
$d\in\yometsp{A}$
if and only if
$X$
is locally compact.
In this case we can choose the pair
$J,F$
of \NamedRef{Theorem}{thm:discrete-classification-cited} so that both embeddings have closed images for all compatible metrics and finite exponents.
We can also require that both pullback metrics be proper for every proper input metric.
\end{theorem}

\begin{theorem}\leavevmode\label{thm:discrete-l-classification}
Let
$X$
be a metrizable space and let
$A$
be an infinite closed discrete subspace of
$X$.
Fix a finite exponent
$p_0\ge1$.
Then there exists a map
$F\colon X\to M(I,A)$
that satisfies
$F(a)=c_a$
for
$a\in A$
and defines an embedding into
$\LModel^{p_0}_d(I,A)$
for every
$d\in\yometsp{A}$
if and only if
$\dens X\le\Card(A)$
and
$X$
is locally separable.
Under these conditions we can choose
$F$
common to all finite exponents with the essential range of each
$F(x)$
containing at most three points.
\end{theorem}

\begin{theorem}\leavevmode\label{thm:discrete-l-closed}
Let
$X,A,p_0$
be as in \NamedRef{Theorem}{thm:discrete-l-classification}.
Assume the density bound in that theorem and let
$X$
be locally separable.
Then we can choose
$F$
to be a closed embedding into
$\LModel^{p_0}_d(I,A)$
for every
$d\in\yometsp{A}$
if and only if
$X$
is completely metrizable.
In this case a single map with at most three essential values at each point yields closed embeddings for all compatible metrics and finite exponents.
\end{theorem}

We first decompose the source in a way that we shall use for both constructions.

\begin{lemma}\leavevmode\label{lem:discrete-clopen}
Every nonempty locally separable metrizable space
$X$
is a disjoint union of at most
$\dens X$
nonempty separable clopen subspaces.
\end{lemma}
\begin{proof}
Take a locally finite open refinement
$\mathcal U$
of a cover by separable open sets and discard empty members.
Every
$U\in\mathcal U$
is separable and hence Lindelöf.
Cover
$U$
by countably many open sets each meeting only finitely many members of
$\mathcal U$.
Thus
$U$
meets at most countably many members of
$\mathcal U$.
Starting at
$U$
and passing to intersecting members finitely many times, we reach at most countably many members.
Their union is separable and open.
The distinct unions obtained in this way partition
$X$,
so each is also closed.
Every dense subset meets all of them.
\end{proof}

For the rest of this section, let
$\rho_0$
denote the metric on
$A$
assigning distance
$1$
to distinct points.
We first construct embeddings for
$\rho_0$
and exponent
$1$.
In each construction, every point has a neighborhood on which the union of the supports or essential ranges is finite.
A convergent sequence eventually lies in such a neighborhood of its limit.
Adding the finitely many sets corresponding to the initial terms, we obtain \ref{item:sequence-host}.
Thus \NamedRef{Corollary}{cor:common-embedding-transfer} applies also to closed embeddings.

\subsection{Dirac extensions from locally finite polyhedra}

We first place the source in a polyhedron.
We allow the dimensions of the simplices to be unbounded.

\begin{lemma}\leavevmode\label{lem:discrete-ambient}
Let
$X$
be a nonempty metrizable space in which every point has an open neighborhood embeddable into a finite-dimensional Euclidean space.
Let
$A$
be a closed discrete subspace of
$X$.
Then
$X$
embeds into a locally finite polyhedron
$P$
of density at most
$\max\set{\aleph_0,\dens X}$
so that the image of
$A$
is closed and discrete in
$P$.
If
$X$
is locally compact, we can take the embedding to be closed.
\end{lemma}
\begin{proof}
By \NamedRef{Lemma}{lem:discrete-clopen} it suffices to embed each separable clopen piece
$Y$
into a countable locally finite simplicial complex and then take the topological sum of the realizations.
Choose a countable locally finite open cover
$\set{V_i}_{i\in D}$
of
$Y$,
with
$D\subset\Nzero$,
such that each
$V_i$
meets
$A$
in at most one point and admits an embedding
$e_i\colon V_i\to\R^{n_i}$
with bounded image.
If
$X$
is locally compact, require also that
$\cl_Y(V_i)$
be compact.
Indeed, we may first shrink the original neighborhoods to have the required properties and then take a locally finite open refinement.
Only countably many nonempty members occur since
$Y$
is separable.

Take a partition of unity
$\set{\varphi_i}_{i\in D}$
with
$\supp\varphi_i\subset V_i$.
By normality choose a continuous function
$\psi_i\colon Y\to[0,1]$
equal to
$1$
on
$\supp\varphi_i$
and to
$0$
off
$V_i$.
Extend the continuous map
$b_i=(\varphi_i,\varphi_i e_i)$
by zero off
$V_i$
and put
\[
 h(y)=1+\sum_{i\in D}(i+1)\psi_i(y),\qquad
 g(y)=\bigl((b_i(y))_{i\in D},h(y)\bigr).
\]
These sums and families of coordinates are locally finite.
If
$b_i(y)\ne0$,
then
$h(y)\ge i+2$.

For each integer
$j\ge1$
put
$M_j=\sum_{i\in D,\,i\le j}(1+n_i)$.
Use the union of the slabs
$\R^{M_j}\times[j,j+1]$,
identifying the upper face of each slab with the corresponding coordinate subspace in the bottom face of the next slab by appending zeros.
The unit cubical grids agree on the identified faces.
Their barycentric subdivisions therefore form a countable locally finite triangulation.
Near any fixed height only finitely many slabs occur, with the topology induced by the largest of their coordinate spaces and the height coordinate.
The bound on the nonzero blocks places
$g$
in this union and proves continuity.
On the open set where
$\varphi_i>0$,
the block
$b_i$
recovers
$e_i$
by division by its first coordinate.
Applying
$e_i^{-1}$
then recovers
$y$
continuously.
These open sets cover
$Y$,
so
$g$
is an embedding.

For any integer
$k\ge1$,
we have
\[
 \set{y\in Y\mid h(y)\le k}\subset
 \bigcup_{i\in D,\,i\le k} V_i.
\]
Thus only finitely many points of
$g(A\cap Y)$
occur below any bounded height.
In the locally compact case the set on the left is closed in a finite union of compact closures.
A convergent sequence in
$g(Y)$
has bounded heights and hence has its limit in the image of one such compact set.
This proves both closedness assertions.
\end{proof}

We next encode the barycentric coordinates by probabilities on
$A$.
The choice of two vertices for each vertex outside
$A$
ensures that we can recover each coordinate from the probability measure.

\begin{proposition}\leavevmode\label{prop:discrete-polyhedron}
Let
$P$
be a locally finite polyhedron and let
$A$
be an infinite closed discrete subspace with
$\dens P\le\Card(A)$.
Then there are maps
$J\colon P\to\ProbabilityMeasures(A)$
and
$F\colon P\to M(I,A)$
extending the Dirac and constant embeddings, respectively, such that
$\Law(F(x))=J(x)$
for all
$x\in P$.
For every
$d\in\yometsp{A}$
and
$1\le p<\infty$
these maps are closed embeddings into
$\WModel_{p,d}(A)$
and
$\LModel^p_d(I,A)$,
respectively.
If
$d$
is proper, then both pullback metrics are proper.
\end{proposition}
\begin{proof}
Make the points of
$A$
vertices of a locally finite triangulation.
Indeed, well-order
$A$
and insert each point that is not yet a vertex by stellar subdivision at the point in the smallest face containing it.
This subdivides only simplices containing that point.
Each original closed simplex meets
$A$
in finitely many points, so its subdivision stabilizes after finitely many changes.
The resulting subdivisions agree on common faces and local finiteness preserves the topology.
The vertex set
$V$
is closed and discrete in the metrizable space
$P$,
so
$\Card(V)\le\Card(A)$.

For each
$v\in V\setminus A$
choose two distinct vertices
$a_v,b_v\in A$
that lie in no common simplex.
Choose the pairs disjointly by recursion along an initial ordinal of cardinality
$\Card(V\setminus A)$.
At each step fewer than
$\Card(A)$
vertices have been used, and only finitely many vertices lie in a simplex with the first vertex chosen at that step.
Write
$\lambda_v(x)$
for the barycentric coordinate at
$v$
and put
\begin{equation}\label{eq:discrete-barycentric}
 J(x)=\sum_{a\in A}\lambda_a(x)\DiracProbability_a+
 \frac12\sum_{v\in V\setminus A}\lambda_v(x)
       (\DiracProbability_{a_v}+\DiracProbability_{b_v}).
\end{equation}
This map extends the Dirac embedding.
Locally only finitely many vertices occur, so
$J$
is continuous for
$\WModel_1[\rho_0]$
by \NamedRef{Theorem}{thm:discrete-w-formula}.
Indeed, each Radon probability on a discrete space has countable support and every coupling is concentrated on the product of the supports.
Thus we can apply the formula on the union of the two supports, adding a second point if necessary.

For a probability
$\mu$
on
$A$
write
$\mu_a=\mu(\set{a})$.
For
$v\in V\setminus A$
and
$a\in A$
put
\[
 q_v(\mu)=2\min\set{\mu_{a_v},\mu_{b_v}},\qquad
 q_a(\mu)=\mu_a-\frac12
 \sum_{\substack{v\in V\setminus A\\a\in\set{a_v,b_v}}}q_v(\mu).
\]
The last sum has at most one term.
All the coordinates are continuous for
$\WModel_1[\rho_0]$,
nonnegative, and sum to
$1$,
since we redistribute the mass of disjoint pairs.
At least one of
$\lambda_{a_v}(x),\lambda_{b_v}(x)$
vanishes.
Thus \eqref{eq:discrete-barycentric} implies
$q_w(J(x))=\lambda_w(x)$
for every
$w\in V$.
This proves injectivity.

Let
$J(x_n)\to\mu$
for
$\WModel_1[\rho_0]$.
Choose
$w\in V$
with
$q_w(\mu)>0$.
Then
$\lambda_w(x_n)>0$
for all sufficiently large
$n$.
The \emph{closed star} of
$w$,
the union of the closed simplices containing
$w$,
is compact by local finiteness.
The tail of the sequence lies in this star.
It has a cluster point, and continuity and injectivity of
$J$
imply that every cluster point is the same point
$x$
with
$J(x)=\mu$.
Hence
$x_n\to x$.
This proves that
$J$
is a closed embedding.

Fix a well-order of
$A$
and take
$F(x)=f_{J(x)}$
from \NamedRef{Lemma}{lem:interval-realization}.
This map fixes the prescribed constants and has distribution
$J(x)$
at
$x$.
For
$\rho_0$
and exponent
$1$
the integral distance is the measure of the set of disagreement.
Thus \NamedRef{Lemma}{lem:interval-realization} and \NamedRef{Theorem}{thm:discrete-w-formula} imply continuity of
$F$.
Since
$\Law\circ F=J$,
\NamedRef{Lemma}{lem:law-contraction} implies that convergence of
$F(x_n)$
forces convergence of
$J(x_n)$
and hence of
$x_n$.
Consequently
$F$
is also a closed embedding.
The essential ranges are the supports of the corresponding laws, so \NamedRef{Corollary}{cor:common-embedding-transfer} applies to both maps.

Finally assume that
$d$
is proper.
Fix
$x\in P$
and
$R>0$
and put
$S=\supp J(x)$.
Choose
$L>0$
with
$(R/L)^p<1/4$.
The set
$H=\set{a\in A\mid d(a,S)\le L}$
is finite since
$S$
is finite and compact subsets of
$A$
are finite.
If
$\WModel_p[d](J(x),J(y))\le R$,
every coupling transports the mass of
$J(y)$
outside
$H$
by a distance at least
$L$.
Taking the infimum of the costs yields
$J(y)(A\setminus H)\le(R/L)^p$.
Let
$V_H$
consist of
$H$
and the vertices
$v\in V\setminus A$
for which both
$a_v,b_v$
belong to
$H$.
It is finite.
Each pair meeting
$H$
in just one point contributes as much mass outside
$H$
as inside it.
Thus
\[
 \sum_{w\in V_H}\lambda_w(y)\ge J(y)(H)-J(y)(A\setminus H)>1/2.
\]
The closed ball for the pullback by
$J$
lies in the compact union of the closed stars of the vertices in
$V_H$.
By \NamedRef{Lemma}{lem:law-contraction} the corresponding closed ball for the pullback by
$F$
lies there as well.
Both balls are closed in
$P$
and hence compact.
\end{proof}

\begin{proof}[Proof of \NamedRef{Theorem}{thm:discrete-classification-cited}]
Necessity follows from \NamedRef{Lemma}{lem:model-density}, heredity of the density bound for metrizable spaces, and \NamedRef{Corollary}{cor:discrete-local-euclidean}.
Conversely, take the embedding
$g\colon X\to P$
of \NamedRef{Lemma}{lem:discrete-ambient}.
We have
$\dens P\le\Card(A)$.
Identify
$A$
with
$g(A)$
by
$g\restr_A$
and apply \NamedRef{Proposition}{prop:discrete-polyhedron}.
If
$J_P,F_P$
are the resulting maps with values indexed by
$A$,
set
$J=J_P\circ g$
and
$F=F_P\circ g$.
Then
$\Law\circ F=J$,
and the two compositions have the required restrictions and are embeddings for all inputs.
\end{proof}

\begin{proof}[Proof of \NamedRef{Theorem}{thm:discrete-w-closed}]
Assume that
$J$
is a closed embedding for all compatible metrics at exponent
$p_0$.
Fix
$x\in X$.
By \NamedRef{Corollary}{cor:local-finite-alphabet} some open neighborhood
$U$
of
$x$
satisfies
$J(U)\subset\ProbabilityMeasures(S)$
for a finite
$S\subset A$,
which we may enlarge to contain at least two points.
For
$\WModel_{p_0}[\rho_0]$
this simplex is compact by \NamedRef{Theorem}{thm:discrete-w-formula}.
Its intersection with
$J(X)$
is closed in the simplex, and its inverse image under
$J$
is a compact neighborhood of
$x$.
Conversely, when
$X$
is locally compact, take
$g$
closed in the preceding proof.
Restricting the two closed embeddings to
$g(X)$
preserves closedness and preserves properness of their pullback metrics whenever the input is proper.
\end{proof}

\subsection{Extensions by functions with at most three essential values}

We first arrange that each of two values occurs on a set of measure
$1/2$.
For functions on a probability space with values in a discrete space, write
$D$
for the measure of the set on which two representatives disagree.
This is the integral distance for the unit discrete metric and exponent
$1$.

\begin{lemma}\leavevmode\label{lem:discrete-balanced}
Let
$Y$
be a nonempty separable metrizable space and let
$B=\set{b,c}$
have two distinct points and the discrete topology.
There is an embedding
$K\colon Y\to M(I,B)$
for the metric
$D$
such that
$\Law(K(y))=(\DiracProbability_b+\DiracProbability_c)/2$
for every
$y\in Y$.
If
$Y$
is completely metrizable, we can take
$K$
to be closed.
\end{lemma}
\begin{proof}
Apply \NamedRef{Theorem}{thm:common-binary-lp} to
$Y\sqcup B$
and its closed subspace
$B$.
Restrict the embedding to the clopen summand
$Y$
and write
$f_y$
for a representative of the resulting function at
$y$.
If
$Y$
is completely metrizable, so is
$Y\sqcup B$,
and we choose the embedding with closed image.
Let
$\sigma$
interchange
$b$
and
$c$.
On the first half of
$I$
use
$f_y(2u)$
and on the second half use
$\sigma(f_y(2u-1))$.
Each value now occurs with probability
$1/2$.
This operation is an isometry onto its image for
$D$.
Since the full space of binary functions is complete by \NamedRef{Lemma}{lem:lp-completeness}, the isometry has closed image and takes closed subsets to closed subsets.
\end{proof}

\begin{proof}[Proof of \NamedRef{Theorem}{thm:discrete-l-classification}]
The density bound follows from \NamedRef{Lemma}{lem:function-density}.
Since the measure algebra of the interval is separable, \NamedRef{Corollary}{cor:discrete-local-density} yields local separability.

Conversely, write
$X$
as a disjoint union of nonempty separable clopen pieces
$X_i$,
$i\in D_0$,
by \NamedRef{Lemma}{lem:discrete-clopen}.
As
$\Card(D_0)\le\Card(A)$
and
$A$
is infinite, we may choose pairwise disjoint two-point sets
$B_i=\set{b_i,c_i}\subset A$.
Take
$K_i\colon X_i\to M(I,B_i)$
as in \NamedRef{Lemma}{lem:discrete-balanced}.
When
$X$
is completely metrizable, every
$X_i$
is completely metrizable, and we take all
$K_i$
closed.

Fix
$\rho\in\yometsp{X}$.
For each
$a\in A$
choose
$0<\eps_a\le1$
with
$4\eps_a<\rho(a,A\setminus\set{a})$.
The closed balls
$\yoclosedball{a}{\eps_a}{\rho}$
are pairwise disjoint and locally finite.
Indeed, if
$\yoopenball{x}{r}{\rho}$
meets two such balls with centers
$a,a'$,
put
$s=\max\set{\eps_a,\eps_{a'}}$.
Then
$4s<\rho(a,a')<2s+2r$,
so
$s<r$
and both centers lie in
$\yoopenball{x}{2r}{\rho}$.
For small enough
$r$
this is impossible since
$A$
is closed and discrete.

Put
\[
 t(x)=1-\sum_{a\in A}\max\set{0,1-\rho(x,a)/\eps_a}.
\]
This function is continuous, takes values in
$[0,1]$,
and vanishes exactly on
$A$.
For
$t(x)<1$
let
$a(x)$
be the unique center with a positive summand.
Then
$\rho(x,a(x))=\eps_{a(x)}t(x)\le t(x)$.
When
$t(x)=1$,
choose
$a(x)$
arbitrarily in
$A$.

Use the square
$I^2$
with the completion of the product of the Borel Lebesgue measures.
For
$x\in X_i$
and
$(r,u)\in I^2$,
take a representative of
$K_i(x)$
and put
\begin{equation}\label{eq:discrete-three-values}
 H_x(r,u)=
 \begin{cases}
 K_i(x)(u),&0\le r<t(x),\\
 a(x),&t(x)\le r\le1.
 \end{cases}
\end{equation}
These functions are measurable and their classes are independent of the representatives and of the value assigned to
$a(x)$
when
$t(x)=1$.
Each
$H_x$
has at most three essential values and is constant with value
$a$
at
$x=a$.
By local finiteness of the balls and openness of
$X_i$,
the union of the essential ranges is finite on a neighborhood of each point.

To see continuity, let
$x_n\to x\in X_i$
and put
$t_n=t(x_n)$
and
$t=t(x)$.
Eventually
$x_n\in X_i$.
On the common first strip of width
$\min\set{t_n,t}$,
the measure of disagreement is
$\min\set{t_n,t}D(K_i(x_n),K_i(x))$,
which tends to zero.
The intermediate strip has width
$\abs{t_n-t}$.
If
$t<1$,
then
$a(x_n)=a(x)$
eventually, and if
$t=1$,
the common last strip has measure zero.
Thus
$D(H_{x_n},H_x)\to0$.

For
$x\in X_i$
the law
$\mu^x$
of
$H_x$
satisfies
\[
 \mu^x=\tfrac{t(x)}2(\DiracProbability_{b_i}+\DiracProbability_{c_i})
             +(1-t(x))\DiracProbability_{a(x)}.
\]
Writing
$\mu^x_a=\mu^x(\set{a})$,
we obtain
\begin{equation}\label{eq:discrete-pair-minimum}
 2\min\set{\mu^x_{b_j},\mu^x_{c_j}}=
 \begin{cases}
 t(x),&j=i,\\
 0,&j\ne i.
 \end{cases}
\end{equation}
Indeed, the last atom can increase the mass of at most one member of each pair, even when
$a(x)\in B_i$.
The supremum of the left sides over
$j\in D_0$
recovers
$t(x)$.
Each atom mass changes by at most the measure of disagreement, so
$\abs{t(x)-t(y)}\le2D(H_x,H_y)$.

When
$t(x)>0$,
\eqref{eq:discrete-pair-minimum} determines
$i$,
and the first strip determines
$K_i(x)$
up to equality almost everywhere.
When
$t(x)=0$,
the constant determines
$x$.
Thus the map is injective.
If
$D(H_{x_n},H_x)\to0$,
then
$t_n\to t$.
For
$t>0$,
\eqref{eq:discrete-pair-minimum} forces
$x_n\in X_i$
eventually.
For any
$y,z\in X_i$
the first strip yields
\begin{equation}\label{eq:discrete-first-strip}
 \min\set{t(y),t(z)}D(K_i(y),K_i(z))\le D(H_y,H_z).
\end{equation}
Hence
$K_i(x_n)\to K_i(x)$
and
$x_n\to x$.
For
$t=0$,
we have
$x=a\in A$.
Since
$t_n\to0$
and
$H_{x_n}\to c_a$,
the value
$a(x_n)$
on the last strip must eventually equal
$a$.
It follows that
$\rho(x_n,a)\le t_n\to0$.

The square is compact metrizable and its Borel product measure is atomless.
By \NamedRef{Theorem}{thm:standard-atomless} and \NamedRef{Lemma}{lem:domain-transfer}, we can transfer these classes to
$I$
by a single isometry preserving constants and laws.
Write
$F(x)$
for the resulting class on
$I$.
Now \NamedRef{Corollary}{cor:common-embedding-transfer} proves the assertion for all compatible metrics and finite exponents.
\end{proof}

\begin{proof}[Proof of \NamedRef{Theorem}{thm:discrete-l-closed}]
If the image is closed for the complete metric
$\rho_0$
and exponent
$p_0$,
the pullback is complete by \NamedRef{Lemma}{lem:lp-completeness}.
Hence
$X$
is completely metrizable.

Conversely, assume that
$X$
is completely metrizable.
Use \eqref{eq:discrete-three-values} with the closed embeddings
$K_i$.
Let
$\set{H_{x_n}}_{n\in\Nzero}$
be a Cauchy sequence for
$D$.
By \eqref{eq:discrete-pair-minimum}, the sequence
$t_n=t(x_n)$
is Cauchy.
Put
$t=\lim_{n\to\infty}t_n$.
If
$t>0$,
the points
$x_n$
eventually lie in a single piece
$X_i$.
Indeed, functions from distinct pieces disagree throughout the common first strip up to a null set, and its width is eventually at least
$t/2$.
By \eqref{eq:discrete-first-strip}, the sequence of binary functions
$K_i(x_n)$
is Cauchy.
By \NamedRef{Lemma}{lem:lp-completeness} and closedness of the image, it converges to some
$K_i(x)$
with
$x\in X_i$.
Then
$x_n\to x$,
and continuity implies
$H_{x_n}\to H_x$.

If
$t=0$,
then
$D(H_{x_n},c_{a(x_n)})\le t_n\to0$.
The constants form a Cauchy sequence and distinct constants have distance
$1$.
Thus
$a(x_n)$
is eventually a single point
$a\in A$,
and
$H_{x_n}\to H_a$.
This proves closedness on the square and hence on the interval.
Apply \NamedRef{Corollary}{cor:common-embedding-transfer} once more.
\end{proof}

\subsection{Consequences for the pullback metrics}

\begin{corollary}\leavevmode\label{cor:discrete-pullbacks}
For either of the function embeddings
$F$
constructed above and each
$1\le p<\infty$,
put
\[
 E_p(d)(x,y)=\LModel_p[d](F(x),F(y)).
\]
Then
$E_p$
is an isometric, monotone, positively homogeneous metric extension operator preserving diameter.
There is a single positive linear extension operator
$T$
for continuous kernels, continuous for both pointwise and compact-open convergence, with
$E_p(d)^p=T(d^p)$.
For the closed embeddings by measures or functions constructed above, the pullback metric is complete if and only if
$d$
is complete.
\end{corollary}
\begin{proof}
Apply \NamedRef{Theorem}{thm:common-kernel-extensor} with the interval and the specified
$F$.
All essential ranges are finite, so \NamedRef{Proposition}{prop:kernel-pointwise} applies.
Integrating
$d^p$
yields the stated identity, including
$E_1(d)=T(d)$.
Monotonicity and positive homogeneity follow from the integral.
The embedding ensures compatibility, and the restriction to constants recovers
$d$.
The integral distance is bounded by the input diameter, so restriction also proves equality of diameters.
For
$d,e\in\yometsp{A}$,
the reverse triangle inequality for the integral norm yields
\[
 \abs{E_p(d)(x,y)-E_p(e)(x,y)}\le\yometdis{A}(d,e).
\]
Restriction to
$A$
proves equality of the uniform distances, including the infinite case.
For complete
$d$,
the ambient spaces are complete by \NamedRef{Theorem}{thm:w-complete} and \NamedRef{Lemma}{lem:lp-completeness}, and so are closed images.
Conversely,
$A$
is closed in
$X$
and the restriction of either pullback metric to
$A$
is
$d$.
\end{proof}

\begin{example}\leavevmode\label{ex:discrete-contrast}
Let
$A$
be countably infinite and discrete.
For
$X=A\sqcup\Qcube$
the constant embedding admits a common closed extension on the interval, whereas the Dirac embedding admits no common extension by measures on
$A$.
For
$X=A\sqcup(\Nzero)^{\Nzero}$
the Dirac embedding admits a common extension, but none with closed image for every compatible metric even at a single fixed finite exponent.
\end{example}
\begin{proof}
The first space is separable and completely metrizable, so we can apply \NamedRef{Theorem}{thm:discrete-l-closed} and \NamedRef{Proposition}{prop:common-w-obstruction}.
In the second case the Baire space embeds into the Cantor set.
Indeed, encode each entry
$n$
by a block of
$n$
ones followed by a zero and concatenate the blocks.
Every finite list of entries determines the corresponding initial blocks, and the successive zeros recover the entries continuously.
No point of the Baire space has a compact neighborhood since every basic cylinder projects onto the infinite discrete space
$\Nzero$
in some coordinate.
Apply \NamedRef{Theorems}{thm:discrete-classification-cited} and \ref{thm:discrete-w-closed}.
\end{proof}

The construction with three essential values need not preserve properness.
Take
$A=\Nzero$
with its usual metric and
$X=A\sqcup\R$.
Use
$\R$
as one clopen piece and choose the balls about
$A$
inside
$A$.
On
$\R$
we have
$t=1$,
so only two fixed values occur.
This closed noncompact subspace is bounded for every resulting pullback metric.
On the other hand, $X$ admits a proper compatible metric since it is homeomorphic to the closed subset
$(\Nzero\times\set{0})\cup(\R\times\set{1})$ of $\R^2$.
Since $A$ is noncompact, Ishiki (\cite[Theorem~1.3]{IshikiAnchored}) shows that this pair admits an isometric extension operator preserving boundedness, total boundedness, completeness, and properness simultaneously.

Finally, for exponent
$\infty$
the essential supremum distance for
$\rho_0$
is discrete.
Thus no nondiscrete source can embed for that input.

\bookmarksetup{startatroot}

\end{document}